\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.2in,textheight=9.04in,
  hcentering,top=0.98in,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[hidelinks,unicode]{hyperref}

\hypersetup{
  pdftitle={An Endpoint Physical H\textasciicircum 1\textunderscore 0 Stability Threshold at Order nu for Three-Dimensional No-Slip Plane Couette Flow},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={3D incompressible Navier-Stokes equations, plane Couette flow, no-slip boundary conditions, transition threshold, rough initial data}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\T}{\mathbb{T}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calY}{\mathcal{Y}}
\newcommand{\calZ}{\mathcal{Z}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\invar}{\mathrm{in}}
\newcommand{\lo}{\mathrm{lo}}
\newcommand{\hi}{\mathrm{hi}}
\newcommand{\Sob}{\mathrm{Sob}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sign}{\operatorname{sign}}
\newcommand{\divop}{\operatorname{div}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\numberwithin{equation}{section}

\title{\vspace{-1.4em}\large\bfseries An Endpoint Physical $H^1_0$ Stability Threshold at Order $\nu$\\[3pt]
for Three-Dimensional No-Slip Plane Couette Flow}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
For sufficiently small viscosity $\nu$, three-dimensional plane Couette flow in a periodic channel with no-slip walls is globally nonlinearly stable under divergence-free perturbations in $H^1_0(\Omega)$ satisfying $\|u_{\invar}\|_{H^1(\Omega)} \le c(L_x,L_z)\,\nu$. We impose no further condition on the streamwise mean. The unique strong solution returns to Couette flow in $H^1$, with enhanced dissipation at rate $\sigma\nu^{1/3}$ on the nonzero streamwise modes. This retains the viscosity scale of the $H^2\cap H^1_0$ theorem of Chen, Wei, and Zhang with one fewer derivative. We control the wall pressure in spacetime and estimate the curvature of the streak by pairing it with an adjoint solution.
\end{abstract}

\begingroup
\small
\makeatletter
\renewcommand*\l@section[2]{\addpenalty{-\@highpenalty}%
  \vskip .31em \@plus.08em
  \@dottedtocline{1}{0em}{1.9em}{#1}{#2}}
\makeatother
\setlength{\parskip}{0pt}
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

In the periodic channel $\Omega = \T_{L_x}\times(-1,1)\times\T_{L_z}$, how much regularity does a perturbation of plane Couette flow gain in a bounded time? To see the difficulty with applying the $H^2$ stability theorem after such a wait, consider the pure streak
\[
  u(t,x,y,z) = A_m e^{-\nu M^2 t}\sin\bigl(M(y+1)\bigr)\,e_1,
  \qquad M = m\pi, \qquad \nu = M^{-2},
\]
with $\|u(0)\|_{H^1(\Omega)} = d$. It solves the no-slip perturbation equations about $(y,0,0)$ with constant pressure. Indeed, the velocity has only a streamwise component and is independent of the streamwise variable, so the equation reduces to the heat equation. On any fixed interval $[0,b]$ its $H^2$ norm satisfies
\[
  \inf_{0\le t\le b}\|u(t)\|_{H^2(\Omega)}
  = d e^{-b}\sqrt{\frac{1+M^2+M^4}{1+M^2}}
  \ge d e^{-b}\nu^{-1/2}.
\]
The theorem of Chen, Wei, and Zhang~\cite{CWZ24} requires an $H^2\cap H^1_0$ perturbation of size $O(\nu)$. For $d = c\nu^\gamma$ with $\gamma < 3/2$, even this decaying streak stays outside that ball throughout the interval as the viscosity tends to zero.

We prove stability at $d \le c\nu$ directly in physical $H^1_0(\Omega)$. The streamwise mean may account for the entire perturbation. Its cross-stream velocity can feed the streak over a viscous time, long after the nonzero streamwise modes have begun to decay. We separate these time scales while keeping the no-slip condition on velocity throughout.

\subsection{Statement of the main results}\label{sec:statements}

Fix periods $L_x,L_z > 0$, write $\T_L = \R/(L\Z)$, and set $\Omega = \T_{L_x}\times(-1,1)\times\T_{L_z}$. All Sobolev norms are physical Cartesian norms. The subscript $0$ on $H^1(\Omega)$ specifies vanishing trace at both walls $y = \pm 1$. Superscripts denote vector components. The pressure is periodic in $(x,z)$ with no extra constant pressure gradient. We write the equations for the perturbation $u = (u^1,u^2,u^3)$ around plane Couette flow $(y,0,0)$ as
\begin{equation}\label{eq:NS}
  u_t + y\partial_x u + u^2 e_1 + u\cdot\nabla u - \nu\Delta u + \nabla p = 0,
  \qquad \divop u = 0,
  \qquad u|_{\partial\Omega} = 0,
  \qquad u(0) = u_{\invar}.
\end{equation}
Let $P_0$ denote averaging in $x$ and $P_{\ne} = I - P_0$. We split $(s,R) = P_0 u$ into the streak $s = \bar u^1$ and the roll $R = (\bar u^2,\bar u^3)$. The remaining velocity $v = P_{\ne}u$ consists of the nonzero streamwise modes.

\begin{theorem}[Endpoint physical $H^1_0$ stability threshold at order $\nu$]\label{thm:endpoint}
For each $L_x,L_z > 0$, there exist constants $c,C,\sigma,\nu_0 > 0$ depending only on $L_x$ and $L_z$ such that if $0 < \nu \le \nu_0$, $\divop u_{\invar} = 0$, $u_{\invar} \in H^1_0(\Omega)$, and
\[
  d = \|u_{\invar}\|_{H^1(\Omega)} \le c\,\nu,
\]
then~\eqref{eq:NS} admits a unique global strong velocity $u \in C([0,\infty);H^1_0(\Omega))\cap L^2_{\loc}([0,\infty);H^2(\Omega))$, with $u_t,\nabla p \in L^2_{\loc}([0,\infty);L^2(\Omega))$ including time zero. The solution satisfies
\begin{equation}\label{eq:main-stab}
\begin{split}
  \sup_{t\ge 0}\bigl(\|R(t)\|_{H^1} + \nu\|s(t)\|_{H^1}\bigr)
  &+ \nu^{1/3}\sup_{t\ge 0} e^{\sigma\nu^{1/3}t}\|v(t)\|_{H^1} \\
  &+ \nu^{5/6}\|e^{\sigma\nu^{1/3}t}v\|_{L^2(0,\infty;H^2)} \le C d,
  \qquad \lim_{t\to\infty}\|u(t)\|_{H^1} = 0,
\end{split}
\end{equation}
together with the weighted $L^2$ and gradient enhanced-dissipation bounds
\begin{equation}\label{eq:main-enh}
  \sup_{t\ge 0} e^{\sigma\nu^{1/3}t}\|v(t)\|_{L^2}
  + \nu^{1/6}\|e^{\sigma\nu^{1/3}t}v\|_{L^2(0,\infty;L^2)}
  + \sqrt{\nu}\,\|e^{\sigma\nu^{1/3}t}\nabla v\|_{L^2(0,\infty;L^2)} \le C d.
\end{equation}
In particular $\sup_{t\ge 0}\|u(t)\|_{L^2} \le C d/\nu$, and the streamwise mean returns on the viscous time scale. No separate assumption restricts the streamwise mean within the initial ball, and the $H^2\cap H^1_0$ stability implication at size $c\nu$ follows immediately by norm inclusion.
\end{theorem}

The endpoint here concerns a sufficient condition. The question of instability at the same $H^1_0$ scale remains open.

We first isolate the loss from estimating the curvature of the streak in $L^2$ before solving the normal equation. This gives the following intermediate result.

\begin{theorem}[Intermediate $7/6$ stability threshold]\label{thm:seven-sixths}
Under the hypotheses of Theorem~\ref{thm:endpoint}, except with the stronger smallness condition $d = \|u_{\invar}\|_{H^1(\Omega)} \le c\,\nu^{7/6}$, the system~\eqref{eq:NS} admits a unique global strong solution satisfying~\eqref{eq:main-stab}.
\end{theorem}

The next examples distinguish two restrictions on the estimates from restrictions on stability itself. Here $\delta=(\nu/|k|)^{1/3}$, $V=y+S$, and the field Laplacian on a streamwise mode includes $-k^2$.

\begin{theorem}[Sharp limitations of single-length switching and absolute $L^2$ curvature estimation]\label{thm:obstructions}
For fixed periods $L_x,L_z > 0$, there exist $c_0,\rho_0 > 0$ such that for every $0 < \rho \le \rho_0$, $0 < d_0 \le c_0$, and $0 < \nu \le 1$, there exist smooth, real, solenoidal, $x$-independent no-slip initial data of physical $H^1$ size comparable to $\nu d_0$ and zero initial streak whose exact decaying mean evolution $(S,B)$ satisfies at slow time $\tau = \nu t = \rho^2$
\[
  \nu^{-1}\|B\|_{H^2} \asymp \frac{d_0}{\rho}, \qquad
  \|S\|_{H^2} \asymp d_0\rho, \qquad
  \|S\|_{H^4} \asymp \frac{d_0}{\rho}, \qquad
  \|\chi\Delta\kappa\|_{L^2} \asymp d_0,
\]
where $\kappa = S_z/(1+S_y)$ and $\chi \in C^\infty_c(-1,1)$ is a fixed interior cutoff. Consequently:
\begin{enumerate}
\item Requiring simultaneously $\|S\|_{H^2} \lesssim \sqrt{\nu}$ and $\|S\|_{H^4} + \nu^{-1}\|B\|_{H^2} \lesssim 1$ uniformly over these data at any prescribed small switching length $\rho$ forces $d_0 \lesssim \min(\sqrt{\nu}/\rho,\rho) \le \nu^{1/4}$, i.e., physical $H^1$ size $\nu^{5/4}$ with equality at $\rho \asymp \nu^{1/4}$.
\item For any fixed nonzero streamwise wavenumber $k$, requiring the separate absolute $L^2$ curvature bound $\delta\|(\Delta\kappa)\partial_z P\|_{L^2} \lesssim \sqrt{\nu}|k|\|\nabla W\|_{L^2}$ uniformly over clamped fields $W$ and Neumann pressures $P$ solving $\Delta P = -2ik V_y W$ forces $d_0 \lesssim \nu^{1/6}$, i.e., physical $H^1$ size $\nu^{7/6}$.
\end{enumerate}
These examples are decaying streamwise-independent solutions and supply no counterexample to Theorem~\ref{thm:endpoint}.
\end{theorem}

\subsection{Comparison with earlier results}\label{sec:related}

Romanov~\cite{Rom73} proved linear spectral stability of plane Couette flow at every Reynolds number. The transient growth possible for a non-normal linearization led Trefethen, Trefethen, Reddy, and Driscoll~\cite{TTRD93} to emphasize the size of perturbations in the nonlinear problem. Heck, Kim, and Kozono~\cite{HKK09} proved exponential stability in a periodic layer for small $L^n$ perturbations. Our concern is the dependence of the radius on viscosity.

In the absence of walls, on $\T\times\R\times\T$, Bedrossian, Germain, and Masmoudi~\cite{BGM17} proved stability at size $c\nu^{3/2}$ in $H^\sigma$ for $\sigma > 9/2$. Their Gevrey analysis treats both stability at size $c\nu$ and dynamics above this scale~\cite{BGM20,BGM22}. Wei and Zhang~\cite[Theorem~1.1]{WZ21} obtained the $H^2$ result at size $c\nu$ on $\T\times\R\times\T$ by resolvent and inviscid damping estimates.

In the finite channel, Chen, Li, Wei, and Zhang~\cite{CLWZ20} proved the two-dimensional no-slip $H^2$ result at size $c\nu^{1/2}$. For the three-dimensional problem considered here, Chen, Wei, and Zhang~\cite{CWZ24} proved stability for data in $H^2(\Omega)\cap H^1_0(\Omega)$ of size $c\nu$ with unrestricted streamwise mean (Theorem~1.1 of the authors' preprint). Theorem~\ref{thm:endpoint} lowers the assumption on the initial velocity to $H^1_0(\Omega)$ and gives~\eqref{eq:main-enh} at the same viscosity scale.

Three parts of the proof draw on~\cite{CWZ24}. In the authors' preprint these are the Airy primitive estimate (\S5.1, Lemma~5.1), the interior and wall corrections to the tilted normal velocity (\S8.5, equation~(8.29)), and the decomposition into frozen time intervals (\S14). We prove the resolvent bounds used here, including the Airy estimate. Related wall estimates appear in~\cite[Appendix~8]{CLWZ20} and~\cite[Appendix~A]{BH20}.

For the Airy primitive, Colbrook and Tretter~\cite[Theorem~11.1]{CT26} obtain $-\Re(A'(z)/A(z)) \ge 0.48$ for $\Im z \le 0$. Our wall profiles require control up to $\Im z \le \eta$ for a fixed positive $\eta$. We give an independent enclosure below.

For the question of instability, Bian, Grenier, Iooss, and Yang~\cite{BGIY26} construct nondecaying solutions. For plane Couette flow their estimates (Theorem~1, equations~(3.1)--(3.2), and \S4.1) are $6.65 < \sqrt{\mathrm{Re}}\,A_{\mathrm{Re}} < 6.66$ and $6.65 < \sqrt{\mathrm{Re}}\,B_{\mathrm{Re}} < 6.66$. Here $A_{\mathrm{Re}}$ measures the relative velocity distance in $L^2$ and $B_{\mathrm{Re}}$ measures the \emph{squared} relative gradient distance. Hence
\[
  \|u\|_{L^2} \asymp \nu^{1/2}, \qquad \|\nabla u\|_{L^2} \asymp \nu^{1/4},
\]
which places these solutions outside our data ball. Their $O(\nu)$ relative $L^2$ scale concerns pipe Poiseuille flow.

Other regimes include the bounded Reynolds numbers treated by Goel~\cite{Goel26a} and the two-dimensional problem on $\T\times\R$ treated by Zhao~\cite{Zhao26}. The results of these recent preprints enter only in the comparisons above.

\subsection{Time scales and local strong solutions}\label{sec:setup}

At early times we work with the Couette operator. At late times we include the streak in the transport and treat the roll as a perturbation. The two arguments overlap, which lets us choose a time when the error is small in a stronger norm than the data.

We use the scales
\[
  e = \nu^{1/6}, \qquad T = e^{-2}(1+|\log\nu|)^2, \qquad D_* = \frac{d}{\nu}.
\]
The letter $e$ denotes the viscosity scale $\nu^{1/6}$ except in exponentials. The intermediate argument assumes $D_* \le ce$, whereas the endpoint argument requires only $D_* \le c$. On $[0,3T]$ the estimates for the wall-normal velocity and horizontal curl allow us to control the harmonic Stokes pressure in spacetime. At $t=T$ we start an independent mean solution $(S,B)$ from the actual mean. By the time the two solutions are compared, the neglected forcing is smaller than any fixed power of the viscosity.

The difference between the two arguments is most visible in the late normal equation. A source in $L^2$ gains a factor $\delta = (\nu/|k|)^{1/3}$ over one in $H^{-1}$. This gain alone leaves a loss when two derivatives fall on the tilt. At the endpoint we keep the curvature inside the pairing with the adjoint solution. Its tangential derivative can then be transferred to the test, while cancellation across the critical level controls the normal integral. The roll terms require a further half derivative in the tangential variable.

Sections~\ref{sec:airy}--\ref{sec:rough} and~\ref{sec:mean} are common to both proofs. Section~\ref{sec:early-endpoint} sharpens the early product estimates of Section~\ref{sec:early-76}. For the late linear estimate, Sections~\ref{sec:scaled}--\ref{sec:time-endpoint} use the scalar inverses, wall formulas and time decomposition developed in Sections~\ref{sec:tilted-76}--\ref{sec:time-76}. Both proofs use the nonlinear continuation argument of Section~\ref{sec:completion}.

Constants may depend on the fixed periods $(L_x,L_z)$ and may change from line to line. We decrease $c,\nu_0$ finitely many times. On nonzero streamwise modes, write
\[
  k = \frac{2\pi n}{L_x} \ne 0, \qquad a = |k|, \qquad \ell = \frac{2\pi m}{L_z}, \qquad
  K = (k^2 + \ell^2)^{1/2}, \qquad D = \partial_y,
\]
and set $D_K = (D,K)$, $\Delta_K = D^2 - K^2$. Thus $K \ge a \gtrsim 1$. On one $x$-mode, $\nabla,\Delta,H^s$ include the Fourier derivative $ik$ unless applied to an $x$-independent mean coefficient. Put
\[
  L = \delta^{-1} = (a/\nu)^{1/3}, \qquad \mu = a\delta = \nu L^2, \qquad m = \mu + \nu K^2.
\]
All paired complex energy identities take real parts unless indicated. Spacetime norms list time first, and weighting multiplies the function before taking the norm. An unadorned spatial norm $\|\cdot\|$ denotes $L^2$.

\smallskip\noindent\emph{The Stokes operator and local solutions.}
Let $P$ be the orthogonal projection onto solenoidal velocities of zero normal trace. The orthogonal complement consists of gradients, by solving the weak Neumann problem against $H^1$ tests. $P$ acts boundedly on $H^1$. We differentiate the weak problem tangentially for the tangential gradients of the gradient part, then use its divergence for the last derivative. The Dirichlet Stokes operator $A$ is obtained from the closed form $\int\nabla u:\nabla\bar v$ on solenoidal $H^1_0(\Omega)$. This space is dense in $PL^2(\Omega)$. On a nonzero horizontal mode, write the horizontal velocity in the frequency direction and its perpendicular. The longitudinal component is $iD u^2/K$, so approximation of $u^2\in H^1_0$ by compactly supported functions and of the transverse component in $L^2$ suffices, while the constant mode is immediate. Compactness and Poincar\'e give an orthonormal eigenbasis, a spectral gap, and $\|A^{1/2}u\| = \|\nabla u\|$.

We record the elliptic estimate $\|u\|_{H^2} \lesssim \|Au\|$ used below. On each nonzero horizontal mode, the form equation with forcing $f = Au$ gives $K\|D_K u\| \le \|f\|$. For the transverse component the ODE gives the missing second derivative directly. For the longitudinal component put $\phi = u^2$. Solenoidal tests built from a compactly supported normal test give
\[
  -\Delta_K^2 \phi = -K^2 f^2 - D(iK f_\parallel)
\]
in the interior, with $\phi = D\phi = 0$ at the walls. For $w = \Delta_K\phi$, we first solve for $w_D$ with zero wall values by the Dirichlet form. Then it satisfies $\|D_K w_D\| \lesssim K\|f\|$. The difference $w - w_D$ is harmonic and its $L^2$ norm is $O(\|f\|)$ by the form estimate and divergence. For such a harmonic $h$, $\|Dh\| \lesssim K\|h\|$, by integrating the squares of $\cosh(Ky),\sinh(Ky)$ and using the positive frequency gap. This controls $D^3\phi/K$.

Including the zero mode by direct integration proves $\|u\|_{H^2} \lesssim \|Au\|$. The converse follows by integration by parts, so $D(A) = H^2(\Omega)\cap H^1_0(\Omega)\cap PL^2(\Omega)$. For an unprojected forcing, the pressure gradient is the difference of the forcing and $-\Delta u$.

Higher integer estimates follow by tangential differentiation, then successively using $Du^2 = -\divop_h u_h$, the normal equation for the next pressure derivative, and the horizontal equations for $D^2 u_h$. The same arguments apply to the two-dimensional roll. Dirichlet and homogeneous Neumann scalar estimates follow mode by mode by integration by parts and the same recovery of higher derivatives. Fractional embeddings $D(A^{s/2}) \hookrightarrow H^s$, $0 \le s \le 2$, follow by interpolation of the endpoints.

For a projected $L^2_t L^2$ source, the Stokes initial-value problem is solved in this eigenbasis. Testing with $Au$, then using the equation, controls $C H^1 \cap L^2 H^2$ and $u_t \in L^2 L^2$ at fixed $\nu > 0$, with continuity following from the same estimate on spectral tails. On a time interval of length $l$, $L^6$--$L^3$ H\"older gives
\[
  \|f\cdot\nabla g\|_{L^2 L^2}
  \lesssim l^{1/4}\|f\|_{L^\infty H^1}\|g\|_{L^\infty H^1}^{1/2}\|g\|_{L^2 H^2}^{1/2},
\]
while the two linear Couette terms cost at most $C l^{1/2}\|u\|_{L^\infty H^1}$. Applying these bounds and their bilinear difference versions gives a contraction for small $l$ on twice the Stokes solution bound, uniformly for bounded $H^1$ data at fixed viscosity, yielding uniqueness and continuation as long as $\|u\|_{H^1}$ remains bounded. The pressure gradient is recovered from the unprojected equation.

Positive-time smoothing follows on rays of complex time with $|\arg h| \le \pi/4$, where the same estimates hold with $\nu$ replaced in energy by $\nu/\sqrt{2}$ and unit-modulus phases on sources. For holomorphy inside the sector we use the following bound. The Stokes semigroup from $L^{3/2}$ to $D(A^{1/2})$ costs $C(\nu|h|)^{-3/4}$ by duality from $D(A^{1/4}) \hookrightarrow L^3$, and the nonlinearity maps $H^1\times H^1 \to L^{3/2}$, giving locally uniform holomorphic iteration in $H^1$ coinciding with the real solution by uniqueness of the mild contraction.

Cauchy estimates yield all time derivatives in $H^1$ off $t=0$. At a.e.\ positive time $u \in H^2$. On compact positive intervals, the elliptic bound absorbs $C_\nu\|u\|_{H^1}^{3/2}\|u\|_{H^2}^{1/2}$ using the time-derivative bound, and continuity into $H^2$ follows on differences. Differentiating the elliptic equation in time by difference quotients gives $H^2$ for every time derivative by induction, and higher spatial regularity follows from multiplication and the integer elliptic estimates. This argument uses only the velocity trace at the initial time.

\section{The Airy primitive and the two wall moments}\label{sec:airy}

A homogeneous correction at one wall must change the normal derivative there by a prescribed amount and have little effect at the opposite wall. To obtain a lower bound on its own wall moment we need decay with prefactor one. This is why we estimate the logarithmic derivative of the right primitive along $z \mapsto z + t$ for $t \ge 0$.

For related estimates see~\cite[Appendix~8, Lemmas~8.1--8.3]{CLWZ20}, \cite[Appendix~A]{BH20} and~\cite[\S5.1, Lemma~5.1]{CWZ24}. Colbrook and Tretter~\cite[Theorem~11.1]{CT26} give the quantitative bound $-\Re(A'(z)/A(z)) \ge 0.48$ for $\Im z \le 0$. We need a strip extending to $\Im z \le \eta$. The finite part of our argument is an integer enclosure on $[-16,16]$.

\begin{lemma}[Airy primitive]\label{lem:airy}
There exists an entire function $f$ solving $f'' = iz f$, decaying to the right on horizontal lines, whose right primitive $F(z) = \int_0^\infty f(z+s)\,ds$ satisfies, for some fixed $\eta > 0$ on $\Im z \le \eta$,
\[
  F \ne 0, \qquad
  |f/F| \lesssim 1 + \sqrt{|z|}, \qquad
  \Re(f/F) \gtrsim 1 + \sqrt{|z|}.
\]
\end{lemma}

\begin{proof}
We define the Airy solution by integrating $\exp(t^3/3 - e^{i\pi/6}zt)\,dt$ from infinity on the ray of angle $-\pi/4$ to $0$ and out on the ray of angle $\pi/4$. Differentiation and integration by parts yield $f'' = iz f$. Rotating at $z=0$ to angles $\pm\pi/3$ shows $f(0) \ne 0$, and shifting the vertex to $1$ along parallel rays yields exponential decay (including all derivatives) locally uniformly in $\Im z$. All closing arcs vanish by cubic decay.

On $\Im z \le 0$, testing $f'' = izf$ to the right against $\bar f$ gives $f \ne 0$ and $\Re q \ge 0$ for $q = -f'/f$, since $\Re(iz) \ge 0$. Hence $u(t) = f(z+t)/f(z)$ satisfies $|u(t)| \le 1$. Write $r = \sqrt{iz}$ with $\Re r > 0$ for $z \ne 0$. Integrating $(-\partial_t^2 + r^2)u = -it u$ against $\exp(-rt)$ gives
\[
  |q - r| \le \int_0^\infty t\exp(-t\Re r)\,dt \le \frac{2}{|z|}.
\]
Consequently $\Re q \ge 1$ for $|z| \ge 5$, and $\Re q \ge 7/4$ for $|z| \ge 8$. At radius $R = |z| \ge 16$, the first segment of length $R/2$ along the ray $z+t$ has decay rate at least $7/4$. Thereafter the rate is at least $1$ except on a set of length at most $10$ where it is nonnegative. Moving those ten exceptional units to the start of the second segment gives
\[
  \int_0^\infty t|u(t)|\,dt
  \le \frac{16}{49} + \left(\frac{11R}{2} + 61\right)e^{-7R/8} < \frac{1}{2},
\]
as the final expression decreases for $R \ge 16$. Testing $(-\partial_t^2 + r^2)(u - e^{-rt}) = -it u$ against $(1 - e^{-rt})/r^2$ now gives
\begin{equation}\label{eq:airy-tail}
  B = \frac{F}{f}, \qquad \left|B - \frac{1}{r}\right| \le \frac{1}{R}.
\end{equation}
In particular $\Re B > 0$ throughout the exterior $|z| \ge 16$, $\Im z \le 0$.

For the finite segment $[-16,16]$, we propagate two solutions of the same linear system. We normalize $f(16) = 1$ and initialize $v = (f,-f',F)$ at
\[
  \bigl(1,\; 2.828(1+i),\; 0.1767(1-i)\bigr).
\]
By~\eqref{eq:airy-tail} and the slope bound, the true vector differs by $(0,\epsilon_q,\epsilon_B)$ with $|\epsilon_q| \le 0.13$ and $|\epsilon_B| \le 0.064$. We also propagate a second vector $w$ starting at $(0,1,0)$. By linearity the true vector equals the first propagated vector plus $\epsilon_q w + (0,0,\epsilon_B)$. With step $h = 1/256$, starting at $jh$, the Taylor terms at displacement $-h$ (with powers of $h$ included) obey
\[
  f_m = \frac{h g_{m-1}}{m}, \qquad
  g_m = \frac{ih^2(j f_{m-1} - f_{m-2})}{m}, \qquad
  F_m = \frac{h f_{m-1}}{m}, \qquad g = -f', \quad f_{-1} = 0.
\]
We equip triples with the norm $\max(|f|, |g|/4, |F|)$. On real steps growth is bounded by $(1 - 4h)^{-1}$ by the ODE, and on a complex disk of radius $1/4$ growth is at most $\exp((16+1/4)/16) < 4$. Thus Cauchy's estimate after order $100$ costs at most $8(4h)^{101}$ times the starting norm. On the lattice of unit $10^{-155}$, flooring real and imaginary parts at each division incurs less than two units in norm, and induction shows each Taylor term has error at most four units since the summed recurrence coefficients are bounded by $4h + h^2 < 1/2$. These bounds give the error radius in \texttt{step}.

At each leftward step, if $M$ bounds the norm of the true vector at the right endpoint, enlarging the radii of $f$ and $F$ by $4hM/(1-4h)$ and $hM/(1-4h)$ encloses the entire closed cell $[(j-1)h, jh]$. For centers $f_c,F_c$ and enlarged radii $E_f,E_F$, the integer check verifies on every one of the $8{,}192$ cells covering $[-16,16]$ that
\[
  \Re(\overline{f_c}F_c) > |f_c|E_F + |F_c|E_f + E_f E_F,
\]
where \texttt{verify.py} rounds square roots upwards in the error terms. Thus $\Re B > 0$ on $[-16,16]$, and the minimum principle for the harmonic function $\Re B$ on the lower half-disk yields $\Re B > 0$ throughout $\Im z \le 0$.

To extend to a fixed strip $0 \le \Im z \le \eta$, we use the half-line bound
\[
  \|w\|_2 + \|w'\|_2 + \|(t+\Re z)w\|_2 \lesssim \|(-\partial_t^2 + i(z+t))w\|_2
\]
for decaying $w$ with $w(0) = 0$. At $\Im z = 0$, we combine real energy with the imaginary test using $\sign(t+\Re z)$ linearly interpolated across $[-1,1]$. The interior mass is bounded by $4\|w\|\|w'\|$ and the exterior by $C(\|w\|\|\mathrm{RHS}\| + \|w\|\|w'\|)$, giving the first two terms by Young's inequality. Squaring the equation and integrating the real cross term (at cost $2\|w\|\|w'\|$) yields the third.

Absorbing $\eta w$ extends the estimate to $0 \le \Im z \le \eta$ and shows $f \ne 0$ there. Applying it to $u - e^{-rt}$ for large $R$ with $\Re r \gtrsim \sqrt{R}$ gives source norm $O(R^{-3/4})$, and the left-hand side controls $L^1$ by Cauchy--Schwarz, so $B = 1/r + O(R^{-3/4})$. Continuity on the remaining compact rectangle gives the asserted strip after shrinking $\eta$. Inverting $B$ proves Lemma~\ref{lem:airy}.
\end{proof}

\begin{lemma}[Two-wall homogeneous profiles]\label{lem:two-walls}
Let the complex spectral parameter be $h - ik\lambda$, with $\lambda \in \R$ and $-b_*\mu \le h \le 1$ for sufficiently small $b_* > 0$. Consider
\[
  \calR = -\nu\Delta_K + ik(y-\lambda) + h.
\]
For $j = \pm 1$, put $M_j = a|j-\lambda|$ and $H_j = L + K + \sqrt{(M_j + |h|)/\nu}$. There exist solutions $w_j$ of $\calR w_j = 0$ satisfying
\begin{equation}\label{eq:wall-prof}
  |w_j(y)| \le C H_j \exp\bigl(-c_0 H_j|y-j|\bigr),
  \qquad
  \|D_K \Delta_{K,D}^{-1} w_j\| \le C\sqrt{\delta},
\end{equation}
where $D$ in the inverse subscript denotes homogeneous Dirichlet data. Their two wall moments, obtained by integrating against $h_i(y) = \sinh(K(1+iy))/\sinh(2K)$ for the real wall index $i = \pm 1$, form a $2\times 2$ matrix with diagonal entries bounded above and away from zero and off-diagonal entries bounded by $C\delta$.
\end{lemma}

\begin{proof}
By conjugation we may take $k = a > 0$. At the bottom wall ($j=-1$) set $r = 1+y$, $z = L(-1-\lambda) - i(\nu K^2+h)/\mu$, and $\Omega(r) = F(z+Lr)/F(z)$. At the top wall ($j=1$) set $r = 1-y$, $z = L(\lambda-1) - i(\nu K^2+h)/\mu$, and conjugate this ratio. Define $w_j = -\partial_r \Omega$. The Airy ODE yields $\calR w_j = 0$. Integrating the logarithmic derivative in Lemma~\ref{lem:airy} yields $|\Omega(r)| \le \exp(-c_0 H_j r)$ with prefactor $1$. Indeed $L(1+\sqrt{|z|}) \asymp H_j$, and $\int_0^s \sqrt{|z+t|}\,dt \gtrsim s\sqrt{|z|}$ by splitting at $s = |z|/2$ and, for larger $s$, using the portion where $|z+t| \ge s/4$.

Differentiating gives the first bound in~\eqref{eq:wall-prof} after lowering $c_0$, and integration by parts against a Dirichlet test yields the second bound. With $H(r) = \sinh(K(2-r))/\sinh(2K)$, the diagonal modulus is at least
\[
  1 - \int_0^2 |H'(r)|e^{-c_0 H_j r}\,dr
  = \int_0^2 H(r) c_0 H_j e^{-c_0 H_j r}\,dr \gtrsim 1,
\]
since $H(r) \ge e^{-1}/2$ on $0 \le r \le 1/(1+K)$. The opposite-wall test satisfies $H(2-r) \le r/2$ by convexity, making the off-diagonal entries $O(\delta)$. Thus the moment matrix is uniformly invertible for small $\nu_0$, and the two profiles span the homogeneous solution space.
\end{proof}

By Green's identity, the two moments (up to one sign) are the wall derivatives of $\Delta_{K,D}^{-1} w_j$. Hence a prescribed derivative pair in the homogeneous clamped correction costs at most $C\sqrt{\delta}$ times its magnitude in the gradient of the Dirichlet inverse.

\subsection{Spectral exclusion and the forced evolution}\label{sec:spectral}

For a fixed smooth real mean $V(y,z)$, put
\[
  A_V v = -\nu A v - P\bigl(V\partial_x v + (v_c\cdot\nabla V)e_1\bigr),
  \qquad v_c = (v^2,v^3).
\]
On the nonzero $x$-frequency subspace at fixed $\nu > 0$, the perturbation from $-\nu A$ is bounded from $D(A^{1/2})$ to $L^2$. For large $|\zeta|$ in $|\arg\zeta| \le 3\pi/4$, the spectral theorem gives $O(|\zeta|^{-1})$ and $O_\nu(|\zeta|^{-1/2})$ bounds for $(\zeta+\nu A)^{-1}$ into $L^2$ and $D(A^{1/2})$, respectively, so the Neumann series gives the same bounds for the compact resolvent $(\zeta - A_V)^{-1}$. Elsewhere the Fredholm alternative reduces invertibility to excluding eigenvectors, which are smooth by elliptic regularity.

Whenever $\|\nabla V\|_\infty < 2$, energy excludes $\Re\zeta > 1$. For pure Couette $V = y$, applying $\Delta$ to the normal equation gives $\calR\Delta_K v^2 = 0$ with both moments vanishing. Lemma~\ref{lem:two-walls} forces $v^2 = 0$. The horizontal curl obeys the scalar Dirichlet equation excluded by~\eqref{eq:1d-base} for $-b_*\mu \le h \le 0$ and by energy for $h \ge 0$, and divergence forces $v = 0$. For variable $V$, exclusion is proved in Sections~\ref{sec:frozen-76} and~\ref{sec:time-endpoint}.

We explain how the resolvent bound will be used. Once $\Re\zeta \ge -b$ ($b > 0$) has been excluded and a resolvent bound holds on $\Re\zeta = -b$, any smooth time forcing compactly supported in $(0,\infty)$ admits a solution by Laplace inversion on a far-right vertical line. Local Stokes iteration and exponential energy bounds at fixed viscosity justify this representation. Rapid decay of the transformed source in vertical slabs and Cauchy's theorem shift the contour to $\Re\zeta = -b$, proving the weighted $L^2_t$ estimate by Plancherel for every spatial Hilbert norm bounded by the resolvent. Energy on finite intervals identifies the limits. By causality we may truncate the source at the right endpoint of the interval of interest. For initial data smooth at positive time, multiplying by a time cutoff rising on a compact positive interval reduces tail integrability to the zero-data case. The same argument holds for the scalar generator, with $b$ either a sufficiently small fixed multiple of $\nu^{1/3}$ or zero.

\section{One-dimensional scalar estimates}\label{sec:1d}

The normal equation will require two different scalar tests. The adjoint data used for wall moments need not vanish at the walls, whereas the data used in the energy pairing do vanish there.

In this section norms without time subscripts are in $y$, and $h = -b$ with $0 \le b \le b_*\mu$. Let $q = \calR^{-1} f$ satisfy homogeneous Dirichlet boundary conditions, and recall $m = \mu + \nu K^2$. The basic bound for general $f$ is
\begin{equation}\label{eq:1d-base}
  m\|q\| + \sqrt{\nu m}\,\|D_K q\| + \nu\|\Delta_K q\| \le C\|f\|.
\end{equation}
For $b = 0$, real energy gives $\nu\|D_K q\|^2 \le \|f\|\|q\|$. Multiplying by the imaginary-part weight $\sign(k(y-\lambda))$ linearly interpolated over $|y-\lambda| < L^{-1}$ controls $\mu\int_{|y-\lambda|\ge L^{-1}} |q|^2$ up to $C\|f\|\|q\| + C\nu L\|Dq\|\|q\|$, while the interior integral times $\mu$ is at most $C\mu L^{-1}\|q\|\|Dq\|$ by one-dimensional interpolation. Since $\mu = \nu L^2$, Young's inequality gives the first two terms of~\eqref{eq:1d-base}. Testing with $-\Delta_K q$ yields $\nu\|\Delta_K q\|^2 \le \|f\|\|\Delta_K q\| + a\|q\|\|Dq\|$ with $a^2\nu = \mu^3$. Absorbing $bq$ for small $b_*$ proves~\eqref{eq:1d-base}, and Fredholm solvability follows.

Next, for $B = \|D_K f\|$ \emph{without} any boundary restriction on $f$,
\begin{equation}\label{eq:1d-grad}
  m^{1/2}\|q\| + \sqrt{\nu}\,\|D_K q\| \le C(aK)^{-1/2} B.
\end{equation}
For $K \ge L$ this follows from~\eqref{eq:1d-base} since $\nu K^3 \ge a$. For $K < L$, choose a smooth cutoff $\chi$ vanishing at $\pm 1$, equal to $1$ outside wall strips of width $L^{-1}$, with $|\chi'| \le CL$, and set $q_1 = \chi f/(\mu + ik(y-\lambda))$. Direct integration and differentiation give
\[
  \|f\|_\infty \le C K^{-1/2}B, \qquad
  \|q_1\| \le C\mu^{-1} L^{-1/2} K^{-1/2} B, \qquad
  \|D_K q_1\| \le C\mu^{-1} L^{1/2} K^{-1/2} B.
\]
The remainder $q - q_1$ solves the Dirichlet problem with source $(1-\chi)f + (\mu + b - \nu K^2)q_1 + \nu D^2 q_1$. The first two pieces have combined $L^2$ norm at most $C(LK)^{-1/2} B$, while for a source $Dg$, duality in~\eqref{eq:1d-base} and real energy give
\[
  m^{1/2}\|\calR^{-1} Dg\| + \sqrt{\nu}\,\|D_K\calR^{-1} Dg\| \le C\nu^{-1/2}\|g\|.
\]
This proves~\eqref{eq:1d-grad}.

If $f(\pm 1) = 0$, we also obtain the negative-order estimate
\begin{equation}\label{eq:1d-neg}
  \|q\|_{-1,K} := \sup_{\psi \in H^1_0,\ \|D_K\psi\|\le 1} |\langle q,\psi\rangle|
  \le C(aK)^{-1} B.
\end{equation}
For $K \ge L$ this follows from~\eqref{eq:1d-base}. For $K < L$, we take $q_1$ as above with $\chi \equiv 1$. Pairing the two remainder sources against the adjoint solution for $\psi$ via~\eqref{eq:1d-grad} costs at most
\[
  C\Bigl[(LK)^{-1/2}(\mu a K)^{-1/2}
         + \nu\mu^{-1} L^{1/2} K^{-1/2}(\nu a K)^{-1/2}\Bigr] B
  \le C(aK)^{-1} B.
\]
For $q_1$ we extend $f,\psi$ by zero. On $|y-\lambda| > 1/K$ the reciprocal is bounded by $K/a$ and we use both $L^2$ norms. On the symmetric interval $|y-\lambda| \le 1/K$, we subtract $(f\bar\psi)(\lambda)$ from the numerator, leaving an error bounded by $C K^{-1/2} B |y-\lambda|^{1/2}$, while the constant pairs with the reciprocal with integral of modulus at most $\pi/a$. This yields~\eqref{eq:1d-neg}.

We record two consequences. First, for $(\partial_t - \nu\Delta_K + iky)q = f$ with $q|_{\pm 1} = 0$, define
\[
  \calY(q) = \|q\|_{L^\infty_t L^2} + \sqrt{m}\,\|q\|_{L^2_t L^2} + \sqrt{\nu}\,\|D_K q\|_{L^2_t L^2}.
\]
In~\eqref{eq:1d-time} and Section~\ref{sec:rough}, spacetime norms on both sides implicitly include the early weight $e^{bt}$ with $b = \sigma\nu^{1/3}$ chosen so that $b \le b_*\nu^{1/3}/2$ and $b \le \min(1/8, b_*/2)\mu$ on every nonzero mode. For $f = f_0 + f_D$ with $f_D|_{\pm 1} = 0$,
\begin{equation}\label{eq:1d-time}
  \calY(q) \le C\Bigl[\|q(0)\| + m^{-1/2}\|f_0\|_{L^2_t L^2}
                     + (aK)^{-1/2}\|D_K f_D\|_{L^2_t L^2}\Bigr].
\end{equation}
For zero data, \eqref{eq:1d-base}--\eqref{eq:1d-neg} and Plancherel give the integrated terms, and real energy applied separately to each response (pairing $f_D$ via~\eqref{eq:1d-neg}) gives the supremum. For the initial response, the unweighted norm is nonincreasing. Energy handles $[0,1/m]$, after which multiplying by a smooth cutoff rising from $0$ to $1$ on $[0,1/m]$ with slope $O(m)$ reduces the tail to the zero-data estimate with forcing cost $C\|q(0)\|$. Thus~\eqref{eq:1d-time} holds on truncated intervals as well.

Second, for $\calR\Delta_K\phi = f_1 + D f_2$ with $\phi|_{\pm 1} = 0$ and $K \le L$, we claim
\begin{equation}\label{eq:1d-clamp}
  \sqrt{K}\,\|D_K\phi\|
  \le C\left[(\nu a)^{-1/2}\bigl(\|f_2\| + L^{-1}\|f_1\|\bigr)
             + \sum_\pm |D\phi(\pm 1)|\right].
\end{equation}
We first choose the particular solution whose vorticity $w = \Delta_K\phi$ vanishes at the walls. Pairing $w$ against a unit $D_K$-norm test $\psi$ by solving the adjoint Dirichlet problem via~\eqref{eq:1d-grad} bounds $\sqrt{K}\|w\|_{-1,K}$ by the first term on the right. The wall derivatives of $\Delta_{K,D}^{-1} w$ are (up to signs) pairings with $h_\pm(y) = \sinh(K(1\pm y))/\sinh(2K)$. Since $\|D_K h_\pm\| \le C\sqrt{K}$, the same duality bounds these traces by the first term. Adjusting both wall derivatives using Lemma~\ref{lem:two-walls} (with $\sqrt{K/L} \le 1$) and invoking uniqueness of the clamped problem proves~\eqref{eq:1d-clamp}.

\section{Rough-data linear Couette estimate}\label{sec:rough}

The initial velocity determines the Laplacian of the normal component in the channel, but gives no trace of that Laplacian at the walls. We extend it backwards in time. The price of this extension is a pair of wall moments, for which the preceding scalar estimates suffice.

Consider $v_t = A_y v + P f$ with $P_0 v = 0$, retaining the early weight $e^{bt}$ from Section~\ref{sec:1d}. On each mode $(k,\ell)$ with $k \ne 0$, set
\begin{gather*}
  B_0 = \|D_K v(0)\| + \nu^{-1/2}\|(f^2,f^3,(a/K)f^1)\|_{L^2_t L^2}, \\
  \phi = v^2, \qquad w = \Delta_K\phi, \qquad \omega = ikv^3 - i\ell v^1,
\end{gather*}
where $f$ is taken before Leray projection, and write $f_* = (f^2,f^3,(a/K)f^1)$. Applying $\Delta_K$ to the normal equation eliminates the pressure and gives
\begin{equation}\label{eq:os-w}
  (\partial_t - \nu\Delta_K + iky)w = -K^2 f^2 - D(ik f^1 + i\ell f^3),
  \qquad \phi = D\phi = 0 \text{ at } y = \pm 1,
\end{equation}
since the commutator $2ikD\phi$ cancels the linear pressure term. Divergence $D^2 v^2 = -ik Dv^1 - i\ell Dv^3$ gives $\|w(0)\| \le C K B_0$ directly from $H^1$ velocity data, without any wall-vorticity assumption. We claim
\begin{equation}\label{eq:rough-phi}
  \sqrt{aK}\,\|D_K\phi\|_{L^2_t L^2}
  + K\|D_K\phi\|_{L^\infty_t L^2}
  + \sqrt{\nu}\,K\|w\|_{L^2_t L^2}
  \le C K B_0.
\end{equation}

For $K \le L$, we truncate the physical forcing at the right endpoint of the interval. For negative time $t = -s < 0$, we extend $w_0 = w(0)$ by zero to $\R$ and set
\[
  g_s = e^{\nu s\partial_y^2} w_0, \qquad
  w(-s,y) = e^{-\mu s + iksy} g_s(y), \qquad
  \phi(-s) = \Delta_{K,D}^{-1} w(-s).
\]
This continuation is continuous in $L^2$ at $t=0$ by strong continuity of the heat semigroup and the bound on $w(0)$, so no distributional impulse occurs at $t=0$. On $t < 0$, the right-hand side of~\eqref{eq:os-w} decomposes as $f_1 + D f_2$ with
\[
  f_1 = (\mu + \nu K^2)w + \nu iks e^{-\mu s + iksy} Dg_s,
  \qquad
  f_2 = -\nu e^{-\mu s + iksy} Dg_s - \nu Dw.
\]
Heat energy and $\nu a^2 = \mu^3$ yield
\[
  \|f_2\|_{L^2_{t<0} L^2} + L^{-1}\|f_1\|_{L^2_{t<0} L^2} \le C\sqrt{\nu}\,\|w_0\|,
\]
using $\|\sqrt{\nu} Dg_s\|_{L^2_s L^2} \le C\|w_0\|$, $as e^{-\mu s} \le CL$, and $\nu a\|s e^{-\mu s}\|_{L^2_s} \le C\sqrt{\nu}$. The exponential weight $e^{bt}$ only decreases on $t < 0$.

Nonzero wall moments of $\phi$ occur only on $t < 0$. The zero extensions of $h_\pm$ to $\R$ have bounded variation and $O(1)$ supremum, so $\|h_\pm(\cdot+r) - h_\pm\|_2 \le C|r|^{1/2}$. Substituting $y = x + r$ in the Gaussian integral $\int h_\pm(y)e^{iksy} g_s(y)\,dy$ and replacing $h_\pm(x+r)$ by $h_\pm(x)$ yields
\[
  e^{-\nu a^2 s^3}\int h_\pm(x) e^{iksx} w_0(x)\,dx
\]
up to an error bounded by $C(\nu s)^{1/4}\|w_0\|$ via Cauchy--Schwarz and the Gaussian moment. Multiplying by $e^{-\mu s}$, the main term has $L^2_s$ norm at most $C a^{-1/2}\|w_0\|$ by Plancherel, and the error obeys the same bound because $\nu^{1/4}\mu^{-3/4} = a^{-1/2}$.

We now apply~\eqref{eq:1d-clamp} via temporal Fourier transform to the weighted extension. Here $t > 0$ contributes $CK\|f_*\|_{L^2_t L^2}$ to $f_2, L^{-1}f_1$. Multiplication by $\sqrt{a}$ proves the first term of~\eqref{eq:rough-phi} uniformly in the truncation by density in the distributional equation in $y$. Section~\ref{sec:spectral} justifies integrability for positive time.

For every $K$, testing~\eqref{eq:os-w} against $-\phi$ and integrating by parts using clamping gives for the weighted unknowns
\[
  \tfrac{1}{2}\partial_t\|D_K\phi\|^2 + \nu\|w\|^2
  \le \bigl(a/(2K) + b\bigr)\|D_K\phi\|^2 + C K\|f_*\|\|D_K\phi\|,
\]
with $K\|D_K\phi\| \le \|w\|$. If $K \ge L$, then $a/K \le \nu K^2$ and $b \le \nu K^2/8$, so energy yields all three terms of~\eqref{eq:rough-phi}. If $K < L$, then $b \lesssim a/K$, and the already proved first term yields the remaining two. In particular,
\begin{equation}\label{eq:rough-phi-l2}
  \|D_K\phi\|_{L^2_t L^2}
  \le C\min\bigl\{\sqrt{K/a},\, \nu^{-1/2}/K\bigr\} B_0
  \le C\mu^{-1/2} B_0.
\end{equation}

The Squire vorticity $\omega$ satisfies the Dirichlet scalar equation with forcing $i\ell\phi + ikf^3 - i\ell f^1$. Applying~\eqref{eq:1d-time} with $f_D = i\ell\phi$ and using~\eqref{eq:rough-phi} gives $(a/K)\calY(\omega) \le C B_0$, since $K/\sqrt{m} \le \nu^{-1/2}$ and $(a/K)|\ell|(aK)^{-1/2}\sqrt{K/a} \le 1$. We recover $v_h = (v^1,v^3)$ from the orthogonal rows $(ik,i\ell)v_h = -D\phi$ and $(-i\ell,ik)v_h = \omega$. This gives, for $v_c = (v^2,v^3)$,
\begin{equation}\label{eq:rough-vel}
\begin{split}
  \|(av, Kv_c, D_K\phi)\|_{L^\infty_t L^2}
  &+ \sqrt{\mu}\,\|(av, Kv_c, D_K\phi)\|_{L^2_t L^2} \\
  &+ \sqrt{\nu}\,\|D_K(av, Kv_c, D_K\phi)\|_{L^2_t L^2}
  \le C B_0.
\end{split}
\end{equation}
In particular $K|v^3| \le |D\phi| + (a/K)|\omega|$, and likewise after differentiation.

\paragraph{The Stokes pressure in the physical gradient estimate.}
We first compute for smooth fields at positive times. The trace in the following calculation is needed only under a time integral.
In $Av = -\Delta v + \nabla q$, the correction $q$ is harmonic with Neumann data $Dq|_{\pm 1} = \Delta_K v^2|_{\pm 1} = -ik Dv^1 - i\ell Dv^3$. Because the Neumann kernels $\cosh(K(1\pm y))/(K\sinh(2K))$ have $L^2_y$ norm $O(K^{-3/2})$ and one-dimensional trace interpolation gives $\|Dv_h\|_{\partial} \lesssim \|D_K v\|^{1/2}\|Av\|^{1/2}$, setting $H = \|Av\|_{L^2_t L^2}$ gives
\[
  \|q\|_{L^2_t L^2} \le C K^{-1/2}\|D_K v\|_{L^2_t L^2}^{1/2} H^{1/2}.
\]
When we pair the weighted velocity equation with $Av$, the $-\Delta v$ part of the shear contributes at most
\[
  C\bigl(\|av\|_{L^2_t L^2} + \|D_K\phi\|_{L^2_t L^2}\bigr)\|D_K v\|_{L^2_t L^2}
  \le C\nu^{-2/3} B_0^2
\]
by skew-symmetry and~\eqref{eq:rough-vel}. Since $\divop(ikyv+\phi e_1)=2ik\phi$ and the normal boundary flux vanishes, integrating against $\nabla q$ by parts and using $\|a\phi\|_{L^2_t L^2} \le C\sqrt{a/K}\,B_0$ from~\eqref{eq:rough-phi} bounds the Stokes-pressure term by
\[
  2\|a\phi\|_{L^2_t L^2}\|q\|_{L^2_t L^2}
  \le C\nu^{-1/4} B_0^{3/2} H^{1/2}
  \le \frac{\nu}{4} H^2 + C\nu^{-2/3} B_0^2.
\]
The exponential weight costs $b\|D_K v\|_{L^2_t L^2}^2 \le C\nu^{-2/3} B_0^2$, and the forcing costs $\frac{\nu}{4}H^2 + C\nu^{-1}\|f\|_{L^2_t L^2}^2$. Stokes elliptic regularity therefore yields
\begin{equation}\label{eq:rough-h1}
  \nu^{1/3}\|v\|_{L^\infty_t H^1} + \nu^{5/6}\|v\|_{L^2_t H^2}
  \le C\bigl(B_0 + \nu^{-1/6}\|f\|_{L^2_t L^2}\bigr)
\end{equation}
on each mode. Both~\eqref{eq:rough-vel} and~\eqref{eq:rough-h1} extend by density to all $H^1_0$ velocity data and $L^2_t L^2$ inputs without imposing any wall condition on $w$.

\section{Early nonlinear closure at exponent \texorpdfstring{$7/6$}{7/6}}\label{sec:early-76}

The roll forces the streak already in the linearized equations. We allow the streak norm to grow linearly in time, but we must still control the derivative of that growing part in the equation for the nonzero modes.

\begin{lemma}[Early bootstrap at $d \le c\nu^{7/6}$]\label{lem:early-76}
Suppose $d \le c\nu^{7/6}$. On $[0,3T]$, the $\ell^2$-sum norm $X$ of the left-hand sides of~\eqref{eq:rough-vel} and~\eqref{eq:rough-h1} (with early weight $e^{bt}$) satisfies $X \le Cd$. Moreover, defining
\[
  M_R = M_t(R), \qquad
  M_s = \sup_{r\le t}(1+r)^{-1} M_r(s), \qquad
  M_r(q) = \|q\|_{L^\infty(0,r;H^1)} + \sqrt{\nu}\,\|q\|_{L^2(0,r;H^2)},
\]
we have $M_R + M_s \lesssim d$ throughout $[0,3T]$.
\end{lemma}

\begin{proof}
We estimate the solution on a compact initial interval of existence. Before projection the forcing of the nonzero modes is
\[
  f = -P_{\ne}\bigl(s\partial_x v + R\cdot\nabla v + v_c\cdot\nabla(s,R) + v\cdot\nabla v\bigr).
\]
By~\eqref{eq:rough-vel} and~\eqref{eq:rough-h1}, its cost in $X$ beyond $Cd$ is $C e^{-3}\|e^{bt}f_*\|_{L^2 L^2} + C e^{-1}\|e^{bt}f\|_{L^2 L^2}$ (recall $e = \nu^{1/6}$).

On each mode $(k,\ell)$, \eqref{eq:rough-vel} and one-dimensional interpolation in $y$ bound the weighted $L^2_t L^\infty_y$ norm of $v_c$ by $C e^{-2} a^{-1/6} K^{-1}$ times the corresponding modal summand. The squares of these frequency factors are summable since $\sum_\ell K^{-2} \lesssim a^{-1}$. Interpolating $\partial_x v$ between $L^2$ and $L^6$ likewise gives
\begin{equation}\label{eq:early-emb}
  \|e^{bt}v_c\|_{L^2 L^\infty} + \|e^{bt}\partial_x v\|_{L^2 L^3} \lesssim e^{-2} X,
  \qquad
  \|e^{bt}\partial_x v\|_{L^2 L^{12/5}} \lesssim e^{-3/2} X.
\end{equation}
Placing $v^1$ in $L^\infty L^6$, or $\nabla v$ in $L^\infty L^2$ for cross transport, gives
\begin{equation}\label{eq:early-self}
  \|e^{bt} v\cdot\nabla v\|_{L^2 L^2} \lesssim e^{-4} X^2.
\end{equation}
The mean variables solve the two-dimensional Navier--Stokes for $R$ and a transported heat equation for $s$ forced by $-P_0(v\cdot\nabla v)$ and (for $s$) the lift $-R^2$. Testing with the positive Stokes and Dirichlet operators gives
\begin{equation}\label{eq:early-mean}
  M_R \lesssim d + e^{-6} M_R^2 + e^{-7} X^2,
  \qquad
  M_s \lesssim d + M_R + e^{-6} M_R M_s + e^{-7} X^2,
\end{equation}
using $H^1\cdot\nabla H^2 \to L^2$ integrated in time and $\langle\nabla R^2,\nabla s\rangle$ on $[0,r]$.

For $R\cdot\nabla v$, we interpolate $R$ into $L^2 L^\infty$ via $H^{5/4}$ at cost $C(3T)^{3/8}\nu^{-1/8} M_R$ and pair with the weighted gradient in $L^\infty L^2$. For $s\partial_x v$, we place $s$ in $L^\infty L^{12}$ and use the second bound of~\eqref{eq:early-emb}. For $v_c\cdot\nabla R$, we use~\eqref{eq:early-emb} directly. Each weighted $L^2 L^2$ cost is bounded by $C e^{-4}(M_s + M_R)X$, as every logarithmic factor is paired with a strictly positive power of $e$.

For the remaining first-component product $v_c\cdot\nabla s$, we split $s = s_L + s_E$, where $s_L$ is the zero-data Dirichlet heat response to $-R^2$. The proof of~\eqref{eq:early-mean} gives
\[
  \sup\|s_E\|_{H^1} \lesssim d + e^{-6}(1+3T) M_R M_s + e^{-7} X^2.
\]
For $s_L$, we claim $\|\nabla s_L(t)\|_{L^\infty_y H^{-1/2}_z} \lesssim t M_R$. Before heat evolution, each $\ell$-mode of $\nabla R^2$ has $L^2_y$ norm bounded by the modal $H^1$ norm of $R$, and its $y$-derivative costs $C|\ell|$ times that norm via $DR^2 = -\partial_z R^3$. Interpolation bounds the $y$-supremum, and Neumann/Dirichlet heat evolutions contract the scalar supremum by reflection. Summing squared modal suprema and integrating in time gives the claim.

At fixed $(k,y)$, $\|fg\|_{H^{1/2}_z} \lesssim a^{-1}\|Kf\|_2\|Kg\|_2$ by $\|f\|_\infty \lesssim a^{-1/2}\|Kf\|_2$, the product rule, and interpolation between $L^2$ and $H^1$. Duality therefore controls $(a/K)(v_c\cdot\nabla s_L)$ in weighted $L^2 L^2$ by $C T M_R e^{-1} X$, while its unmultiplied cost is $C T e^{-2} M_R X$ by~\eqref{eq:early-emb} (which enters~\eqref{eq:rough-h1} with the smaller prefactor $e^{-1}$). For $s_E$ it suffices to use~\eqref{eq:early-emb}.

Setting $N = X + M_R + M_s$ and substituting the roll bound once into the streak bound yields
\[
  N \le C\bigl(d + e^{-7} N^2 + e^{-14} N^3\bigr),
\]
using for instance $e^{-3-2-6}(1+3T) \lesssim e^{-14}$. All norms are continuous on compact existence intervals by the strong theory and uniform tail summability from~\eqref{eq:rough-vel}--\eqref{eq:rough-h1}, and are $O(d)$ at $t=0$. For $d \le c e^7$ the two nonlinear terms can therefore be absorbed by continuity, and the local theory gives continuation.
\end{proof}

\section{Separation of the streamwise mean}\label{sec:mean}

A direct perturbative treatment of the mean would have to control the streak throughout the viscous time interval. Instead we let the roll drive its own streak exactly. At time $T$ we start the exact streamwise-independent mean system $(S,B)$ from the actual mean $(s(T),R(T))$ with the oscillatory forcing $-P_0(v\cdot\nabla v)$ deleted. Set $\tau = \nu(t-T)$, $\rho = \min(\sqrt{\tau},1)$, and $D_* = d/\nu$. We prove that for $t \ge 2T$ and some fixed $\eta > 0$,
\begin{equation}\label{eq:mean-smooth}
\begin{split}
  \|B\|_{H^j} &\le C d\,\rho^{1-j} e^{-\eta\tau}, \\
  \|S\|_{H^j} &\le C D_*\,\rho^{3-j} e^{-\eta\tau}, \qquad
  \|S_t\|_{H^j} \le C d\,\rho^{1-j} e^{-\eta\tau}, \qquad 1 \le j \le 4,
\end{split}
\end{equation}
together with $\sup_{t\ge T}(\|B\|_{H^1} + \nu\|S\|_{H^1}) \le Cd$, with no higher-order wall compatibility assumption.

We write $b = B/\nu$. In slow time $\tau$, $b$ solves unit-viscosity 2D no-slip Navier--Stokes and $S_\tau - \Delta S = -b^2 - b\cdot\nabla S$ (where $b^2$ is the normal component). Their initial $H^1$ sizes at $\tau = 0$ are $O(D_*)$ and $O(D_*\nu T)$ (under either Lemma~\ref{lem:early-76} or Lemma~\ref{lem:early-endpoint}, since $T > e^{-1}$). Repeating the Stokes/heat test of~\eqref{eq:early-mean} with a small exponential weight $e^{2\eta\tau}$ absorbed by Poincar\'e yields
\[
  \|e^{2\eta\tau}(b,S)\|_{L^\infty H^1 \cap L^2 H^2} \le C D_*.
\]
Without exponential weight on $[0,r]$ ($r \le 1$), integrating the lift term in $H^1$ improves the streak bound to $C D_*(\nu T + r)$.

The point of using complex time is to gain spatial derivatives without imposing higher boundary compatibility. From any real time $r_0 \ge 0$ there is a holomorphic complex-time continuation on the sector $|\arg h| < \pi/4$, $|h| < h_0$ (for a fixed $h_0 > 0$) obeying
\[
  \sup_{|h|\le l}\|b(r_0+h)\|_{H^1} \le C\|b(r_0)\|_{H^1},
  \qquad
  \sup_{|h|\le l}\|S(r_0+h)\|_{H^1} \le C\bigl(\|S(r_0)\|_{H^1} + l\|b(r_0)\|_{H^1}\bigr)
\]
for $l < h_0$. Indeed, the 2D Stokes and scalar heat semigroups map projected $L^{4/3}$ into $H^1_0$ with norm $C|h|^{-3/4}$ by duality from $D(A^{1/4}) \hookrightarrow L^4$, while $\|f\cdot\nabla g\|_{L^{4/3}} \le C\|f\|_{H^1}\|g\|_{H^1}$. Integrating along rays supplies $Cl^{1/4}$, closing a holomorphic contraction first for $b$ and then for $S$.

Cauchy's estimates on a disk of radius comparable to $\rho^2$ about $\tau \ge \nu T$ (starting a fixed fraction of $\rho^2$ earlier) yield, for every $j' \ge 0$,
\[
  \|\partial_\tau^{j'}(b,S)\|_{H^1} \le C_{j'} D_* e^{-\eta\tau}\rho^{-2j'}(1,\rho^2)
  \quad\text{componentwise}.
\]

For $H^2$ regularity, estimating $b_\tau$ in $L^2$ from the $H^1$ Cauchy bound would lose an extra $\rho^{-1}$. We apply the mild formula over a preceding interval of length comparable to $\rho^2$ to control $\partial_\tau^{j'}(b,S)$ in $H^{7/4}$. In two dimensions, $D(A^{1/16}) \hookrightarrow L^{16/7}$ and $H^1 \hookrightarrow L^{16}$ place $H^1\cdot\nabla H^1$ in the dual of $D(A^{1/16})$, giving kernel exponent $7/8 + 1/16 = 15/16 < 1$. Thus $b,S$ have $H^{7/4}$ norms bounded by $C\rho^{-3/4}$ times their local $H^1$ bounds on a smaller complex disk.

For $q \in \{b,S\}$ the local $H^1$ bound is $Q \in \{D_* e^{-\eta\tau}, D_* e^{-\eta\tau}\rho^2\}$. Its projected nonlinear forcing $F$ has $L^2$ size $O(D_*\rho^{-3/4}Q)$ by $H^{7/4}\hookrightarrow L^\infty$, with $\partial_\tau F$ costing $C\rho^{-2}$ by Cauchy.

In the mild integral for $Aq$ over length $l \asymp \rho^2$, we subtract the endpoint value $F(\tau)$ inside the integral. The operator $A e^{-hA}$ costs $C/h$ while $F(\tau-h) - F(\tau)$ gains $h/\rho^2$, and the constant integrates to $(I - e^{-lA})F(\tau)$. The lift forcing in $H^1$ contributes $Cl^{1/2}Q/\rho^2$, and the initial term costs $C\rho^{-1}Q$. Using finitely many nested disks, this establishes $H^2$ size $C\rho^{-1}Q$ and corresponding Cauchy bounds for time derivatives without identifying higher fractional domains at the boundary.

Finally, integer elliptic regularity in $H^1$ and $H^2$ gives $H^3$ and $H^4$ bounds $C\rho^{-2}Q$ and $C\rho^{-3}Q$, using $\|b\cdot\nabla q\|_{H^1} \le C\|b\|_{H^2}\|q\|_{H^2}$ and $\|b\cdot\nabla q\|_{H^2} \le C\|b\|_{H^2}\|q\|_{H^3}$. Multiplying by $\nu$ for physical time derivatives proves~\eqref{eq:mean-smooth}.

\paragraph{A common time of comparison.}
We call a quantity ``small to every order'' if it is bounded by $C_N d\,\nu^N$ for every integer $N \ge 0$, uniformly in the data ball. By Lemma~\ref{lem:early-76} (or Lemma~\ref{lem:early-endpoint}) and~\eqref{eq:early-self}, $v$ in $L^\infty H^1 \cap L^2 H^2$ and $P_0(v\cdot\nabla v)$ in $L^2 L^2$ are small to every order on $[T,3T]$ since $bT = \sigma(1+|\log\nu|)^2$.

The difference of the mean equations and the estimate~\eqref{eq:early-mean} on $[T,3T]$ show that the mean difference $(s,R) - (S,B)$ is likewise small to every order in $L^\infty H^1 \cap L^2 H^2$ (absorbing products linear in the roll difference at cost $Cd/\nu$ and estimating the roll difference acting on $S$ with polynomial loss $C\nu^{-1}(1+\sqrt{\nu}\|S\|_{L^2 H^2})$). In fact all these bounds retain the factor $d\exp(-bT)$ up to a fixed polynomial in $\nu^{-1}$. The roll difference is estimated first, so its lift into the streak incurs a loss in the inhomogeneous term only.

Averaging the squared $H^2$ norm of the full difference $w = u - (S,B)$ over $[2T,3T]$ selects a single time $t_1 \in [2T,3T]$ whose squared norm is at most twice the average, hence $\|w(t_1)\|_{H^2}$ is small to every order simultaneously for all $N$.

From now on $(S,B)$ is fixed, and in Sections~\ref{sec:tilted-76}--\ref{sec:time-76} (and later Sections~\ref{sec:scaled}--\ref{sec:time-endpoint}) we study the linear evolution
\[
  v_t + \nu Av + P\calD(t)v = g,
  \qquad
  \calD(t)v = (y+S)\partial_x v + B\cdot\nabla v + \bigl(v_c\cdot\nabla(y+S),\, v_c\cdot\nabla B\bigr).
\]
The actual difference satisfies this equation with $v = w$ and $g = -P(w\cdot\nabla w)$. Since $(S,B)$ is independent of $x$, the linear estimates apply mode by mode in $k$.

\section{The tilted normal equation and its wall moments}\label{sec:tilted-76}

The streak changes the level sets along which the shear is constant. Differentiation tangent to these sets commutes with the shear. In the normal equation the corresponding choice of velocity cancels the first derivatives arising from the pressure.

Throughout Sections~\ref{sec:tilted-76}--\ref{sec:frozen-76} we work at a single nonzero $x$-frequency with $\nu a^2 \le 1$, so $a \le e^{-3}$, $\delta = e^2 a^{-1/3}$, and $\mu = e^2 a^{2/3} \le 1$. Fix a time $t \ge t_1$, set $V = y + S$, $\kappa = V_z/V_y$, $Z = \partial_z - \kappa D$, and with $\lambda,h$ as in Lemma~\ref{lem:two-walls} define
\[
  \calL = -\nu\Delta + ik(V-\lambda) + h.
\]
Under the coordinate change $(Y,Z_0) = (V(y,z), z)$, both walls remain fixed and $Z = \partial_{Z_0}$. For $D_* \le ce$, \eqref{eq:mean-smooth} gives
\begin{equation}\label{eq:tilt-coeff}
\begin{split}
  \|\nabla S\|_{H^2} \lesssim ce, \qquad
  \|\nabla^2 S\|_\infty \lesssim ce, \qquad
  \|\nabla\kappa\|_\infty \lesssim ce, \\
  \|\kappa\|_{H^j} \lesssim ce\,\rho^{2-j} \quad (0\le j\le 3), \qquad
  \rho \gtrsim e^2,
\end{split}
\end{equation}
with $\kappa|_{\partial\Omega} = 0$. Here $\|\nabla^2 S\|_\infty$ uses $\|f\|_\infty \lesssim \|f\|_2^{1/2}\|f\|_{H^2}^{1/2}$, obtained by extending $S$ across each wall using four reflected dilates matching derivatives through order three (solving the Vandermonde system at $-1,-2,-3,-4$) with a smooth cutoff and splitting the Fourier integral at radius $\rho^{-1}$. Differentiating $(1+S_y)\kappa = S_z$ using $V_y \ge 1/2$ gives the $\kappa$ bounds.

The inverse Jacobian is bounded with bounded first derivatives, so norms through order two are uniformly equivalent in $(y,z)$ and $(Y,Z_0)$ (including $ik$). Denote by $M$ and $N$ the transformed mixed norms $L^\infty_Y L^2_{Z_0}$ and $L^2_Y L^\infty_{Z_0}$, always pulling back the indicated physical derivative \emph{after} differentiating. We shall use the two coefficients and estimates
\begin{equation}\label{eq:r1r2}
  r_1 = \frac{\kappa_y + \kappa\kappa_z}{V_y(1+\kappa^2)}, \qquad
  r_2 = \frac{\kappa_z - \kappa\kappa_y}{1+\kappa^2}, \qquad
  \|r\|_\infty + \|r\|_{H^1} \lesssim ce, \quad
  \|r\|_{H^2} \lesssim \frac{c}{e}, \quad
  \|\nabla r\|_M \lesssim c,
\end{equation}
where the bounds hold for $r \in \{r_1, r_2, \kappa_y, \kappa_z\}$ by~\eqref{eq:tilt-coeff} and $\|\nabla r\|_M \lesssim \|r\|_{H^1}^{1/2}\|r\|_{H^2}^{1/2}$. In particular $\|\Delta\kappa\|_4 \lesssim c$.

\begin{lemma}[Dirichlet inverse]\label{lem:dir-inv}
For $q = \calL_D^{-1} f$, set $J(f) = \|f\|_{L^2_z L^\infty_y} + \sqrt{\delta}\,\|\nabla f\|$ in physical coordinates. Then (and identically for the adjoint $\calL_D^{-*}$)
\begin{equation}\label{eq:dir-inv}
\begin{split}
  \mu\|q\| + \mu\delta\|\nabla q\| + \nu\|\Delta q\| + a\|(V-\lambda)q\| &\lesssim \|f\|, \\
  \mu\|q\| + \mu\delta\|\nabla q\| &\lesssim \sqrt{\delta}\,J(f), \\
  \mu\|q\| + \mu\delta\|\nabla q\| + \nu\|\Delta q\| &\lesssim \sqrt{\delta/a}\,\|\nabla f\| \qquad (f \in H^1).
\end{split}
\end{equation}
For a source of norm $E$ in the dual of the Dirichlet gradient norm, the first two terms are at most $C E/\delta$.
\end{lemma}

\begin{proof}
Replacing $y-\lambda$ by $V-\lambda$ in~\eqref{eq:1d-base} (where the interpolated sign has gradient $O(\delta^{-1})$ and the interior set at fixed $z$ has length at most $4\delta$) gives the first line, using $h_+\|q\| \le \|f\|$ when $h \ge 0$ and absorption when $h < 0$. Existence follows by Fredholm theory relative to $-\Delta$, and duality plus energy yields the dual-source estimate.

For the second line we take the cutoff approximation of~\eqref{eq:1d-grad} with denominator $\mu + h + ik(V-\lambda)$. Integrating its squared reciprocal along vertical lines bounds the approximation and its gradient by $C\sqrt{\delta}J(f)/\mu$ and $C J(f)/(\mu\sqrt{\delta})$, while the remaining sources cost $C\sqrt{\delta}J(f)$ in $L^2$ and $C\nu J(f)/(\mu\sqrt{\delta})$ in the dual gradient norm. Vertical interpolation and $a\delta \le 1$ give $J(f) \lesssim a^{-1/2}\|\nabla f\|$.

To include $\nu\|\Delta q\|$ in the third line, we normalize $\|\nabla f\| = 1$, set $Q = \|q\|$, $N_1 = \|\nabla q\|$, $H = \|\Delta q\|$, and $B = \sqrt{\delta/a}$. Testing with $-\Delta q$ and retaining the boundary term from integrating $f$ by parts yields
\[
  \nu H^2 \lesssim a Q N_1 + \mu N_1^2 + N_1 + a^{-1/2} N_1^{1/2} H^{1/2},
\]
using $\|f\|_\partial \lesssim a^{-1/2}$ and $\|Dq\|_\partial \lesssim (N_1 H)^{1/2}$. Substituting $Q \lesssim B/\mu$ and $N_1 \lesssim B/(\mu\delta)$ and multiplying by $\nu$ yields $O(B^2)$ for the first three terms (using $\delta \le B$) and $O(B^{3/2}(\nu H)^{1/2})$ for the last, proving~\eqref{eq:dir-inv}.
\end{proof}

\begin{lemma}[Clamped estimate]\label{lem:clamp-76}
Suppose $W|_{\partial\Omega} = 0$, $DW|_j = \gamma_j$ ($j = \pm 1$), $w = \Delta W$, and $\calL w = f_0 + f_{-1}$, with
\[
  E = \delta\|f_0\| + \|f_{-1}\|_{-1}
      + \sqrt{\nu a}\sum_{j=\pm 1}\bigl(\sqrt{1+M_j}\,\|\gamma_j\| + \delta\|K\gamma_j\|\bigr),
\]
where $\|\cdot\|_{-1}$ is the Dirichlet dual norm of Lemma~\ref{lem:dir-inv} and $K$ is the $z$-multiplier $(a^2-\partial_z^2)^{1/2}$. Then
\begin{equation}\label{eq:clamp-76}
  \sqrt{\nu}\,a\|\nabla W\| + \nu a\|\Delta W\| + \nu\sqrt{a}\,\|w\|_\partial \lesssim E.
\end{equation}
If $|\lambda| \ge 1 - e$, then in addition $\|W\| \lesssim e^{-2} a^{-1/2} E$.
\end{lemma}

\begin{proof}
We first solve for the vorticity with zero wall values and then correct its moments. Let $w_N = \calL_D^{-1}(f_0 + f_{-1})$ and $D_0 = E/\sqrt{\nu a} = E/(\mu\sqrt{\delta})$. By Lemma~\ref{lem:dir-inv} and adjoint testing (with no boundary condition on $f$),
\begin{equation}\label{eq:wN-76}
  \|w_N\| \lesssim \frac{D_0}{\sqrt{\delta}}, \qquad
  \|\nabla w_N\| \lesssim \frac{D_0}{\delta^{3/2}}, \qquad
  |\langle w_N, f\rangle| \lesssim D_0 J(f).
\end{equation}
In particular $\|\nabla\Delta_D^{-1} w_N\| \lesssim D_0/\sqrt{a}$.

When $|\lambda| \ge 1-e$, we take $f = \Delta_D^{-1} g$ with $\|g\| = 1$. Then $|f| \le C(e + |V-\lambda|)\sup_y|Df|$ pointwise at each $z$. Since $f|_\partial = 0$, the adjoint approximation needs no cutoff, its $L^2$ norm is at most $C(e\sqrt{\delta}+\delta)/\mu$ and its gradient at most $C/\mu + C(e\sqrt{\delta}+\delta)/(\mu\delta)$, improving the pairing in~\eqref{eq:wN-76} to $C D_0(e+\sqrt{\delta}) \lesssim e D_0$.

Let $b_j$ be the wall moments of $w_N$ against the tests $h_j$ of Lemma~\ref{lem:two-walls}. We claim
\begin{equation}\label{eq:mom-76}
  \sum_{j=\pm 1}\bigl(\sqrt{1+M_j}\,\|b_j\| + \delta\|K b_j\|\bigr) \lesssim D_0.
\end{equation}
Since $\|h_j\|_y \lesssim K^{-1/2}$ and $\|D_K h_j\|_y \lesssim K^{1/2}$, we have $\|K^{1/2}b_j\| \lesssim \|w_N\|$ and $\|K^{3/2}b_j\| \lesssim \|\nabla w_N\|$, giving the $K$-bound. For the ordinary bound it suffices to test frequencies $K \le 1/\delta$. For unit $L^2$ wall data on those frequencies, the harmonic extension $H$ obeys $J(H) \lesssim 1$, where the gradient follows by Parseval and the vertical supremum by the Poisson maximal bound. At distance $r$ from the wall, the multiplier $(e^{-rK} - e^{-(4-r)K})/(1 - e^{-4K})$ is the difference of two Poisson multipliers acting on data modified by the bounded inverse denominator. Each multiplier has the form $e^{-sK}$, which satisfies
\[
  e^{-sK} = \frac{s}{2\sqrt{\pi}}\int_0^\infty t^{-3/2} e^{-s^2/(4t)} e^{-t(a^2+\ell^2)}\,dt,
\]
and dropping $e^{-ta^2}$ bounds its kernel by the periodized Poisson kernel. Decomposing into dyadic annuli of radii $2^j s$ and applying the greedy-covering weak-$L^1$ bound for the periodic Hardy--Littlewood maximal function give $L^2$-boundedness, proving $\|b_j\| \lesssim D_0$ by~\eqref{eq:wN-76}.

For $M = M_j > 1$, set $l = \sqrt{\nu/M} \le \delta$. Frequencies $K > 1/l$ cost $Cl D_0/\delta \le C D_0/\sqrt{M}$. On $K \le 1/l$, cut the harmonic extension $H$ of unit data smoothly to zero in a strip of width $l$ at wall $j$, producing $H_c$ vanishing at both ends with $\|\nabla H_c\| \lesssim l^{-1/2}$, $\|H_c\| \lesssim a^{-1/2}$, and $\|H - H_c\| \lesssim \sqrt{l}$. The moment error is $O(l^{3/2}\|\nabla w_N\|) \lesssim D_0/\sqrt{M}$ by Dirichlet vanishing and $\mu \le 1$.

Pairing $\calL w_N = f_0 + f_{-1}$ with $H_c$ and isolating $h + ik(j-\lambda)$, diffusion and sources cost $C(E l^{-1/2} + E\delta^{-1} a^{-1/2}) \lesssim \sqrt{M}\,D_0$ (using $\nu a^2 \le 1$), while $J(k(V-j)H_c) \lesssim 1$ by $|V-j| \lesssim r$, $\|r\nabla H\| \lesssim a^{-1/2}$, and vertical interpolation. Applying~\eqref{eq:wN-76} and dividing by $M$ proves~\eqref{eq:mom-76}.

We can now restore the two wall moments. Let the sum $w_C$ of the Couette profiles of Lemma~\ref{lem:two-walls} have amplitudes $c_j(z)$ with norm given by the left-hand side of~\eqref{eq:mom-76}, denoted $\calB$. The moment matrix and its inverse are uniformly bounded on $\calB$ because the ratio of the weights $\sqrt{1+M_j}$ is $O(1+\sqrt{a})$ and $\delta(1+\sqrt{a}) \lesssim 1$. Write
\[
  w = w_C + \calL_D^{-1}(f_0 + f_{-1} - ikS w_C),
\]
where the wall values are representable since the diagonal profile wall moduli are $\asymp H_j$ and the opposite entries are $O(H_j e^{-c_0 H_j})$. By $|S| \lesssim ce(1-|y|)$ and~\eqref{eq:wall-prof}, $\delta a\|S w_C\| \lesssim ce\,a\delta^{3/2}\|c_j\|_\calB = C' ce\sqrt{\nu a}\,\|c_j\|_\calB$, so the perturbation to the moment map has norm $O(ce)$ by~\eqref{eq:mom-76}.

Matching the required moments $\pm\gamma_j$ and absorbing yields $\|c_j\|_\calB \lesssim D_0$. Finally, $\|\nabla\Delta_D^{-1}w_C\| \lesssim \sqrt{\delta}\,D_0 \le D_0/\sqrt{a}$, $\|\Delta_D^{-1}w_C\| \lesssim e D_0$, $\|w_C\| \lesssim \nu^{-1/4} D_0$, and $\|w_C\|_\partial \lesssim \nu^{-1/2} D_0$ by~\eqref{eq:wall-prof}, $L \le \nu^{-1/2}$, and~\eqref{eq:mom-76}. Since $\nu^{1/4}\sqrt{a} \le 1$, combining $w_C$ and $w_N$ proves~\eqref{eq:clamp-76}.
\end{proof}

\paragraph{The normal pressure equation.}
Suppose now that $W|_{\partial\Omega} = 0$, $DW|_j = \gamma_j$, and
\[
  \calL W + (D + \kappa\partial_z)(p_0 + p_H) = F,
  \qquad \Delta p_0 = -2ik V_y W, \quad Dp_0|_\partial = 0,
  \qquad \Delta p_H = 0.
\]
Then
\begin{equation}\label{eq:norm-press}
  \sqrt{\nu}\,a\|\nabla W\| + \nu a\|\Delta W\| + a\|\nabla p_H\|
  + \mathbf{1}_{|\lambda|\ge 1-e} e^2\sqrt{a}\,\|W\|
  \lesssim \|\nabla F\| + \sqrt{\nu a}\,\|\gamma\|_\calB.
\end{equation}
Indeed, applying $\Delta$ gives
\[
  \calL\Delta W = \Delta F - ik\bigl(\Delta V - 2(D+\kappa\partial_z)V_y\bigr)W
                  - [\Delta,\kappa]\partial_z(p_0 + p_H),
\]
where first derivatives of $W$ cancel identically because $\nabla V = V_y(1,\kappa)$.

Since $\|\nabla p_0\|_{H^2} \lesssim a\|\nabla W\|$, the $W$ and $p_0$ terms beyond $\Delta F$ cost $Cce\,a\|\nabla W\|$ in $L^2$ (using $\|\Delta\kappa\| \lesssim ce$ against $\|\partial_z p_0\|_\infty$). Multiplication by $\delta$ pays for this because $\delta e \lesssim \sqrt{\nu}$ under the intermediate hypothesis $D_* \le ce$. For $p_H$, writing $[\Delta,\kappa]f = 2\divop(f\nabla\kappa) - f\Delta\kappa$ gives dual cost $Cc\|\nabla p_H\|$ by~\eqref{eq:r1r2} and $H^1 \hookrightarrow L^4$. Finally, $Dp_H|_\partial = \nu\Delta W + F$ at the walls gives $a\|\nabla p_H\| \lesssim \nu\sqrt{a}\|\Delta W\|_\partial + \|\nabla F\|$ by the Neumann kernels. Applying Lemma~\ref{lem:clamp-76} and absorbing proves~\eqref{eq:norm-press}.

\section{Frozen velocity resolvent for the intermediate threshold}\label{sec:frozen-76}

The tilted normal equation contains a diffusion commutator. Near the critical level the second normal derivative of the tangential velocity is too large for a direct estimate of this term. Following the corrected normal variable of Chen, Wei, and Zhang~\cite[\S8.5, equation~(8.29)]{CWZ24}, we separate a wall correction from an interior pressure correction. The bounds below use~\eqref{eq:tilt-coeff} and require no switch to an $H^4$-small streak.

\begin{lemma}[Frozen velocity resolvent at $D_* \le ce$]\label{lem:frozen-76}
On the modes and spectral parameters of Section~\ref{sec:tilted-76}, let $v$ be solenoidal and no-slip with $g = (h - ik\lambda - A_V)v$ solenoidal. Set $U = v^3$ and $W = v^2 + \kappa U$. Then
\begin{equation}\label{eq:frozen-76}
\begin{split}
  \calZ_V(v) &:= e^3 a\|\nabla W\| + e^6 a\|\Delta W\|
    + e^4 a\bigl(a\|U\| + \|ZU\|\bigr) \\
  &\quad + e^6 a\bigl(a\|\nabla U\| + \|\nabla ZU\|\bigr) + e^8 a\|\Delta U\|
  \lesssim \calY_V(g) := \|\nabla(g^2 + \kappa g^3)\| + a\|g^3\|,
\end{split}
\end{equation}
with constants independent of $\rho$, extending from smooth fields to all resolvent solutions with $H^1$ forcing by elliptic regularity and approximation.
\end{lemma}

\begin{proof}
Taking the divergence of the momentum equation yields $\Delta p = -2ik V_y W$. We split $p = p_0 + p_H$ as in~\eqref{eq:norm-press}. Forming $W = v^2 + \kappa U$ gives
\begin{equation}\label{eq:WU-sys}
\begin{split}
  \calL W + (D + \kappa\partial_z)p &= g^2 + \kappa g^3 - \nu[\Delta,\kappa]U, \\
  \calL U &= g^3 - \partial_z p_H - \partial_z p_0,
  \qquad W = DW = U = 0 \text{ at } y = \pm 1.
\end{split}
\end{equation}
Clamping follows from $\divop v = 0$ and $\kappa|_\partial = 0$. Let $A_0$ denote the left-hand side of~\eqref{eq:norm-press}, and normalize $A_0 + \calY_V(g) = 1$ (if it vanishes, scalar uniqueness gives $U = W = 0$ and hence $v^1 = 0$).

\subsection{The two sources of tangential velocity}\label{sec:frozen-76-tan}

The harmonic pressure can be estimated directly. The pressure driven by the normal velocity requires a tangential derivative. Accordingly we split $U = u_b + u$ with Dirichlet boundary conditions and inputs $g^3 - \partial_z p_H$ and $f = -\partial_z p_0$, respectively. By Lemma~\ref{lem:dir-inv},
\[
  \|u_b\| \lesssim e^{-2} a^{-5/3}, \qquad
  \|\nabla u_b\| \lesssim e^{-4} a^{-4/3}, \qquad
  \|\Delta u_b\| \lesssim e^{-6}/a,
\]
which controls all $U$-terms of~\eqref{eq:frozen-76} for $u_b$ (using $e^2 a^{1/3} \lesssim 1$). It also implies $\|u_b\|_\infty \lesssim e^{-4}/a$, $\|\nabla u_b\|_4 \lesssim e^{-5}/a$, hence $\nu\|[\Delta,\kappa]u_b\|_{H^1} \lesssim c$ by~\eqref{eq:tilt-coeff}--\eqref{eq:r1r2}.

For $f = -\partial_z p_0$, elliptic regularity gives $\|\nabla f\| \lesssim a\|W\| \lesssim e^{-3}/a$ and $\|f\|_{H^2} \lesssim a\|\nabla W\| \lesssim e^{-3}$. The third line of~\eqref{eq:dir-inv} yields
\begin{equation}\label{eq:u-76}
  \|u\| \lesssim e^{-4} a^{-7/3}, \qquad
  \|\nabla u\| \lesssim e^{-6} a^{-2}, \qquad
  \|\Delta u\| \lesssim e^{-8} a^{-5/3},
\end{equation}
and when $|\lambda| \ge 1 - e$, $\|\nabla f\| \lesssim e^{-2}\sqrt{a}$ improves the Laplacian to $\|\Delta u\| \lesssim e^{-7} a^{-1/6}$.

Since $ZV = 0$ and $Zu|_\partial = 0$, differentiating $\calL u = f$ along $Z$ produces input $Zf$ plus a commutator bounded in $L^2$ by $C\nu(\|\nabla\kappa\|_\infty\|\Delta u\| + \|\Delta\kappa\|_4\|\nabla u\|_4) \lesssim c e^{-1} a^{-5/3}$ (as $\|\nabla u\|_4 \lesssim e^{-7} a^{-11/6}$). Using $\|\nabla Zf\| \lesssim e^{-3}$ and~\eqref{eq:dir-inv} gives
\[
  \|Zu\| \lesssim e^{-4} a^{-4/3}, \qquad
  \|\nabla Zu\| \lesssim e^{-6}/a, \qquad
  \|\Delta Zu\| \lesssim e^{-8} a^{-2/3}.
\]
By Sobolev embedding in $Z_0$, vertical interpolation in $Y$, and $Z\Delta u = \Delta Zu + [Z,\Delta]u$,
\begin{equation}\label{eq:u-mix-76}
  \|u\|_\infty \lesssim e^{-5}/a, \qquad
  \|\nabla u\|_N \lesssim e^{-6}/a, \qquad
  \|\Delta u\|_N \lesssim e^{-8} a^{-2/3}.
\end{equation}
In particular $\nu\|(\Delta\kappa)u\|_{H^1} \lesssim \nu(\|\nabla^3\kappa\|\|u\|_\infty + \|\nabla^2\kappa\|_M\|\nabla u\|_N) \lesssim c$, and the derivative falling on $\nabla\kappa$ in $\nu\nabla\kappa\cdot\nabla u$ has the same bound.

When $|\lambda| \ge 1 - e$, the improved Hessian in~\eqref{eq:u-76} controls the remaining term via $\|\nabla\kappa\|_\infty \lesssim ce$, so~\eqref{eq:norm-press} yields $A_0 \lesssim \calY_V(g) + c$ in the exterior region.

\subsection{Interior spectral parameters and the wall correction}\label{sec:frozen-76-wall}

Suppose now $|\lambda| < 1 - e$. To estimate the Laplacian away from the critical level we first remove its wall values. We construct $b_w$ from $f$ so that $\Delta(u - b_w)|_\partial = 0$. For $j = \pm 1$, set $b_j^* = h + ik(j-\lambda)$, $s_j = |b_j^*| \ge ae$, $P_j = \sqrt{s_j/\nu}$, $r = |y-j|$, and with a fixed smooth cutoff $\chi$ equal to $1$ for $r/e \le 1/16$ and $0$ for $r/e \ge 1/8$, define on each $\ell$-mode
\[
  (b_w)_\ell = \sum_{j=\pm 1} -\frac{f_\ell(j)}{b_j^*}\exp\bigl(-r\sqrt{K^2 + b_j^*/\nu}\bigr)\chi(r/e),
\]
taking the square root with positive real part. Since $h \ge -b_*\mu$ and $\mu/(ae) = e a^{-1/3}$, we have $\Re b_j^* \ge -s_j/4$, so $|K^2 + b_j^*/\nu| \ge \sqrt{3/8}(K^2 + P_j^2)$ and the real part of the root is $\asymp K + P_j$. Evaluation at the wall gives $\nu\Delta b_w|_j = -f(j)$. For $d_j = -f(j)/b_j^*$, trace interpolation and elliptic bounds yield
\begin{equation}\label{eq:dj-76}
  \|d_j\| \lesssim e^{-3} a^{-3/2}/s_j, \qquad
  \|K^{1/2} d_j\| \lesssim e^{-3}/(a s_j), \qquad
  \|K d_j\| \lesssim e^{-3}/(\sqrt{a}\,s_j).
\end{equation}
For each summand $b_w^j$, direct integration gives $\|r^n\nabla^m b_w^j\| \lesssim \|(K+P_j)^{m-n-1/2} d_j\|$, while cutoff derivatives incur $O(e^N)$ for every $N$ since $e P_j \gtrsim e^{-3/2}$ and $s_j \lesssim 1+a$. Consequently, with $r$ the distance to the nearer wall,
\begin{equation}\label{eq:bw-76}
\begin{array}{ll}
  \|b_w\| + \|r\nabla b_w\| \lesssim e^{-11/4}/a, &
  \|r b_w\| + \|r^2\nabla b_w\| \lesssim e^{-1/4}/a, \\
  \|\nabla b_w\| + \|r\nabla^2 b_w\| \lesssim e^{-21/4}/a, &
  \|b_w\|_\infty \lesssim e^{-4}/a.
\end{array}
\end{equation}
Up to superpolynomially small cutoff errors, $\calL b_w^j = ik(V-j)b_w^j$ and $\calL\Delta b_w^j = (b_j^*/\nu)ik(V-j)b_w^j$, so
\[
  \|\calL\Delta b_w\| \lesssim \sum_j (s_j/\nu)a P_j^{-3/2}\|d_j\| \lesssim e^{-21/4},
  \qquad
  \|\kappa\calL b_w\|_{H^1} \lesssim c,
\]
using $|\kappa| \lesssim ce r$ and $|V-j| \lesssim r$. Furthermore,
\begin{equation}\label{eq:kbw-76}
  a\|\kappa b_w\| + e^3 a\|\nabla(\kappa b_w)\| + e^6 a\|\Delta(\kappa b_w)\| \lesssim c,
  \qquad
  \sqrt{\nu a}\,\|D(\kappa b_w)|_\partial\|_\calB \lesssim c,
\end{equation}
using~\eqref{eq:r1r2}, \eqref{eq:dj-76}, and $\|d_j\|_\infty \lesssim a^{-1/2}\|K d_j\|$ for the trace $D\kappa(j)d_j$.

Let $u_r = u - b_w$. Then $\Delta u_r|_\partial = 0$ and $\calL\Delta u_r = \Delta f - ik(2\nabla V\cdot\nabla u + \Delta V\,u) - \calL\Delta b_w$ has $L^2$ input $O(e^{-6})$, so~\eqref{eq:dir-inv} gives $\|\Delta u_r\|_{\{|V-\lambda|\ge e/8\}} \lesssim e^{-7}/a$. Multiplying by a smooth cutoff in $(V-\lambda)/e$ equal to $1$ on $|V-\lambda| \ge e/4$ and $0$ on $|V-\lambda| \le e/8$, subtracting the harmonic extension of $-d_j$ (of $H^2$ norm $O(\sum_j\|K^{3/2}d_j\|) \lesssim e^{-4}$), and applying the Dirichlet elliptic identity gives
\begin{equation}\label{eq:ur-far}
  \|\nabla^2 u_r\|_{\{|V-\lambda|\ge e/4\}} \lesssim e^{-7}.
\end{equation}

\subsection{Cancellation in the critical region}\label{sec:frozen-76-crit}

Away from the walls the largest part of the commutator is the derivative normal to the level sets. We choose the source of a scalar corrector so that its pressure cancels a second copy of the same term.

Let $\theta$ be a smooth function of $(V-\lambda)/e$ equal to $1$ on modulus $\le 1/4$ and $0$ on modulus $\ge 1/2$, and let $\psi$ equal $1$ on $\supp\theta$ and $0$ on modulus $\ge 3/4$. Both vanish near the walls. Set
\[
  H = \theta r_1, \qquad A_1 = H V_y, \qquad
  C_0 = \calL_D^{-1}(-\nu H\nabla V\cdot\nabla u), \qquad C_1 = \psi C_0.
\]
By~\eqref{eq:tilt-coeff}--\eqref{eq:r1r2}, $H$ and $A_1$ have supremum $O(ce)$, $M$-norm of gradient $O(c)$, and $H^2$ norm $O(c/e)$. The source of $C_0$ costs $C ce/a^2$, so~\eqref{eq:dir-inv} gives
\[
  \|C_0\| \lesssim c e^{-1} a^{-8/3}, \qquad
  \|\nabla C_0\| \lesssim c e^{-3} a^{-7/3}, \qquad
  \|\Delta C_0\| \lesssim c e^{-5} a^{-2},
\]
and the same for $C_1$. Since $\|C_0\|_\infty \lesssim c e^{-3}$, the commutator bound gives $\|\calL C_1 + \nu H\nabla V\cdot\nabla u\|_{H^1} \lesssim c$. To identify the pressure generated by this correction we compare it with the Laplacian of the tangential velocity. We claim
\begin{equation}\label{eq:C1-comp}
  \|2ik C_1 - \nu H\Delta u\| \lesssim c.
\end{equation}
Indeed, $2ik C_0 - \nu H\Delta u$ vanishes at the walls and satisfies $\calL(2ik C_0 - \nu H\Delta u) = -\nu H(\Delta f - ik\Delta V\,u) + \nu^2(2\divop(\nabla H\,\Delta u) - (\Delta H)\Delta u)$. The first term costs $C c\nu e(e^{-3} + ae\|u\|)$ before the factor $C/\mu$. The divergence costs $C/(\mu\delta)$ times $\nu^2\|\nabla H\,\Delta u\| \lesssim c\nu^2 e^{-8}$ by~\eqref{eq:u-mix-76}. Pairing the last product against a unit-$L^2$ adjoint solution (whose $M$-norm is $O((\mu\sqrt{\delta})^{-1}) \lesssim e^{-3}$) in $L^2,N,M$ costs $C e^{12}(c/e)e^{-8}e^{-3}$, proving~\eqref{eq:C1-comp}.

Let $p_C$ solve $\Delta p_C = -2ik V_y C_1$ with $Dp_C|_\partial = 0$. By~\eqref{eq:C1-comp}, \eqref{eq:u-mix-76}, and the bounds on $A_1$,
\begin{equation}\label{eq:pC-76}
  \|p_C + \nu A_1 u\|_{H^2} \lesssim c, \qquad
  \|(D + \kappa\partial_z)p_C + \nu H\nabla V\cdot\nabla u\|_{H^1} \lesssim c.
\end{equation}

\subsection{Recovery of the normal velocity}\label{sec:frozen-76-asm}

Both corrections must be removed from the pressure as well as from the velocity. We apply~\eqref{eq:norm-press} to $W_g = W - C_1 - \kappa b_w$ and $p_{0g} = p_0 - p_C - p_w$, where $\Delta p_w = -2ik V_y\kappa b_w$, $Dp_w|_\partial = 0$, leaving $p_H$ unchanged. By~\eqref{eq:kbw-76}, $\|p_w\|_{H^2} \lesssim c$ and the boundary cost of $DW_g$ is $O(c)$. Subtracting $\calL(\kappa b_w)$ replaces $u$ by $u_r$ in the diffusion commutator and adds $-\kappa\calL b_w = O_{H^1}(c)$.

It remains to show $\|\nu[\Delta,\kappa]u_r - 2\nu H\nabla V\cdot\nabla u\|_{H^1} \lesssim c$. The term $(\Delta\kappa)u$ was treated in Section~\ref{sec:frozen-76-tan}. For $(\Delta\kappa)b_w$, the physical mixed bound $\|\nabla b_w\|_{L^2_y L^\infty_z} \lesssim \sum_j(\|K^{3/2}d_j\| + P_j^{1/2}\|Kd_j\|) \lesssim e^{-21/4}$ pairs with $\|\nabla^2\kappa\|_{L^\infty_y L^2_z} \lesssim c$, and $\nabla^3\kappa$ pairs with~\eqref{eq:bw-76}. For the first-order terms, the algebraic identity
\[
  \nabla\kappa\cdot\nabla u_r - H\nabla V\cdot\nabla u = (1-\theta)\nabla\kappa\cdot\nabla u_r + \theta r_2 Zu
\]
(since $\theta b_w = 0$) is controlled by~\eqref{eq:ur-far}, \eqref{eq:u-mix-76}, the mixed wall bound, and~\eqref{eq:r1r2}.

The remaining $-2\nu H\nabla V\cdot\nabla u$ cancels modulo $O_{H^1}(c)$ against $-\calL C_1 - (D+\kappa\partial_z)p_C$ by Section~\ref{sec:frozen-76-crit}. Hence $W_g,p_H$ cost $C(\calY_V(g) + c)$ in~\eqref{eq:norm-press}, restoring $W$ via the bounds on $C_1,\kappa b_w$. Undoing the normalization, absorbing $Cc A_0$, and combining with the tangential bounds proves~\eqref{eq:frozen-76}.
\end{proof}

On high streamwise modes $\nu a^2 > 1$, $\|\nabla V\|_\infty < 3/2$ gives $|\langle v_c\cdot\nabla V, v^1\rangle| \le \frac{3}{4}\|v\|^2$, so velocity energy excludes $h \ge -b_*\nu^{1/3}$. On lower modes, \eqref{eq:frozen-76} excludes eigenvectors in the remaining strip. Section~\ref{sec:spectral} therefore yields the zero-data frozen evolution estimate
\begin{equation}\label{eq:frozen-evol-76}
  \|e^{\alpha e^2(t-t_*)}\calZ_V(v)\|_{L^2_t}
  \lesssim \|e^{\alpha e^2(t-t_*)}\calY_V(g)\|_{L^2_t},
  \qquad v_t = A_V v + g, \quad v(t_*) = 0,
\end{equation}
on $\nu a^2 \le 1$ for sufficiently small fixed $\alpha > 0$ and any $V$ frozen at $t \ge t_1$.

\section{The evolving streak and the roll}\label{sec:time-76}

Freezing the streak for a short interval gives decay on that interval. Restarting from the velocity at each endpoint would reintroduce the cost of the initial data. We use the decomposition of Chen, Wei, and Zhang~\cite[\S14]{CWZ24} to keep earlier responses evolving under their own frozen operators, and estimate the differences in the norm $\calZ_V$.

\begin{lemma}[Time-dependent linear estimate at $D_* \le ce$]\label{lem:time-76}
On every interval $I$ starting at $t_* \ge t_1$, the nonzero streamwise solution of the linear problem at the end of Section~\ref{sec:mean} with $v(t_*) = 0$ satisfies
\begin{equation}\label{eq:time-76}
  \|e^{\sigma_1 e^2(t-t_*)} v\|_{L^2(I;L^2)}
  \lesssim e^{-4}\|e^{\sigma_1 e^2(t-t_*)} g\|_{L^2(I;H^1)}
\end{equation}
for some fixed $\sigma_1 > 0$, and also for $\sigma_1 = 0$, uniformly in the endpoints of $I$.
\end{lemma}

\begin{proof}
On $\nu a^2 > 1$, we apply the weighted velocity energy test of Section~\ref{sec:frozen-76}. The additional transport is skew-symmetric and the roll reaction costs $C\|B\|_{H^3} \lesssim d\rho^{-2} \lesssim ce^3$ by~\eqref{eq:mean-smooth} (using $d \le c e^7$ and $\rho \gtrsim e^2$), leaving a fixed positive energy margin.

On $\nu a^2 \le 1$, write $V_i = y + S(t_i)$ and $\calZ_i,\calY_i,Z_i$ for the norms and good derivative frozen at $t_i \ge t_1$. At normalization $\calZ_i(v) = 1$, Sobolev embedding in $Z_0$, interpolation in $Y$, and product differentiation with~\eqref{eq:tilt-coeff} give the following bounds in the coordinates at $t_i$.
\begin{equation}\label{eq:tab-76}
  \begin{array}{c|cccc}
    q & a\|q\|_N & a\|q\|_\infty & a\|\nabla q\|_N & a\|\Delta q\| \\ \hline
    U & C e^{-4} & C e^{-5} & C e^{-6} & C e^{-8} \\
    W_i = v^2 + \kappa_i U & C e^{-3} & C e^{-9/2} & C e^{-6} & C e^{-6} \\
    v_c & C e^{-4} & C e^{-5} & C e^{-6} & C e^{-8}
  \end{array}
\end{equation}
Since $ik v^1 = -DW_i - Z_i U + (D\kappa_i)U$, this implies $\|v\| \lesssim e^{-4}$, $a^2\|U\| \lesssim e^{-4}$, and $a^2\|\nabla U\| \lesssim e^{-6}$.

Define $\calB_r v = P(ik r v + (v_c\cdot\nabla r)e_1)$ and $\calC_B v = P(B\cdot\nabla v + (0, v_c\cdot\nabla B))$. For $r = S(t) - S(t_i)$, $B = B(t)$, and $n = e^2|t - t_i|$ ($t \ge t_1$), we claim
\begin{equation}\label{eq:pert-76}
  \calY_i(\calB_r v) \lesssim cn\,\calZ_i(v), \qquad
  \calY_i(\calC_B v) \lesssim c\,\calZ_i(v), \qquad
  \calZ_{V(t)}(v) \lesssim (1+cn)\,\calZ_i(v).
\end{equation}
Indeed, \eqref{eq:mean-smooth} and $\rho \gtrsim e^2$ give in any frozen coordinate system
\begin{equation}\label{eq:Br-76}
\begin{split}
  \|B\|_\infty + \|\nabla B\|_M + \|\nabla B\|_4 &\lesssim ce^6, \qquad \|B\|_{H^2} \lesssim ce^5, \\
  \|r\|_\infty + \|\nabla r\|_M + \|\nabla r\|_4 &\lesssim cne^4, \qquad \|r\|_{H^j} \lesssim cne^5(e^2)^{1-j} \quad (1\le j\le 4),
\end{split}
\end{equation}
applying interpolation to $S_t$ before integrating. In $\calY_i(\calB_r v)$, the unprojected cost is $a\|\nabla(rW_i)\| + a^2\|rU\|$, controlled by~\eqref{eq:tab-76} and~\eqref{eq:Br-76}, while the projection gradient has homogeneous Neumann potential with Laplacian $2ik\nabla r\cdot v_c$, bounded in $H^2$ by pairing $M$ and $N$.

For $\calC_B v$, the projection Laplacian $2\sum_{l,m=2,3}\partial_l B^m \partial_m v^l$ has homogeneous Neumann data and $L^2$ norm $O(c)$. The reaction $v_c\cdot\nabla B$ is $O(c)$ in $H^1$. The combined transport $B\cdot\nabla W_i - (B\cdot\nabla\kappa_i)U$ and scalar transport $a\|B\cdot\nabla U\|$ are likewise $O(c)$ by~\eqref{eq:tab-76}--\eqref{eq:Br-76}.

For the third bound, put $q = \kappa(t) - \kappa_i = (r_z - \kappa_i r_y)/V_y(t)$. Then $\|q\|_\infty \lesssim cne^3$, $\|\nabla q\|_M \lesssim cne^2$, and $\|\nabla^2 q\| \lesssim cne$. Since $W_i$ changes by $qU$ and $Z_i U$ by $-qDU$, applying~\eqref{eq:tab-76} checks every term of $\calZ_{V(t)}(v)$ and proves~\eqref{eq:pert-76}.

We partition $I$ at $t_j = t_* + je^{-2}$ ($j \ge 0$), truncating the last block $I_j$. On $I_j$, $v_t = A_{V_j}v + f_j$ with $f_j = g - \calB_{S(t)-S(t_j)}v - \calC_{B(t)}v$. We let $v_j$ evolve from zero at $t_j$ under $A_{V_j}$ with source supported in $I_j$ equal to $f_j + \sum_{i<j}(A_{V_j} - A_{V_i})v_i$. Summing the equations cancels the frozen operator differences and gives $v = \sum_{i\le j} v_i$ on $I_j$ by uniqueness. For smooth projected forcing supported away from $t_*$, time differentiation of the linear equation and elliptic regularity give the required $L^2_t H^3$ control. Smooth fields are dense in $P H^1$, so the estimate extends by approximation.

Setting $b_j = \|e^{\alpha e^2(t-t_j)}\calZ_j(v_j)\|_{L^2(t\ge t_j)}$, \eqref{eq:frozen-evol-76} and~\eqref{eq:pert-76} give
\[
  b_j \le C\|g\|_{L^2(I_j;H^1)} + Cc\sum_{i\le j}(1 + j - i)^2 e^{-\alpha(j-i)} b_i.
\]
Multiplying by $e^{\sigma_1 j}$ for $0 \le \sigma_1 < \alpha/2$, taking the $\ell^2$-sum over finite segments, absorbing the convolution for small $c$, and using $\|v\| \lesssim e^{-4}\calZ_j(v)$ gives~\eqref{eq:time-76} mode by mode. Square-summing and adding the high modes completes the proof.
\end{proof}

\section{Nonlinear continuation and proof of Theorem~\ref{thm:seven-sixths}}\label{sec:completion}

The error at separation is smaller than any fixed power of the viscosity. A polynomial loss in~\eqref{eq:time-76} is therefore harmless, provided it occurs only once in the estimate on the full time interval. The same proof will apply for $D_* \le c$ once we have separation at $t_1 \in [2T,3T]$ (Section~\ref{sec:early-endpoint}) and the corresponding linear estimate (Section~\ref{sec:time-endpoint}).

Write $w = (s',R') + v$ with $(s',R') = P_0 w$ and $v = P_{\ne} w$, and let $I = [t_1,t_2]$ be any compact interval of smooth existence. We choose $0 < \beta < \min(\sigma_1,\sigma)/2$, and put $E = \exp(\beta\nu^{1/3}(t-t_1))$ on $v$ and $E_0 = \exp(\beta_0\nu(t-t_1))$ on the mean, with $\beta_0$ smaller than $\beta$ and a quarter of the Stokes and scalar Poincar\'e gaps. Define
\[
  Q = \|E v\|_{L^\infty H^1 \cap L^2 H^2} + \|E_0(s',R')\|_{L^\infty H^1 \cap L^2 H^2},
  \qquad G = -P(w\cdot\nabla w), \qquad d_1 = \|w(t_1)\|_{H^2}.
\]
Because a projected $L^2 H^1$ forcing need not vanish at the walls, one cannot simply test Stokes with $A^2 w$. We therefore differentiate the actual nonlinear equation in time. Let $q = w_t$, and let $P_\nu$ denote a generic polynomial bound $C\nu^{-p}$ (whose constant and exponent $p \ge 0$ may increase finitely many times). By the equation and~\eqref{eq:mean-smooth}, $\|q(t_1)\| \le P_\nu(d_1 + d_1^2)$.

Assume $Q \le \nu^2$ and $d_1 \le 1$. Setting $F_w = Ev + E_0 P_0 w$ and $F_q = E P_{\ne} q + E_0 P_0 q$, Stokes elliptic regularity (absorbing $C\|w\|_{H^1}\|w\|_{H^2}$, placing the heavier weight $E$ on the differentiated factor when nonzero in $x$ and using $\|Ev\|_{L^\infty}\|\nabla P_0 w\| \le C\|Ev\|_{H^2}\|w\|_{H^1}$ otherwise) and the evolution equation yield
\[
  \|F_w\|_{H^2} \le P_\nu(\|F_q\| + \|F_w\|_{H^1}),
  \qquad
  \|F_q\|_{L^2 L^2} \le P_\nu Q.
\]
We test the time-differentiated equation with these weights against $F_q$. The time derivatives of $\calD(t)$ map $H^1 \to L^2$ with norm $P_\nu$ by Section~\ref{sec:mean} and preserve $x$-frequencies, so their contribution together with weight terms and $\calD F_q$ costs at most $\frac{\nu}{4}\int\|\nabla F_q\|^2 + P_\nu Q^2$. The bilinear products $q\cdot\nabla w + w\cdot\nabla q$ in the weighted $H^{-1}$ form norm cost $C Q\|F_q\|_{H^1}$ (integrating by parts using divergence, $L^4$--$L^4$, and assigning the larger weight to the nonzero factor or to $q$) and absorb for small $\nu_0$. For example, a product of $P_0q$ and $v$ in divergence form is bounded by $\|P_0q\|_{H^1}\|Ev\|_{H^1}$ in the weighted dual norm. The mean of a product of two nonzero modes needs only $E_0\le E$. Consequently,
\begin{equation}\label{eq:late-G}
  \|F_w\|_{L^\infty H^2} \le P_\nu(d_1 + Q),
  \qquad
  \|E P_{\ne} G\|_{L^2 H^1} + \|E_0 P_0 G\|_{L^2 H^1} \le P_\nu(d_1 + Q)Q.
\end{equation}

For the mean linear part we return to slow time $\tau$. Transport by $b$ and reaction on $b$ cost $C D_*$ times the weighted roll $L^\infty H^1 \cap L^2_\tau H^2$ norm in $L^2_\tau L^2$ and absorb in the weighted Stokes test. Transport in $s'$ absorbs similarly, while the remaining $-\nu^{-1}(R'^2 + R'\cdot\nabla S)$ costs $P_\nu$ times the roll norm. Thus the mean part of $Q$ is bounded by $P_\nu(d_1 + \|E_0 P_0 G\|_{L^2 L^2})$.

For the oscillatory part, we multiply $v$ by a smooth cutoff rising from $0$ to $1$ on $[t_1,t_1+1]$. On that unit interval, weighted velocity energy with an integrating factor bounds $Ev$ in $L^\infty L^2 \cap L^2 H^1$ by $P_\nu(d_1 + \|E P_{\ne}G\|_{L^2 L^2})$, controlling the cutoff source and shorter intervals. Applying~\eqref{eq:time-76} (or its endpoint counterpart Lemma~\ref{lem:time-endpoint}) controls $\|Ev\|_{L^2 L^2}$ by $P_\nu(d_1 + \|E P_{\ne}G\|_{L^2 H^1})$, and testing the weighted equation by $A(Ev)$ upgrades this to the oscillatory part of $Q$ by interpolating $\|\nabla(Ev)\|^2 \le \|Ev\|\|A(Ev)\|$ and using Young's inequality to absorb the term containing $A(Ev)$.

Combining both parts with~\eqref{eq:late-G} gives $Q \le P_\nu(d_1 + (d_1+Q)Q)$. Fixing one such polynomial $P_\nu \ge 1$ large enough to cover the initial norm, smallness to every order $d_1 \le C_N d\,\nu^N$ yields $Q \le 2 P_\nu d_1 \ll \nu^2$ by continuity from $t_1$ for small $\nu_0$, proving global continuation and smallness to every order of $Q$.

We keep the early rate in $b$ fixed. Reducing the final $\sigma$ below both the early rate and $\beta/8$ pays for $e^{\sigma\nu^{1/3}t_1}$ from the early decay $d_1 \le P_\nu d\,e^{-bT}$ ($t_1 \le 3T$), while decay of $(S,B)$ is in~\eqref{eq:mean-smooth}. This completes the proof of Theorem~\ref{thm:seven-sixths}.

\section{Endpoint nonlinear evolution through \texorpdfstring{$3T$}{3T}}\label{sec:early-endpoint}

At $d \le c\nu$ the early argument for Theorem~\ref{thm:endpoint} cannot afford the loss in the estimate of the full nonlinear forcing. We separate the inputs to the normal velocity and the horizontal curl. This leaves one interaction between the low frequencies of the lifted streak and the spanwise velocity. It will cancel in a modified normal equation.

\begin{lemma}[Early bootstrap and separation at $d \le c\nu$]\label{lem:early-endpoint}
Suppose $d \le c\nu$. Then the bounds of Lemma~\ref{lem:early-76}---with weight $(1 + e^{-1} + r)^{-1}$ in place of $(1+r)^{-1}$ in the definition of $M_s$---and the mean separation of Section~\ref{sec:mean} hold on $[0,3T]$.
\end{lemma}

We include the first term of~\eqref{eq:rough-phi} divided by $K$ inside the square-sum norm $X$. Recall $e = \nu^{1/6}$ and write $\Lambda = 1 + |\log\nu|$. A ``polylogarithmic'' factor denotes $C\Lambda^p$ for some fixed $p$ and is always paired with a strict positive power margin in $e$. All spacetime estimates on nonzero fields include the early weight $e^{bt}$ on one nonzero factor. Set $\calH = L^2_t L^2$ and $N = d + X + M_R + M_s$, and work under the bootstrap assumption $N \le c_0 e^6$ for a small absolute constant $c_0$.

\subsection{Improved input and dyadic product norms}\label{sec:end-early-prod}

The normal equation sees the horizontal forcing only through its divergence. In the linear bounds of Section~\ref{sec:rough}, we may sharpen the cost $e^{-3}\|f_*\|_\calH$ to
\begin{equation}\label{eq:end-input}
  e^{-3}\Bigl(\|f^2\|_\calH + \|K^{-1}(ik f^1 + \partial_z f^3)\|_\calH\Bigr)
  + \|a m^{-1/2} f\|_\calH,
\end{equation}
summed in squares over modes, while retaining $e^{-1}\|f\|_\calH$ in~\eqref{eq:rough-h1}. The first part follows directly from~\eqref{eq:os-w} and the second from~\eqref{eq:1d-time} on the horizontal curl $\omega$. A source $\Delta F$ added directly to~\eqref{eq:os-w} costs $C e^{-3}\|K^{-1}\nabla F\|_\calH$ in the normal estimates. Indeed the physical normal input $F$ and horizontal inputs $ik DF/K^2, i\ell DF/K^2$ realize $-K^2 F + D^2 F = \Delta F$ without requiring any boundary condition on $F$. Uniqueness follows from the clamped energy inequality in Section~\ref{sec:rough}. After a change of normal variable, we apply~\eqref{eq:rough-phi}--\eqref{eq:rough-phi-l2} to the transformed variable and recover $\phi$ before applying~\eqref{eq:1d-time} and the $Av$ test to the original velocity equations.

The product containing a normal derivative has a better estimate if we sum in the spanwise frequency first. A dyadic decomposition then sharpens~\eqref{eq:early-emb} to
\begin{equation}\label{eq:end-dyadic}
  \|v^1\|_{L^2 L^\infty} \lesssim e^{-3} X, \qquad
  \|\phi Dv\|_\calH \lesssim e^{-3} X^2, \qquad
  \left(\sum_k a^{4/3}\|(v_c)_k\|_{L^2 L^\infty_{y,z}}^2\right)^{1/2} \lesssim e^{-2} X.
\end{equation}
For $v^1$ we interpolate in $(y,z)$ at fixed $k$ between $L^2$ cost $e^{-1}a^{-4/3}$ and $H^2$ cost $e^{-5}$ and sum via $\sum a^{-4/3} < \infty$. The third bound follows from the proof of~\eqref{eq:early-emb}. For $\phi$, one-dimensional interpolation and~\eqref{eq:rough-phi}--\eqref{eq:rough-phi-l2} give squared modal multipliers $C\min(1/a,\, e^{-2}a^{-2/3}/K,\, e^{-6}/K^3)$, while the squared $L^\infty_t L^\infty_y$ multiplier is $C/K$. Summing over $\ell$ at fixed $k$ gives squared $L^4_t L^\infty_{y,z}$ cost
\[
  C\sum_\ell \min\bigl((aK)^{-1/2},\, e^{-3}K^{-2}\bigr) \lesssim e^{-1} a^{-1/3}
\]
by splitting at $L$ (for $a > L$ use the second term alone). Meanwhile $Dv$ costs $C e^{-5/2} a^{-1/2}$ in $L^4_t L^2_{y,z}$ by~\eqref{eq:rough-vel}--\eqref{eq:rough-h1}. For dyadic bands $a \asymp A,B$, convolution in $k$ costs $C\min(A,B)^{1/2}$ by Young and counting, leaving the summable factor $A^{-1/6} B^{-1/2}\min(A,B)^{1/2}$ and proving~\eqref{eq:end-dyadic}.

Consequently $v^1\partial_x v$, $\phi Dv$, and $v^3\partial_z v_c$ cost at most $C e^{-3} X^2$ in $\calH$. For $v^3\partial_z v^1$ we write $(a/K)(v^3\partial_z v^1) = (a/K)(\partial_z(v^3 v^1) - v^1\partial_z v^3)$ and bound $\partial_x(v^3 v^1)$ via~\eqref{eq:end-dyadic}, \eqref{eq:early-emb}, and~\eqref{eq:rough-vel} (controlling also the curl cost via $K/\sqrt{m} \le e^{-3}$, while~\eqref{eq:early-self} suffices without $a/K$).

Thus the nonzero self-interaction and the mean roll forcing both cost $C e^{-6} N^2$. For the streak, \eqref{eq:early-self} and the enlarged weight $(1 + e^{-1} + r)^{-1}$ in $M_s$ give
\[
  M_R + M_s \lesssim d + e^{-6} N^2, \qquad
  \|s_E\|_{L^\infty H^1} \lesssim d + e^{-7} N^2 \lesssim e^{-1} N,
\]
using $C T^{3/8} e^{-3/4} M_R(1 + e^{-1} + 3T)M_s$ for $R\cdot\nabla s$ in $\calH$.

\subsection{Interaction of the mean with nonzero modes}\label{sec:end-early-mean}

All mean-oscillatory products have unmultiplied $\calH$ cost at most $C e^{-4}\Lambda^p N^2$ by~\eqref{eq:early-emb}, Section~\ref{sec:early-76}, and $\|s\|_{L^\infty H^1} \lesssim TN$, so the extra term in~\eqref{eq:rough-h1} is affordable. The terms in~\eqref{eq:end-input} require different estimates.
\begin{itemize}
\item \emph{Curl cost.} Using $a/\sqrt{m} \le \min(e^{-1}a^{2/3}, e^{-3})$, $v_c\cdot\nabla(s,R)$ is bounded by the third estimate in~\eqref{eq:end-dyadic}. For $R\cdot\nabla v$, we place $R$ in $L^\infty L^{24}_{y,z}$ and interpolate $\nabla v_k$ in $L^2 L^{24/11}_{y,z}$ between $C e^{-3}/a$ and $C e^{-5}$ with exponent $1/12$. For $s\partial_x v$, we place $s$ in $L^\infty L^{24}_{y,z}$ and interpolate $av_k$ between $C e^{-1}a^{-1/3}$ and $C e^{-3}$ with exponent $1/12$. Because $\min(e^{-1}a^{2/3}, e^{-3})a^{-11/36}$ peaks at $a = e^{-3}$, each contribution is at most $C e^{-6} N^2$.
\item \emph{Normal forcing $f^2$.} Before $e^{-3}$, $R\cdot\nabla\phi$ uses $R \in L^2 L^\infty$ and~\eqref{eq:rough-vel}. The term $v_c\cdot\nabla R$ uses~\eqref{eq:early-emb}. For $s\partial_x\phi$ we interpolate $a\phi$ in $\calH$ (cost $CX$ by~\eqref{eq:rough-phi}) against $H^1$ (cost $C e^{-3} X$), yielding $C e^{-3} N^2$.
\item \emph{Horizontal divergence with rolls.} The roll reaction costs $C e^{-2} N^2$ before $e^{-3}$. For transport by $R^3$, we write $R^3\partial_z v^j = \partial_z(R^3 v^j) - R^3_z v^j$. For $j=3$ we use $R^3 \in L^2 L^\infty$ directly. For $j=1$ the divergence term costs $\|R^3\partial_x v^1\|_\calH$, while the remainder uses $a/K : L^1_z \to L^2_z$ of norm $C\sqrt{a}$ and $\|v^1_k\|_{L^2_t L^\infty_y L^2_z} \lesssim e^{-2} a^{-7/6}$.

For transport by $R^2$, the combined horizontal divergence is $-R^2 D^2\phi + R^2_z Dv^3$. After $K^{-1}$, the first term uses $R^2 \in L^\infty_{t,y} L^2_z$, $D^2\phi \in \calH$, and $K^{-1}:L^1_z \to L^2_z$. The second uses $R^2_z \in L^\infty_{t,y} H^{-1/2}_z$ as in Section~\ref{sec:early-76} and $KDv^3 \in \calH$, costing $C e^{-3} N^2$.
\item \emph{Streak horizontal divergence.} Including the minus sign of the forcing, the streak contributes
\begin{equation}\label{eq:end-streak}
  ik(s D\phi - s_y\phi - 2 s_z v^3).
\end{equation}
For the first term, we use the multiplier bound
\[
  \|(a/K)(s D\phi)_k\|_{L^2_z}
  \lesssim a^{1/2+1/12}\|s\|_{H^{1/2}_z}\|K^{-1/2} D\phi_k\|_{L^2_z}.
\]
Indeed, for $\|Kg\|_{L^2_z} = 1$, the bound $K(\ell_s+\ell_g)^{1/2} \le \langle\ell_s\rangle^{1/2} + K(\ell_g)^{1/2}$ and discrete Young with $K^{-1/2} \in \ell^{12}$, $\langle\ell\rangle^{-1/2} \in \ell^{12/5}$ give $\|K^{1/2}(sg)\|_{L^2_z} \lesssim a^{-1/2+1/12}\|s\|_{H^{1/2}_z}$, and duality yields the bound. Since $s \in L^\infty_y H^{1/2}_z$ by modal interpolation, \eqref{eq:rough-phi}--\eqref{eq:rough-phi-l2} bound the remaining factor by $C a^{1/12}\min(1, e^{-1}a^{-1/3}) \lesssim e^{-1/4}$.
\item \emph{Frequency localization of $s_L$.} The $s_E$ gradient terms cost $C e^{-3} N^2$ by~\eqref{eq:early-emb}. For $s_L$, the Section~\ref{sec:early-76} product estimate gains $(a/H)^{1/2}$ whenever either tested factor is supported in $K > H \ge a$ (since the $L^2_z$ product costs $C a^{-1/2} H^{-1}$ and its $H^1_z$ norm costs $C a^{-1/2}$). Setting $H = \Lambda^{24}$ leaves only $a \le \Lambda^9$ and both $K \le H$, since the bound $CT e^{-1} a^{-1/3} N^2$ absorbs all logarithms on the complement (with exponents $9/3 - 2 = 1 > 0$ and $(24-9)/2 - 2 = 11/2 > 0$).

On the retained modes, $s_{Ly}\phi$ costs $CT\Lambda^p N^2$ by~\eqref{eq:rough-phi}, leaving only $s_{Lz} v^3$ with low $v^3$ and $|\ell| \le 2H$ on $s_L$. We may retain this product at \emph{all} output frequencies. Its part with $K>H$ has the same gain $(a/H)^{1/2}$ by the high frequency of the test. This convention avoids a projection on the product in the normal equation.
\end{itemize}

\subsection{Cancellation of the remaining streak stretch}\label{sec:end-early-cancel}

The last product has the same coefficient as the commutator of shear transport with the Laplacian. To use this identity we need a factor which vanishes on the walls and whose evolution is known. The part of the spanwise velocity carried by the horizontal curl has both properties.

Let $Q_l$ restrict to $a \le \Lambda^9$, $K \le H$, and $Q_z$ to $|\ell| \le 2H$ on a mean. Let $u$ be the $v^3$-component recovered from $Q_l\omega$ driven solely by its initial data and $i\ell\phi$ via Section~\ref{sec:rough}. It solves $\calL_t u = F_u$ ($\calL_t = \partial_t - \nu\Delta + y\partial_x$) with zero wall traces, where $F_u$ is the Fourier recovery of $Q_l(i\ell\phi)$, and obeys
\[
  \|K u\|_{L^\infty L^2} + e^3\|K\nabla u\|_\calH \lesssim X + d, \qquad
  \|F_u\|_{L^2 H^1} \lesssim \Lambda^p X, \qquad
  \|u\|_{L^2 H^2} \lesssim e^{-5}\Lambda^p(X + d)
\]
(testing by $-\Delta u$ and integrating $F_u$ by parts since $\phi|_{\partial} = 0$). The difference $Q_l v^3 - u$ costs $C\Lambda^p N$ in $\calH$ (using~\eqref{eq:rough-phi} for the longitudinal part and $C\Lambda^p e^{-2}\|f\|_\calH$ from~\eqref{eq:1d-time} with $N \le c_0 e^6$), so replacing the velocity by this curl response in~\eqref{eq:end-streak} costs $CT\Lambda^p N^2$ before $e^{-3}$.

We smooth the streak coefficient in the normal variable at length $b_0 = e^{1/10}$ and set
\[
  \kappa_0 = -\int_0^t \partial_z Q_z \exp(b_0^2 D_D^2) R^2(r)\,dr,
\]
where $D_D^2$ is the Dirichlet second derivative. Then $\kappa_0$ vanishes on the walls and at $t = 0$, $\|\partial_t\kappa_0\|_{L^\infty_{t,y} H^{-1/2}_z} \lesssim N$ by Section~\ref{sec:early-76}, and for $0 \le j \le 3$,
\begin{gather*}
  \|\nabla^j\partial_t\kappa_0\|_\infty \lesssim b_0^{-j}\Lambda^p N, \qquad
  \|\nabla^j\kappa_0\|_\infty \lesssim T b_0^{-j}\Lambda^p N, \\
  \|\partial_z Q_z s_L - \kappa_0\|_\infty \lesssim T\Lambda^p N\bigl(b_0^{1/2} + (\nu T)^{1/4}\bigr)
\end{gather*}
(since odd reflection of each Dirichlet coefficient is $1/2$-H\"older in $y$ and tangential heat differs from $1$ by at most $4\nu t H^2$). Replacing the retained product in~\eqref{eq:end-streak} by $\kappa_0 u$ is therefore affordable via~\eqref{eq:1d-time}.

In~\eqref{eq:os-w}, pass to the clamped variable $\phi + \kappa_0 u$, which has unchanged initial value and satisfies
\[
  \calL_t\Delta(\kappa_0 u) = -2ik D(\kappa_0 u) + \Delta F,
  \qquad
  F = \kappa_0 F_u + (\partial_t\kappa_0)u - \nu[\Delta,\kappa_0]u.
\]
The horizontal divergence in~\eqref{eq:end-streak} enters~\eqref{eq:os-w} with the operator $-D$. Its retained term therefore contributes $+2ikD(\kappa_0 u)$, cancelling $-2ik D(\kappa_0 u)$ above. Both factors vanish at the walls, so the product and its normal derivative vanish there.

Moreover $\|K^{-1}\nabla F\|_\calH \lesssim e^{-3}(N+d)^2$. The term $(\partial_t\kappa_0)\nabla u$ uses the Section~\ref{sec:early-76} dual product without logarithms, while $(\nabla\partial_t\kappa_0)u$, $\kappa_0 F_u$, and $\nu[\Delta,\kappa_0]u$ cost $C b_0^{-1}\Lambda^p e^{-1} N(N+d)$, $CT b_0^{-1}\Lambda^p N(N+d)$, and $C e^6 T b_0^{-3}\Lambda^p e^{-5} N(N+d)$, all with strict power margins (smallest margin $1/20$).

Undoing the change $\phi + \kappa_0 u \mapsto \phi$ in~\eqref{eq:rough-phi} divided by $K$ costs at most $C e^{-6}(N+d)^2$, using $u \in L^\infty H^1$ of size $C e^{-2}\Lambda^p(X+d)$ from the scalar test. The negative-time extension uses the unchanged initial normal vorticity, justified first for smooth $H^2\cap H^1_0$ data (where $\Delta(\kappa_0 u) \to 0$ in $L^2$ as $t \to 0$) and extended by density in $H^1_0$.

Combining all estimates gives $N \le C(d + e^{-6}(N+d)^2)$. Choosing $c_0$ small and then $c$ smaller closes Lemma~\ref{lem:early-endpoint} by continuity, and separation in Section~\ref{sec:mean} follows since $T > e^{-1}$ and $d/\nu \le c$.

\section{The moving cutoff and the adjoint tests}\label{sec:scaled}

In Sections~\ref{sec:scaled}--\ref{sec:time-endpoint} we return to the late linear problem of Sections~\ref{sec:tilted-76}--\ref{sec:time-76}, now under $D_* \le c$. The smoothing length of the mean and the width of the critical layer need no longer be comparable. We keep both lengths in the estimates and measure them in units of the streamwise wavelength.
 On a nonzero streamwise mode with $\nu a^2 \le 1$, we dilate both cross coordinates by $a$, multiply $V,B,S,\lambda$ and pressure by $a$, keep time unchanged, conjugate to $k = 1$, and denote the rescaled variables by the same letters. The walls are now at $j = \pm a$, the spanwise period is $aL_z$, and $ik$ becomes $i$. Put
\begin{gather*}
  \epsilon = (\nu a^2)^{1/3}, \qquad
  R = \min(1, a\rho), \qquad
  K = (1 - \partial_z^2)^{1/2}, \\
  \calL = -\epsilon^3\Delta + h + i(V - \lambda), \qquad
  -b_*\epsilon \le h \le 1.
\end{gather*}
Here $R \in (0,1]$ denotes the scaled smoothing length (unrelated to the earlier roll notation), and $\epsilon \lesssim R \le 1$. All implicit constants are uniform across the expanded domains (whose side lengths are bounded below). On fields $\nabla$ includes the Fourier derivative $i$, so the field gradient norm includes $L^2$. The scaled Couette profiles of Lemma~\ref{lem:two-walls} have decay parameters
\[
  H_j = \epsilon^{-1} + K + \epsilon^{-3/2}(|j-\lambda| + |h|)^{1/2},
\]
with opposite-wall moment bounded by $C/(a H_j)$ and uniformly invertible moment matrix.

\paragraph{The moving Fourier cutoff.}
In the original variables, we extend $S$ from $(-1,1)\times\T_{L_z}$ to a fixed larger torus via the reflected-dilate operator $E_c$ of Section~\ref{sec:tilted-76} (solving the $4\times 4$ Vandermonde system $\sum_{i=1}^4 c_i(-i)^j = 1$, $0 \le j \le 3$, which matches derivatives through order three and is bounded on $H^0$--$H^4$). With a smooth radial multiplier $\chi(\rho\xi)$ equal to $1$ on $|\rho\xi| \le 1$ and $0$ on $|\rho\xi| \ge 2$, set
\[
  S_\lo = \bigl(\chi(\rho D_{\mathrm F}) E_c S\bigr)|_\Omega,
  \qquad S_\hi = S - S_\lo,
\]
using $\rho = \min(\sqrt{\nu(t-T)},1)$ at frozen time $t \ge 2T$. For $j = 1,2$, Cauchy--Schwarz on $O(\rho^{-2})$ low modes and dyadic summation on high annuli give
\[
  \|\nabla^j S_\lo\|_\infty \lesssim \rho^{-1}\|S\|_{H^j} \lesssim c\rho^{2-j},
  \qquad
  \|\nabla^j S_\hi\|_\infty \lesssim \rho\|S\|_{H^{j+2}} \lesssim c\rho^{2-j}
\]
by~\eqref{eq:mean-smooth}. The evolution and coordinate map $(Y,Z_0) = (V,z)$ always use the complete physical streak $S = S_\lo + S_\hi$, so the walls stay fixed and no time derivative ever falls on $\chi(\rho D_{\mathrm F})$.

In scaled variables, \eqref{eq:mean-smooth} translates to
\begin{equation}\label{eq:sc-S}
  \|\nabla S\|_\infty \lesssim c\sqrt{R}, \qquad
  \|\nabla^2 S\|_\infty \lesssim c, \qquad
  \|\nabla^{2+j} S\| \lesssim c R^{1-j} \qquad (0 \le j \le 2),
\end{equation}
since the pre-truncation factors are $\rho, a^{-1}, (a^2\rho)^{-1}$ and $a \gtrsim 1$. The same bounds apply to $\kappa = S_z/V_y$ with one fewer derivative. To keep track of the gain when a coefficient is integrated in the normal variable, we say a scalar coefficient $b$ has \emph{size $C_b$ at length $R$} if
\begin{equation}\label{eq:size-R}
  \|b\|_\infty \le C_b, \qquad \|\nabla^j b\| \le C_b R^{1-j} \qquad (0 \le j \le 2),
\end{equation}
which implies $\|b\|_M \lesssim C_b\sqrt{R}$ and $\|\nabla b\|_M + \|\nabla b\|_4 \lesssim C_b/\sqrt{R}$ in both physical and transformed coordinates. Products of such coefficients and multiplication by smooth functions of $\nabla V$ preserve class~\eqref{eq:size-R}.

Each component of $\nabla\kappa$ has size $Cc$ at length $R$ and satisfies $\partial_j\kappa = V_y^{-1} Z\partial_j S$ ($j = y,z$). The coefficients $r_1,r_2$ in~\eqref{eq:r1r2} are linear combinations of these components with smooth functions of $\nabla V$ as multipliers. For any such combination $b$ we have, componentwise,
\begin{equation}\label{eq:tan-dec}
  \nabla b = Z b_1 + b_2, \qquad \nabla^2 b = Z b_3 + b_4,
\end{equation}
where $b_1$ has size $Cc$ at length $R$ in~\eqref{eq:size-R}, and
\[
  \|b_2\|_2 \lesssim c R, \qquad
  \|b_2\|_\infty + \|b_2\|_{H^1} \lesssim c, \qquad
  \|b_3\|_2 + \|b_4\|_2 \lesssim c, \qquad
  \|b_3\|_4 \lesssim \frac{c}{\sqrt{R}}.
\]
Indeed, each summand of $b$ has the form $G Z\partial_j S$ with $G$ a smooth function of $\nabla V$. Thus
\[
 \partial_m(G Z\partial_j S)
 = Z(G\partial_{mj} S) + (\partial_m G) Z\partial_j S
   - (ZG)\partial_{mj} S - G(\partial_m\kappa)D\partial_j S .
\]
The first term gives $b_1$. Each remaining term is quadratic in second derivatives of $S$ with smooth bounded coefficients. Hence $\|b_2\|_2 \lesssim \|\nabla^2 S\|_\infty\|\nabla^2 S\|_2 \lesssim c^2 R$, while $\|b_2\|_\infty + \|b_2\|_{H^1} \lesssim c^2$ by~\eqref{eq:sc-S}. Another differentiation gives $b_3 = \nabla b_1$ and places $\nabla b_2$ and $-(\nabla\kappa)Db_1$ in $b_4$. In physical measure, $Z^* = -Z + D\kappa$.

\paragraph{Tangential integration by parts.}
The derivative in the first term of~\eqref{eq:tan-dec} can be transferred to a test function without producing a wall term. For a field $F$ we use the following norm, equivalent to a Hilbert norm, to record that gain.
\[
  [F] = \sqrt{R}\,\|F\| + \sup_{\|q\| + \sqrt{R}\,\|Zq\|\le 1} |\langle F,q\rangle|.
\]
Bounded multipliers with bounded $Z$-derivative act boundedly on $[\cdot]$, and $[F] \lesssim \|F\|$. Up to absolute constants, $[F] \le C$ is equivalent to $\sqrt{R}\|F\| \le C$ together with a decomposition $F = F_0 + Z F_1$ obeying $\|F_0\| + R^{-1/2}\|F_1\| \le C$ (realizable by Hahn--Banach extension or tangential frequency splitting at $|\ell| = R^{-1/2}$ in $(Y,Z_0)$). We need three properties of this norm.
\begin{enumerate}
\item If $-\Delta p = F$ with homogeneous Neumann data $Dp|_\partial = 0$, then
\begin{equation}\label{eq:neu-br}
  \|\nabla p\| + [\nabla^2 p] \lesssim [F].
\end{equation}
Energy gives $\|\nabla p\|$. We split $F = F_0 + Z F_1$ (with $\|ZF_1\| \lesssim \|F\| + [F]$) and solve $-\Delta p_j = F_j$. The derivative $Zp_1$ preserves $D(Zp_1)|_\partial = 0$ since $\kappa|_\partial = 0$, while $\|p - p_0 - Zp_1\|_{H^2} \lesssim \|[\Delta,Z]p_1\| \lesssim (1+R^{-1/2})\|F_1\|$ by~\eqref{eq:size-R} and $H^1 \hookrightarrow L^4$. Commuting $Z$ past $\nabla^2$ and approximating $F_1$ in the graph norm of $Z$ prove~\eqref{eq:neu-br}.
\item The boundary trace obeys $\|K^{-1/2} F|_j\| \lesssim [\nabla F]$. We pair against a harmonic extension $H$ of unit $H^{1/2}$ wall data (with $\|H\|_{H^1} \lesssim 1$), integrate $D(F\bar H)$, and bound $\|F\| \lesssim [\nabla F]$ by solving $-\Delta p = g$ with homogeneous Neumann data.
\item For any $b$ obeying~\eqref{eq:tan-dec} (and any additional bounded cutoff in $Y$ alone, without differentiating the cutoff),
\begin{equation}\label{eq:prod-br}
  [\nabla b\,Q] \lesssim c\bigl(\|Q\|_N + \|ZQ\| + \|Q\|\bigr).
\end{equation}
The bound on $\|\nabla b\|_M$ controls $\sqrt{R}\|\nabla b\,Q\|$. For the dual part we move $Z$ in~\eqref{eq:tan-dec} onto $Q$ or the test using $\|b_1\|_\infty$ or $\|b_1\|_M$.
\end{enumerate}

\paragraph{Adjoint tests near a wall.}
The Dirichlet inverse has an extra gain when its input vanishes at the wall nearest to the critical level. We will need this gain for the velocity itself, and a bound without it for the wall moments.
Let $q = \calL_D^{-*}\psi$. Lemma~\ref{lem:dir-inv} holds with $a=1$, $\delta = \mu = \epsilon$, $\nu = \epsilon^3$, and in its second line one may use $J_0(\psi) = \|\psi\|_M + \sqrt{\epsilon}\,\|\nabla\psi\|$ by integrating first in $Y$ and using $|V-j| \asymp |y-j|$. Define the spectral wall-distance scale
\[
  l = \begin{cases}
    \min\bigl(1,\, \epsilon + \dist(\lambda, \{-a,a\})\bigr), & \lambda \in [-a,a], \\
    \epsilon, & \lambda \notin [-a,a],
  \end{cases}
\]
and consider the two test classes
\[
  \mathrm{I}: \quad \|\psi\|_{H^1} \le 1;
  \qquad\qquad
  \mathrm{II}: \quad \psi|_\partial = 0, \quad \|\psi\|_{H^2} \le 1,
\]
with scale $m_0 = 1$ in Class~I and $m_0 = l$ in Class~II. Then
\begin{equation}\label{eq:adj-test}
  \|\nabla q\| \lesssim m_0\epsilon^{-3/2}, \qquad
  \|q\|_\infty \lesssim m_0\epsilon^{-3/2}, \qquad
  |\langle T,\nabla q\rangle| \lesssim m_0\epsilon^{-3/2}[T],
\end{equation}
and on the critical strip $|Y-\lambda| \le C\epsilon$ and either wall strip of thickness $C\epsilon$, $\|q\|_{\mathrm{strip}} \lesssim m_0/\sqrt{\epsilon}$ together with the corresponding dual estimate with $[T]$ for $T$ supported there.

To prove~\eqref{eq:adj-test} we split $\psi = \psi_\lo + \psi_\hi$ at tangential frequency $|\ell| = R^{-1}$ in $(Y,Z_0)$. In Class~I, the $M$-norms of $(\psi, \psi_\hi, Z\psi_\lo)$ are bounded by $C b$ with $b \in \{1, \sqrt{R}, R^{-1/2}\}$ and their gradients by $C(1, 1, R^{-1})$. In Class~II, the same bounds hold for their first transformed derivatives.

For Class~I, Lemma~\ref{lem:dir-inv} gives $\|q\| + \epsilon\|\nabla q\| \lesssim b/\sqrt{\epsilon}$.

For Class~II, on $d_Y = |Y-\lambda| \le 2$ the $L^2_{Z_0}$ norm of the input is $O(b(l + d_Y))$ by the wall condition (and $O(b)$ globally). Dividing by $h - i(Y-\lambda)$ with a smooth cutoff vanishing on $d_Y \le \epsilon$ and equal to $1$ on $d_Y \ge 2\epsilon$ defines $q_1$ vanishing at the walls with $\|\nabla q_1\| \lesssim b(\epsilon^{-1/2} + l\epsilon^{-3/2})$ and $\|q_1\|_{\mathrm{strips}} \lesssim bl/\sqrt{\epsilon}$. The remainder $q - q_1$ has critical-strip $L^2$ source $O(bl\sqrt{\epsilon})$ plus dual source $\epsilon^3\Delta q_1$, giving $\|q - q_1\| + \epsilon\|\nabla(q-q_1)\| \lesssim bl/\sqrt{\epsilon}$ by Lemma~\ref{lem:dir-inv}.

Differentiating the low-frequency solution $q_\lo$ by $Z$ produces a commutator bounded in the Dirichlet dual by $C\epsilon^3\|\nabla q_\lo\| + C\epsilon^3 R^{-1/2}\|\nabla q_\lo\|$ (using $L^4$--$L^2$--$L^4$ on $(\Delta\kappa)Dq_\lo$ and zero wall trace), matching the factor $b = R^{-1/2}$. Thus $q_\lo$ tests the dual part of $[T]$ and $q_\hi$ tests $\sqrt{R}\|T\|$.

For the supremum in Class~I, interpolation between $L^2$ and $H^2$ gives the claim. In Class~II we interpolate only the remainder. For the unsplit input, differentiating the quotient twice gives $\|\Delta q_1\| \lesssim l\epsilon^{-5/2}$. The three contributions, according as zero, one or two derivatives hit the denominator or cutoff, are bounded by $C\epsilon^{-1}$, $C\epsilon^{-3/2}$ and $C(l\epsilon^{-5/2}+\epsilon^{-3/2})$. The $L^2$ source of $q-q_1$ is therefore $O(l\sqrt{\epsilon})$, so that~\eqref{eq:dir-inv} gives $\|\Delta(q-q_1)\| \lesssim l\epsilon^{-5/2}$. Finally the wall trace and the embedding of $H^2$ into $C^{0,1/2}$ give $|q_1|\lesssim (l+d_Y)^{1/2}/d_Y$ on its support, at most $Cl\epsilon^{-3/2}$. This proves~\eqref{eq:adj-test}.

The third kind of test will recover the low frequencies of the wall moments. We use truncated harmonic wall tests $\psi$, equal to the harmonic extension of unit $L^2$ data on one wall truncated to $K \le \epsilon^{-1}$. By the maximal bound of Section~\ref{sec:tilted-76}, $\|\psi\|_M \lesssim 1$ and $\|\nabla\psi\| \lesssim \epsilon^{-1/2}$, so the ordinary gradient, strip, and supremum bounds of~\eqref{eq:adj-test} hold with $m_0 = 1$ (using $\|\psi\|_\partial \lesssim 1$ in the last test of~\eqref{eq:dir-inv} to obtain $\|\Delta q\| \lesssim \epsilon^{-5/2}$).

\section{Curvature pairing and clamped estimate at the endpoint}\label{sec:curvature}

In~\eqref{eq:norm-press} we estimated the $L^2$ norm of the curvature term before inverting the scalar operator. This forced $D_* \le ce$. Here we pair curvature with the adjoint inverse first. The derivative tangent to a level set can move to the test, and the odd part of the remaining singular kernel cancels across the level set. Near a wall we must also estimate the portion on which this symmetry is lost.

\begin{lemma}[Curvature pairing]\label{lem:curv-pair}
Suppose $\|W\|_{H^1} + \|f\|_{H^2} \le 1$ and $\|W\| + \|f\|_{H^1} \le l$. Let $A$ be any of
\[
  b W, \qquad b\nabla f, \qquad (\nabla b) f,
\]
where $b$ has size $Cc$ at length $R$ in~\eqref{eq:size-R}, with~\eqref{eq:tan-dec} required for the third case. Then
\begin{equation}\label{eq:curv-pair}
  |\langle A, q\rangle| \lesssim c m_0 \quad\text{in Classes I and II},
  \qquad
  |\langle A, q\rangle| \lesssim \frac{c}{\sqrt{R}} \quad\text{for truncated wall tests}.
\end{equation}
\end{lemma}

\begin{proof}
We suppress the common factor $c$ by homogeneity. By~\eqref{eq:size-R} and $L^4$--$L^4$, terms of the first two types have $(L^2, M, H^1)$ bounds $C(\sqrt{R}, 1, R^{-1/2})$, while the third type has $(L^2, M, H^1)$ bounds $C(1, R^{-1/2}, R^{-1})$ by $H^2 \hookrightarrow L^\infty$. Moreover, for the third type~\eqref{eq:tan-dec} gives the tangential decomposition
\[
  A = Z A_1 + A_2, \qquad A_1 = b_1 f, \qquad A_2 = b_2 f - b_1 Zf,
\]
where $A_1$ satisfies the $(L^2, M, H^1)$ bounds $C(R, \sqrt{R}, 1)$ and $A_2$ obeys the regular bounds $C(\sqrt{R}, 1, R^{-1/2})$, since $\|b_2\|_2 \lesssim R$ by~\eqref{eq:tan-dec} and $\|f\|_\infty + \|b_2\|_\infty + \|b_2\|_{H^1} \lesssim 1$. For all three original types we also have
\begin{equation}\label{eq:curv-M}
  \|A\|_M \lesssim \sqrt{l/R},
\end{equation}
since $\|W\|_M + \|\nabla f\|_M \lesssim \sqrt{l}$ and $\|f\|_\infty \lesssim \sqrt{l}$.

To exhibit the cancellation in the normal variable, let $p(Y) = \chi((Y-\lambda)/\epsilon)/(h + i(Y-\lambda))$ with a smooth even cutoff $\chi$ equal to $0$ on $[-1,1]$ and $1$ outside $[-2,2]$, and put $p_w = p\chi_w$, where $\chi_w(Y)$ vanishes at both walls and equals $1$ outside wall strips of width $C\epsilon$ (taken disjoint by a period-dependent factor). Testing $\calL^* q = \psi$ against $p_w A$ yields
\[
  \langle A, q\rangle
  = \langle p_w A, \psi\rangle
  + \bigl\langle (1 - (h + i(Y-\lambda))p_w)A,\, q\bigr\rangle
  - \epsilon^3\langle \nabla(p_w A), \nabla q\rangle.
\]
For a term with $(L^2, M, H^1)$ bounds $Cb(\sqrt{R}, 1, R^{-1/2})$, the two error sources cost $Cb\sqrt{\epsilon}$ (supported on the strips) and $Cb\epsilon^{3/2}$ (since $\|p_w\|_\infty \lesssim \epsilon^{-1}$ and $\|\partial_Y p_w\|_{L^2_Y} \lesssim \epsilon^{-3/2}$). By~\eqref{eq:adj-test}, these errors have the required bounds for $b = 1$ and for wall tests with $b = R^{-1/2}$.

For the third type in Classes~I and~II, apply this with $b = R^{-1/2}$ against $\psi_\hi$, and use $A = Z A_1 + A_2$ against $\psi_\lo$. Moving $Z$ from $Z A_1$ onto $q_\lo$ (commuting past $\nabla$ with bounded derivatives of $\kappa$ and using $Zp_w = 0$) pairs $b = \sqrt{R}$ against the $R^{-1/2}$ cost of $Zq_\lo$.

Removing $\chi_w$ in the principal pairing is bounded identically using strip width $C\epsilon$, $|p| \le C/\epsilon$, and the strip $M$-norms of $\psi$ ($O(1)$ in I, $O(l)$ on the critical strip and $O(\epsilon)$ on wall strips in II, with factors $\sqrt{R}, R^{-1/2}$ on high and differentiated low tests).

It remains to bound the principal pairing $\langle p A, \psi\rangle$. We first change variables to transformed coordinates $(Y,Z_0) = (V,z)$ with volume element $dy\,dz = J\,dY\,dZ_0$, where $J = V_y^{-1}$ is a smooth function of $\nabla V$, and absorb $J$ into $A$ before taking any tangential derivative. We write $\widetilde A = J A$. Because $J \asymp 1$ and $\|\nabla J\|_\infty \lesssim c$, $\|\nabla^j J\|_2 \lesssim c R^{1-j}$ ($j = 1,2$) by~\eqref{eq:sc-S}, multiplying $b$ by $J$ preserves both class~\eqref{eq:size-R} and the decomposition~\eqref{eq:tan-dec}. Explicitly, for the third type,
\[
  \widetilde A = J(\nabla b)f = Z(\widetilde A_1) + \widetilde A_2,
  \qquad
  \widetilde A_1 = J b_1 f, \qquad
  \widetilde A_2 = \bigl(J b_2 - (ZJ) b_1\bigr)f - J b_1 Zf.
\]
Here $ZJ = -V_y^{-2} Z V_y$ is a bounded smooth function of $\nabla V$ times $\nabla^2 S$, so $\|ZJ\|_\infty \lesssim c$ and $\|ZJ\|_2 \lesssim c R$ by~\eqref{eq:sc-S}. Hence $(ZJ)b_1$ has the same $(L^2, L^\infty, H^1)$ bounds as $b_2$, so $\widetilde A_1$ retains the bounds $C(R,\sqrt{R},1)$ and $\widetilde A_2$ retains the regular bounds $C(\sqrt{R},1,R^{-1/2})$. Because $Z = \partial_{Z_0}$ in $(Y,Z_0)$, integrating by parts in $dY\,dZ_0$ transfers $Z$ directly onto $\bar\psi$ via $Z^* = -\partial_{Z_0}$. The Jacobian has already been accounted for.

We split the $Y$-integral into three geometric regions ($d_Y = |Y-\lambda|$).
\begin{enumerate}
\item \emph{Away from the critical level ($d_Y > l$ in Class~II when $l < 1$, and $d_Y \ge R$).}
In Class~II with $l < 1$, on $d_Y > l$ the wall condition gives $\|\psi/d_Y\|_M \lesssim 1$ (and $\|\psi\|_2 \lesssim 1$ on $d_Y > 1$). Pairing with the $L^2$ norm $O(l)$ of the first two types (or $\|\nabla b\|_2 \lesssim 1$ and $\|f\|_N \lesssim l$ for the third) bounds this region by $Cl$. If $l = 1$, the Class~I estimates suffice. Otherwise on $d_Y \le l$ in Class~II we have $\|\psi\|_M \lesssim l$.

On $d_Y \ge R$ (in Class~I or the remaining part of Class~II), $\|p\|_{L^2_Y(d_Y\ge R)} \lesssim R^{-1/2}$, so Cauchy--Schwarz in $Y$ paired with the $L^2$ bounds above---splitting $\widetilde A = \partial_{Z_0}\widetilde A_1 + \widetilde A_2$ for the third type and moving $\partial_{Z_0}$ onto $\psi_\lo$---pairs each factor $\sqrt{R}$ or $R^{-1/2}$ on $\widetilde A$ against the reciprocal factor on $\psi_\hi$ or $Z\psi_\lo$, costing $Cm_0$. For truncated wall tests, the unsplit $L^2$ bound costs $C/\sqrt{R}$.

\item \emph{Asymmetric near-wall part of $d_Y < R$.}
Let $r_0 = \min(R,\, \tfrac{1}{2}\dist(\lambda,\{-a,a\}))$ for interior $\lambda \in (-a,a)$ (and $r_0 = 0$ outside). In Class~II further restrict to $r_0 \le l$. On the asymmetric complement $\{d_Y < R\} \setminus \{d_Y \le r_0\}$ (intersected with $d_Y \le l$ in II), either $p$ vanishes or $\int |p(Y)|\,dY \lesssim 1 + \log^+(R/l)$ when $l \le R$ (and $O(1)$ when $l > R$). If $l \le R$, applying~\eqref{eq:curv-M} gives $\sqrt{l/R}(1+\log(R/l)) \lesssim 1$, costing $C m_0$. If $l > R$, apply the same low/high split with the $M$-bounds (or the unsplit $M$-bound for wall tests).

\item \emph{Symmetric critical subinterval $d_Y \le r_0$.}
For each piece $(\widetilde A_{\mathrm{piece}}, \psi_{\mathrm{piece}})$ of the bilinear form (regular/$\widetilde A_2$ with $b = 1$, unsplit third type against $\psi_\hi$ with $b = R^{-1/2}$, and $\widetilde A_1$ against $\partial_{Z_0}\psi_\lo$ with $b = R^{1/2}$), we write
\[
  N(Y) = \int \widetilde A_{\mathrm{piece}}(Y,Z_0)\,\overline{\psi_{\mathrm{piece}}(Y,Z_0)}\,dZ_0.
\]
We first integrate the constant $N(\lambda)$. The odd part of $p(Y) = \chi((Y-\lambda)/\epsilon)/(h + i(Y-\lambda))$ integrates to zero on $|Y-\lambda| \le r_0$, while the even part satisfies $\int_{|s|\le r_0} |h|/(h^2 + s^2)\,ds \le \pi$, so $|N(\lambda)\int_{d_Y\le r_0}p(Y)\,dY| \lesssim |N(\lambda)| \lesssim m_0$ by the $M$-bounds already recorded.

For the remainder $N(Y) - N(\lambda)$, we write
\begin{align*}
  N(Y) - N(\lambda)
  &= \int \bigl(\widetilde A_{\mathrm{piece}}(Y) - \widetilde A_{\mathrm{piece}}(\lambda)\bigr)\overline{\psi_{\mathrm{piece}}(Y)}\,dZ_0 \\
  &\quad + \int \widetilde A_{\mathrm{piece}}(\lambda)\,\overline{\bigl(\psi_{\mathrm{piece}}(Y) - \psi_{\mathrm{piece}}(\lambda)\bigr)}\,dZ_0.
\end{align*}
By the fundamental theorem of calculus in $Y$ and Cauchy--Schwarz, a Sobolev function $g$ on the strip satisfies $\|g(Y,\cdot) - g(\lambda,\cdot)\|_{L^2_{Z_0}} \le \sqrt{d_Y}\,\|\partial_Y g\|_2 \lesssim \sqrt{d_Y}\,\|\nabla g\|_2$, and whenever $\partial_Y g \in M$, $\|g(Y,\cdot) - g(\lambda,\cdot)\|_{L^2_{Z_0}} \le d_Y\,\|\partial_Y g\|_M$. For the coefficient factor, $\|\widetilde A_{\mathrm{piece}}\|_M \lesssim b$ and $\|\nabla\widetilde A_{\mathrm{piece}}\|_2 \lesssim b R^{-1/2}$, so
\[
  \|\widetilde A_{\mathrm{piece}}(Y) - \widetilde A_{\mathrm{piece}}(\lambda)\|_{L^2_{Z_0}} \lesssim b\sqrt{d_Y/R}.
\]
In Class~I, the corresponding test factor satisfies $\|\psi_{\mathrm{piece}}\|_M \lesssim b^{-1}$ and $\|\nabla\psi_{\mathrm{piece}}\|_2 \lesssim b^{-1} R^{-1/2}$ (since $1 \le R^{-1/2}$ for $b = 1$, $1 = R^{1/2} R^{-1/2}$ for $b = R^{-1/2}$, and $R^{-1} = R^{-1/2} R^{-1/2}$ for $b = R^{1/2}$), giving $\|\psi_{\mathrm{piece}}(Y) - \psi_{\mathrm{piece}}(\lambda)\|_{L^2_{Z_0}} \lesssim b^{-1}\sqrt{d_Y/R}$. Hence $|N(Y) - N(\lambda)| \lesssim \sqrt{d_Y/R}$, and integrating against $|p(Y)| \le d_Y^{-1}$ over $d_Y \le r_0 \le R$ yields $\int_0^R R^{-1/2} d_Y^{-1/2}\,d(d_Y) \lesssim 1 = m_0$.

In Class~II, on $d_Y \le r_0 \le \min(R,l)$, the test factor obeys $\|\psi_{\mathrm{piece}}\|_M \lesssim l b^{-1}$ and $\|\partial_Y\psi_{\mathrm{piece}}\|_M \lesssim b^{-1}$ from Section~\ref{sec:scaled}, yielding the Lipschitz difference $\|\psi_{\mathrm{piece}}(Y) - \psi_{\mathrm{piece}}(\lambda)\|_{L^2_{Z_0}} \lesssim b^{-1} d_Y$. Thus $|N(Y) - N(\lambda)| \lesssim l\sqrt{d_Y/R} + d_Y$, whose integral against $d_Y^{-1}$ over $d_Y \le r_0 \le \min(R,l)$ is bounded by $l\int_0^R R^{-1/2} d_Y^{-1/2}\,d(d_Y) + \int_0^l 1\,d(d_Y) \lesssim l = m_0$.

Finally, for a truncated harmonic wall test on $d_Y \le r_0 \le \min(R,\, \tfrac{1}{2}\dist(\lambda,\partial))$, differentiating the Gaussian formula for $e^{-sK}$ in Section~\ref{sec:tilted-76} and absorbing $s^2/t$ into the exponential bounds its vertical derivative kernel by $C/s$ times a comparable Poisson kernel. Using $V_y \asymp 1$ yields $\|\partial_Y\psi(Y,\cdot)\|_{L^2_{Z_0}} \lesssim \dist(\lambda,\partial)^{-1}$ uniformly on $d_Y \le r_0$, hence $\|\psi(Y) - \psi(\lambda)\|_{L^2_{Z_0}} \lesssim d_Y/\dist(\lambda,\partial)$. Pairing against unsplit $\widetilde A$ (with $b = 1$ or $b = R^{-1/2}$) gives $|N(Y) - N(\lambda)| \lesssim b\sqrt{d_Y/R} + b\,d_Y/\dist(\lambda,\partial)$, whose integral against $d_Y^{-1}$ over $d_Y \le r_0$ is bounded by $Cb \lesssim R^{-1/2}$.
\end{enumerate}
This proves~\eqref{eq:curv-pair}.
\end{proof}

We now recover the clamped velocity. The first class of tests controls its gradient and the second gives the extra gain close to a wall. The harmonic tests determine the amplitudes of the two wall profiles.

\begin{lemma}[Endpoint clamped normal estimate]\label{lem:norm-end}
In scaled variables, suppose $W|_\partial = 0$, $DW|_j = \gamma_j$ ($j = \pm a$), and
\[
  \calL W + (D + \kappa\partial_z)(p_0 + p_H) = F,
  \qquad \Delta p_0 = -2i V_y W, \quad Dp_0|_\partial = 0, \qquad \Delta p_H = 0.
\]
Set $M_j = |j - \lambda|$ in scaled variables and
\[
  \mathfrak{g}(\gamma)
  = \sum_{j=\pm a}\Bigl\{(1 + \sqrt{M_j})\|\gamma_j\| + \epsilon^2\|K^{3/2}\gamma_j\|\Bigr\}.
\]
Then
\begin{equation}\label{eq:norm-end}
  \|\nabla W\| + l^{-1}\|W\| + \epsilon^{5/4}\|\Delta W\| + \epsilon^{-3/2}\|\nabla p_H\|
  \lesssim \epsilon^{-3/2}[\nabla F] + \mathfrak{g}(\gamma).
\end{equation}
\end{lemma}

\begin{proof}
By homogeneity we may normalize the sum of both sides to $1$. We write $E$ for the right-hand side. As in~\eqref{eq:norm-press}, $w = \Delta W$ satisfies $\calL w = \Delta F + A - [\Delta,\kappa]\partial_z p_H$, where $A$ collects the curvature terms from $W$ and $p_0$. By elliptic regularity for $f = \partial_z p_0$, $\|f\|_{H^2} \lesssim 1$ and $\|f\|_{H^1} \lesssim l$, so Lemma~\ref{lem:curv-pair} applies to $A$ (in particular $\|A\| \lesssim c$).

Writing $[\Delta,\kappa]\partial_z p_H = 2\divop(\partial_z p_H\,\nabla\kappa) - (\Delta\kappa)\partial_z p_H$, the divergence costs $Cc\epsilon^{3/2}$ in the dual gradient norm, while the product has $L^1$ norm $Cc\epsilon^{3/2}$ (paired via $\|q\|_\infty$ in~\eqref{eq:adj-test}) and dual gradient norm $Cc\epsilon^{3/2}/\sqrt{R}$ by $L^4$--$L^2$--$L^4$.

We write $w = w_C + w_N$ using the scaled Couette profiles with amplitudes $d_j$ normed by
\[
  \mathfrak{b}(d) = \sum_{j=\pm a}\Bigl\{\sqrt{R}\,\|d_j\| + (1+\sqrt{M_j})\|K^{-1/2}d_j\| + \epsilon^2\|K^{3/2}d_j\|\Bigr\}.
\]
The extra Dirichlet source $-i S w_C$ has $L^2$ norm $Cc\sqrt{\epsilon}\,\mathfrak{b}(d)$ by~\eqref{eq:sc-S}, and in Class~II gains $l$ via
\[
  |\langle S w_C, q\rangle| \lesssim c\sqrt{R}\,\epsilon^{3/2}\sum_j \|d_j\|\|\nabla q\|,
\]
using $\|q(j\mp r,\cdot)\| \le \sqrt{r}\,\|\nabla q\|$ and $r H_j e^{-c_0 H_j r} \lesssim e^{-c_0' r/\epsilon}$.

Put $E' = E + c + c\mathfrak{b}(d)$. Integrating $\Delta F$ by parts once and applying~\eqref{eq:dir-inv}, \eqref{eq:adj-test}, and~\eqref{eq:curv-pair} gives $\|w_N\| + \epsilon\|\nabla w_N\| \lesssim E'/\epsilon$, $|\langle w_N,\psi\rangle| \lesssim E' m_0$ in Classes~I and~II, and $C E'/\sqrt{R}$ for truncated wall tests. For the last test we use $\sqrt R\,\|\nabla F\|\le [\nabla F]$ and the ordinary gradient bound for $q$.

Hence the moments $b_j$ of $w_N$ satisfy $\|K^{-1/2}b_j\| \lesssim E'$ (Class~I on harmonic extensions) and $\epsilon^2\|K^{3/2}b_j\| \lesssim E'$ (ordinary $\nabla w_N$ bound).

To control high frequencies in $\sqrt{R}\|b_j\|$, we localize the $L^2$ adjoint test $q = \calL_D^{-*}g$ ($\|g\| = 1$). By~\eqref{eq:dir-inv}, $\|(\epsilon + |Y-\lambda|)q\| \lesssim 1$, so $|\langle A,q\rangle| \lesssim c/\sqrt{\epsilon R}$ from $\|A\|_M \lesssim R^{-1/2}$. The remaining sources obey the same bound, yielding $\|w_N\| \lesssim E'/\sqrt{\epsilon R}$. Consequently frequencies $K > \epsilon^{-1}$ contribute at most $C E'/\sqrt{R}$ to the moments via the $K^{-1/2}$ harmonic factor.

For $M = M_j > 1$, we test as in~\eqref{eq:mom-76} with cutoff width $s = \epsilon^{3/2}/\sqrt{M}$ and $K \le 1/s$. High frequencies and the moment cutoff error each cost $C s^{3/2}\epsilon^{-2} E' \lesssim E'/\sqrt{M}$ (using $\sqrt{M}\,s^{3/2}\epsilon^{-2} = \epsilon^{1/4} M^{-1/4} \lesssim 1$). The $L^2$ inputs cost $C E'$, the dual inputs and diffusion cost $C E'\epsilon s^{-1/2} \lesssim E'\sqrt{M}$, and $(V-j)H_c$ has bounded $H^1$ norm tested by Class~I, giving $\sqrt{M}\|b_j\| \lesssim E'$.

Thus $\mathfrak{b}(b) \lesssim E'$. Since the scaled Couette moment matrix is uniformly invertible in $\mathfrak{b}$ (off-diagonal $O(1/(aH_j))$ against weight ratios $O(1+\sqrt{a})$), matching $\pm\gamma_j$ and absorbing yields $\mathfrak{b}(d) \lesssim E + c$.

The profiles in $w_C$ give $\|\nabla\Delta_D^{-1}w_C\| \lesssim \sqrt{\epsilon}\sum\|d_j\|$. A second bound is $\|\Delta_D^{-1}w_C\| \lesssim \epsilon\sum\|K^{-1/2}d_j\|$ by one-dimensional vertical trace interpolation on $\Delta_D^{-1}g$. Moreover,
\[
  \|w_C\| \lesssim \sum_j \|H_j^{1/2} d_j\| \lesssim \epsilon^{-5/4}\mathfrak{b}(d),
  \qquad
  \epsilon^{3/2}\|K^{-1/2} w_C|_\partial\| \lesssim \mathfrak{b}(d),
\]
using $\|K^{1/2}d_j\| \lesssim \epsilon^{-1}\mathfrak{b}(d)$ and $M_j^{1/4}\|d_j\| \lesssim \epsilon^{-1/2}\mathfrak{b}(d)$ by interpolation. Finally, $Dp_H = \epsilon^3 w + F$ at the walls and item~2 following~\eqref{eq:neu-br} give $\|\nabla p_H\| \lesssim \epsilon^{3/2}(E+c)$. Undoing the normalization and absorbing $Cc$ proves~\eqref{eq:norm-end}.
\end{proof}

\section{Endpoint frozen velocity estimate}\label{sec:frozen-endpoint}

The interior correction is now large enough that estimating it from the full normal velocity would use the very gradient bound we seek. We instead determine the regular part by inversion in the velocity norm. Only then do we estimate its derivatives.

We write $W = v^2 + \kappa U$ and $U = v^3$ as before, and define the scaled input and output norms
\begin{equation}\label{eq:z-norm}
\begin{split}
  \mathfrak{y}(g) &= [\nabla(g^2 + \kappa g^3)] + \|g^3\|, \\
  \mathfrak{z}(v) &= \|W\| + (\epsilon/R)^{1/2}\|\nabla W\| + \epsilon^{3/2} R^{-1/4}\|\Delta W\| \\
  &\quad + \epsilon^{1/2}\bigl(\|U\| + \|ZU\|\bigr)
         + \epsilon^{3/2}\bigl(\|\nabla U\| + \|\nabla ZU\|\bigr)
         + \epsilon^{5/2}\|\Delta U\|.
\end{split}
\end{equation}
We also use a splitting linear at each frequency, $\Delta U = T_1 + T_2$ with cost
\begin{equation}\label{eq:split-cost}
  \epsilon^{5/2}\bigl(\|T_1\| + \|ZT_1\|\bigr) + \epsilon^{3/2}\|T_2\|,
\end{equation}
which passes directly to time via Plancherel.

\begin{lemma}[Endpoint frozen velocity resolvent]\label{lem:frozen-end}
For smooth solenoidal no-slip fields solving the scaled version of~\eqref{eq:WU-sys} with projected forcing $g$,
\begin{equation}\label{eq:frozen-end}
  \mathfrak{z}(v) + \text{cost of~\eqref{eq:split-cost}} \lesssim \epsilon^{-3/2}\mathfrak{y}(g).
\end{equation}
No derivative of $g^1$ enters the right-hand side.
\end{lemma}

\begin{proof}
\emph{Implicit construction of the regular part.}
In the interior case, when $\lambda \in (-a,a)$ has distance at least $2\epsilon$ from both walls, we set $s = \min(1, |a-\lambda|, |-a-\lambda|) \asymp l \gtrsim \epsilon$. Otherwise $l \lesssim \epsilon$ and all correctors below are set to zero.

Given a regular part $W_g$, we define $\Delta p_g = -2i V_y W_g$ with $Dp_g|_\partial = 0$, $f = -\partial_z p_g$, and $u = \calL_D^{-1}f$. In the interior case we use $b_w, \theta, \psi, H, A_1, C_0, C_1$ from the formulas of Sections~\ref{sec:frozen-76-wall}--\ref{sec:frozen-76-crit} with cutoff length $s$, viscosity $\epsilon^3$, $k = 1$, walls $\pm a$, $H = \theta r_1$, $A_1 = H V_y$, $\calL C_0 = -\epsilon^3 H\nabla V\cdot\nabla u$, and $C_1 = \psi C_0$. The regular part is to satisfy
\begin{equation}\label{eq:reg-id}
  W = W_g + C_1 + \kappa b_w.
\end{equation}
Because $\|\nabla f\| \lesssim \|W_g\|$, \eqref{eq:dir-inv} gives $\|C_1\| \lesssim c\sqrt{\epsilon}\,\|W_g\|$, and with $s_j = |h + i(j-\lambda)| \ge s$, $P_j = \sqrt{s_j/\epsilon^3}$, $d_j = -f(j)/(h + i(j-\lambda))$, the trace and layer bounds give $\|\kappa b_w\| \lesssim c\sum_j P_j^{-3/2}\|d_j\| \lesssim c\sqrt{\epsilon}\,\|W_g\|$. Thus~\eqref{eq:reg-id} determines $W_g$ uniquely by a Neumann series on $L^2$ for small $c$. At fixed parameters the correction gains a derivative and vanishes at both walls. Iteration gives smoothness and the zero velocity trace without a prior uniform bound on the gradient of $W$.

We can therefore normalize by
\begin{equation}\label{eq:end-norm}
  \|\nabla W_g\| + l^{-1}\|W_g\| + \epsilon^{5/4}\|\Delta W_g\|
  + \epsilon^{-3/2}\bigl(\|\nabla p_H\| + \mathfrak{y}(g)\bigr) = 1.
\end{equation}
Then $\|f\|_{H^2} \lesssim 1$ and $\|f\|_{H^1} \lesssim l$. Differentiating by $Z$ gives a commutator of size $Cc\epsilon^3(\epsilon^{-5/2} + R^{-1/2}\epsilon^{-2}) \lesssim c\sqrt{\epsilon}$ in $L^2$. Thus~\eqref{eq:dir-inv} gives
\begin{equation}\label{eq:u-end}
  \|u\| + \epsilon\|\nabla u\| + \epsilon^2\|\Delta u\| \lesssim l\epsilon^{-1/2},
  \qquad
  \|Zu\| + \epsilon\|\nabla Zu\| + \epsilon^2\|\Delta Zu\| \lesssim \epsilon^{-1/2},
\end{equation}
and hence by one-dimensional embeddings and $[Z,\Delta]$,
\begin{equation}\label{eq:u-mix-end}
  \|u\|_\infty \lesssim \epsilon^{-1}, \qquad
  \|\nabla u\|_N + \|Z\nabla u\| \lesssim \epsilon^{-3/2}, \qquad
  \|\Delta u\|_N + \|Z\Delta u\| \lesssim \epsilon^{-5/2}.
\end{equation}

\emph{Wall terms at variable distance.}
In the interior case, trace interpolation and elliptic bounds yield
\begin{equation}\label{eq:dj-end}
  \|K^{1/2} d_j\| \lesssim \frac{l}{s_j}, \qquad
  \|K d_j\| \lesssim \frac{\sqrt{l}}{s_j}, \qquad
  \|K^{3/2} d_j\| \lesssim \frac{1}{s_j}, \qquad
  \|d_j\|_\infty \lesssim \frac{\sqrt{l}}{s_j}.
\end{equation}
Let $r$ be the wall distance on each support. Although $s P_j \gtrsim 1$, we must keep the derivatives of the cutoff. In the last two estimates below they contribute at most $C\epsilon^3 s^{-7/2}\|d_j\|$ and $Cc\epsilon^3 s^{-3/2}\|d_j\|$ even when $s \asymp \epsilon$, since $(K+P_j)^m\exp(-c_0s(K+P_j))\lesssim_m s^{-m}$ on the differentiated cutoff. Direct integration gives
\begin{equation}\label{eq:bw-end}
\begin{split}
  \|b_w\| + \|r\nabla b_w\| &\lesssim \sqrt{\epsilon}, \qquad
  \|r b_w\| + \|r^2\nabla b_w\| \lesssim \epsilon^{3/2}, \qquad
  \|b_w\|_\infty \lesssim \epsilon^{-1/2}, \\
  \|\nabla b_w\| + \|r\nabla^2 b_w\| &\lesssim \epsilon^{-3/4}, \qquad
  \|\nabla b_w\|_{L^2_y L^\infty_z} \lesssim \epsilon^{-1}, \\
  \|\calL\Delta b_w\| &\lesssim l\epsilon^{-3/2}, \qquad
  \|\kappa\calL b_w\|_{H^1} \lesssim c\epsilon^{3/2}.
\end{split}
\end{equation}
Consequently, using $\|D\kappa(j)\|_\infty \lesssim c$, $\|D\kappa(j)\|_{H^{3/2}} \lesssim c/R$, the 1D $H^{3/2}$ algebra estimate, and $s_j R \gtrsim \epsilon^2$,
\begin{equation}\label{eq:kbw-end}
  \|\kappa b_w\|_{H^1} \lesssim c\sqrt{\epsilon}, \qquad
  \|\Delta(\kappa b_w)\| \lesssim c\epsilon^{-3/4}, \qquad
  \mathfrak{g}\bigl(D(\kappa b_w)|_\partial\bigr) \lesssim c.
\end{equation}
By construction, $\Delta(u - b_w)|_\partial = 0$ and $\calL\Delta(u-b_w) = O_{L^2}(l\epsilon^{-3/2})$ by~\eqref{eq:u-end} and~\eqref{eq:bw-end}. The cutoff argument of~\eqref{eq:ur-far} (using the harmonic lift of size $C/s$ by~\eqref{eq:dj-end} and $\|\nabla b_w\| \lesssim 1 + \epsilon^{-3/4} s^{1/4}$, or disjointness of the cutoff derivative from the layers) yields
\begin{equation}\label{eq:ur-far-end}
  \|\nabla^2(u - b_w)\|_{\{|V-\lambda| \ge s/4\}} \lesssim \epsilon^{-3/2}.
\end{equation}

\emph{Interior pressure correction.}
Since the source of $C_0$ has $L^2$ norm at most $Cc\epsilon^{3/2}\min(l,\sqrt{R})$ (by~\eqref{eq:u-end}--\eqref{eq:u-mix-end} and $\|r_1\|_M \lesssim c\sqrt{R}$), \eqref{eq:dir-inv} and $\|C_0\|_\infty \lesssim c\epsilon^{-1/2} l$ give
\begin{equation}\label{eq:Ci-end}
  \|C_i\| + \epsilon\|\nabla C_i\| + \epsilon^2\|\Delta C_i\|
  \lesssim c\epsilon^{1/2}\min(l,\sqrt{R}) \quad (i = 0,1),
  \qquad
  \|\calL C_1 + \epsilon^3 H\nabla V\cdot\nabla u\|_{H^1} \lesssim c\epsilon^{3/2}.
\end{equation}
The pressure equation will use only the following comparison in the weaker norm.
\begin{equation}\label{eq:weak-comp}
  \bigl[\,2i C_1 - \epsilon^3 H\Delta u\,\bigr] \lesssim c\epsilon^{3/2}.
\end{equation}
Since $Z\psi = 0$, the cutoff $\psi$ acts boundedly on $[\cdot]$, and before multiplying by $\psi$, $\calL(2iC_0 - \epsilon^3 H\Delta u) = -\epsilon^3 H(\Delta f - i\Delta V\,u) + \epsilon^6(2\divop(\nabla H\,\Delta u) - (\Delta H)\Delta u)$.

For an adjoint test $q = \calL_D^{-*}g_*$ with $\|g_*\| \le 1$, $\|q\| + \epsilon\|\nabla q\| + \epsilon^2\|\Delta q\| \lesssim \epsilon^{-1}$, $\|q\|_M \lesssim \epsilon^{-3/2}$, $\|q\|_\infty \lesssim \epsilon^{-2}$. If in addition $\sqrt{R}\|Zg_*\| \le 1$, then $Zq$ obeys the first and $M$ bounds at extra cost $C R^{-1/2}$ (in particular $\|Z\nabla q\| \lesssim \epsilon^{-2}/\sqrt{R}$).

The first input yields $Cc\epsilon^2(1+\epsilon^{-1/2})$. The divergence uses~\eqref{eq:prod-br} with $Q = \Delta u$ and~\eqref{eq:u-mix-end} (plus $s^{-1}\|\Delta u\| \lesssim \epsilon^{-5/2}$ on a cutoff derivative), costing $Cc\epsilon^{6-5/2-2} = Cc\epsilon^{3/2}$.

For $(\Delta H)\Delta u$ we distinguish where the derivatives fall. Two cutoff derivatives cost $Cc\epsilon^6 s^{-2}\|\Delta u\|\|q\| \lesssim c\epsilon^{3/2}$. The mixed term costs $C\epsilon^6 s^{-1}\|\nabla r_1\|\|\Delta u\|\|q\|_\infty \lesssim c\epsilon^{3/2}$. Two derivatives on $r_1$ give ordinary cost $Cc\epsilon^6 R^{-1}\epsilon^{-5/2}\epsilon^{-3/2}$ (acceptable after $\sqrt{R}$), while the dual part uses~\eqref{eq:tan-dec} (costing $Cc\epsilon^{6-5/2-2}$ when $Z$ lands on $\Delta u$ or on lower terms via $L^2,L^2,L^\infty$, and $Cc\epsilon^{6-5/2-3/2} R^{-1/2}$ when $Z$ lands on $q$ via $L^2,N,M$). This proves~\eqref{eq:weak-comp}.

When derivatives fall on $A \in \{A_1, H\}$, the required bounds are
\begin{equation}\label{eq:A-br}
  [\nabla A\,\nabla u] + [\nabla^2 A\,u] \lesssim c\epsilon^{-3/2},
\end{equation}
using~\eqref{eq:prod-br} and~\eqref{eq:u-mix-end} on $\nabla A\,\nabla u$, and~\eqref{eq:tan-dec} with $\|b_3 u\| \lesssim c\epsilon^{-1}$, $\|b_3 Zu\| \lesssim c R^{-1/2}\epsilon^{-1}$, $s^{-2}\|u\| \lesssim \epsilon^{-3/2}$, and $s^{-1}\|\nabla r_1\|_4\|u\|_4 \lesssim c R^{-1/2}\epsilon^{-1}$ on $\nabla^2 A\,u$.

Solving $\Delta p_C = -2i V_y C_1$ with $Dp_C|_\partial = 0$ and applying~\eqref{eq:neu-br}, \eqref{eq:weak-comp}, and~\eqref{eq:A-br} to $p_C + \epsilon^3 A_1 u$ yields
\begin{equation}\label{eq:pC-end}
  \|\nabla p_C\| \lesssim c\epsilon^{3/2},
  \qquad
  \bigl[\nabla\bigl((D+\kappa\partial_z)p_C + \epsilon^3 H\nabla V\cdot\nabla u\bigr)\bigr]
  \lesssim c\epsilon^{3/2}.
\end{equation}

\emph{Reconstruction of the velocity.}
Let $p_w$ solve $\Delta p_w = -2i V_y\kappa b_w$, $Dp_w|_\partial = 0$, so that $\|p_w\|_{H^2} \lesssim c\epsilon^{3/2}$ by~\eqref{eq:bw-end}. We split $U = u + u_b$, where $u_b$ has Dirichlet input $g^3 - \partial_z(p_H + p_C + p_w) = O_{L^2}(\epsilon^{3/2})$, so
\[
  \|u_b\| + \epsilon\|\nabla u_b\| + \epsilon^2\|\Delta u_b\| \lesssim \sqrt{\epsilon},
  \qquad
  \epsilon^3\|[\Delta,\kappa]u_b\|_{H^1} \lesssim c\epsilon^{3/2}.
\]
In the interior case, the forcing of $W_g$ in Lemma~\ref{lem:norm-end} differs from $g^2 + \kappa g^3$ by $F_e$ obeying $[\nabla F_e] \lesssim c\epsilon^{3/2}$. The zeroth-order commutator on $u$ obeys~\eqref{eq:A-br} via~\eqref{eq:tan-dec}, and on $b_w$ uses~\eqref{eq:bw-end}. The first-order commutator uses the identity of Section~\ref{sec:frozen-76-asm} with~\eqref{eq:prod-br}, \eqref{eq:u-end}, \eqref{eq:ur-far-end}, and disjointness of $\supp\nabla\theta$ from the wall layers. The remaining $-2\epsilon^3 H\nabla V\cdot\nabla u$ cancels via~\eqref{eq:Ci-end} and~\eqref{eq:pC-end}. In the exterior region ($l \lesssim \epsilon$), $\|\Delta u\| \lesssim \epsilon^{-3/2}$ directly.

Applying~\eqref{eq:norm-end} and~\eqref{eq:kbw-end} bounds the first four terms of~\eqref{eq:end-norm} by $C(\epsilon^{-3/2}\mathfrak{y}(g) + c)$.

Absorbing $Cc$, restoring $W$ via~\eqref{eq:reg-id}, \eqref{eq:kbw-end}, and~\eqref{eq:Ci-end} (using $\epsilon^{-5/4} \lesssim \epsilon^{-3/2} R^{1/4}$), and setting $T_1 = \Delta u$, $T_2 = \Delta u_b$ (all measurable in the spectral parameter) proves~\eqref{eq:frozen-end}.
\end{proof}

\section{Fractional tangential input}\label{sec:fractional}

Products of a differentiated roll and a singular velocity gradient can occupy every tangential frequency below $1/R$. For these products we weaken the \emph{external} normal input norm in~\eqref{eq:frozen-end} to the fractional tangential space $J^\alpha = L^2_Y H^\alpha_{Z_0}$ in transformed coordinates. Define
\[
  |F|_* = \sqrt{R}\,\|F\| + \|F\|_{J^{-1/2}},
  \qquad
  \mathfrak{y}_*(g) = |\nabla(g^2 + \kappa g^3)|_* + \|g^3\|.
\]
The decomposition after~\eqref{eq:tan-dec} gives $|F|_* \lesssim [F]$ by interpolating $\|F_1\| \lesssim \sqrt{R}\,[F]$ and $\|ZF_1\| \lesssim [F]/\sqrt{R}$. Lipschitz multipliers act boundedly on $J^{\pm 1/2}$ by interpolation and duality, and $\|gh\|_{H^{-1/2}_z} \lesssim \|g\|_{H^{-1/2}_z}\|h\|_{H^1_z}$.

\begin{lemma}[Fractional tangential resolvent estimate]\label{lem:frac}
Estimate~\eqref{eq:frozen-end} holds with $\mathfrak{y}_*$ in place of $\mathfrak{y}$, and~\eqref{eq:neu-br} together with item~2 following it hold with $|\cdot|_*$ in place of $[\cdot]$.
\end{lemma}

\begin{proof}
Tangential translation preserves both walls and leaves the shear potential unchanged. We use the difference characterization
\[
  \|g\|_{J^{1/2}}^2 \asymp \|g\|^2 + \int_0^1 \|g(Y,Z_0+t) - g(Y,Z_0)\|^2\,\frac{dt}{t^2}.
\]
In $(Y,Z_0)$, the cross Laplacian is $(V_y^2 + V_z^2)\partial_Y^2 + 2V_z\partial_Y\partial_{Z_0} + \partial_{Z_0}^2 + (\Delta V)\partial_Y$, whose principal matrix is uniformly elliptic and Lipschitz by~\eqref{eq:sc-S}, while first derivatives of the matrix and $\Delta V$ lie in $L^\infty \cap H^1$. Hence translated differences $\Delta_t$ of these lower coefficients have $L^3$ norm $O(t^{2/3})$ for $0 < t \le 1$.

For $-\Delta p = G$ with $Dp|_\partial = 0$ (which transforms to $\partial_Y p = 0$, invariant under $Z_0$-translation), the translated difference satisfies $\|\Delta_t p\|_{H^2} \lesssim \|\Delta_t G\| + t^{2/3}\|G\|$ (using $L^3$--$L^6$ on lower-order coefficient differences), giving $\|\nabla^2 p\|_{J^{1/2}} \lesssim \|G\|_{J^{1/2}}$.

For $F \in J^{-1/2}$, energy gives $\|\nabla p\| \lesssim \|F\|_{J^{-1/2}}$ via $\|p\|_{J^{1/2}} \lesssim \|\nabla p\|$.

For the Hessian, let $P$ be the adjoint of $F \mapsto \nabla^2 p$ applied to a tensor $G$, satisfying $\int P\overline{-\Delta\varphi} = \int G:\overline{\nabla^2\varphi}$ for every homogeneous Neumann $\varphi \in H^2$. Transforming to $(Y,Z_0)$ (including $J$), subtracting its $t$-translate, and choosing $-\Delta\varphi$ to match the pulled-back $\Delta_t P$ gives $\|\Delta_t P\| \lesssim \|\Delta_t G\| + t^{2/3}\|G\|$. Thus $G \mapsto P$ is bounded on $J^{1/2}$, proving $\|\nabla^2 p\|_{J^{-1/2}} \lesssim \|F\|_{J^{-1/2}}$ by duality and hence~\eqref{eq:neu-br} and the wall trace bound with $|\cdot|_*$.

Next we prove that for $q = \calL_D^{-*}\psi$ in Classes~I and~II,
\begin{equation}\label{eq:frac-adj}
  \|\nabla q\|_{J^{1/2}} \lesssim m_0\epsilon^{-3/2}.
\end{equation}
We decompose $\psi = \sum_m \psi_m$ into disjoint dyadic bands $m \le (1+\ell^2)^{1/2} < 2m$ ($m = 1,2,4,\ldots$) in $Z_0$, with transformed $H^1$ (Class~I) or $H^2$ (Class~II) norm $D_m$ (so $\sum D_m^2 \lesssim 1$). Each band solution satisfies $\|\nabla q_m\| \lesssim m_0\epsilon^{-3/2} m^{-1/2} D_m$. In Class~I we use $J_0$ for $m \le \epsilon^{-1}$ and $\|\psi_m\| \lesssim D_m/m$ with~\eqref{eq:dir-inv} for $m > \epsilon^{-1}$. In Class~II we apply the divided-input argument of~\eqref{eq:adj-test} with $b = m^{-1/2} D_m$.

When we take a $Z_0$-translation difference of $\calL^* q = \psi$, the potential $i(Y-\lambda)$ is invariant, the transformed Laplacian commutator costs $Ct^{2/3}\|\nabla q\|$ in the dual gradient norm (moving one derivative onto the test and using $L^3$--$L^2$--$L^6$), and the input difference contributes at most $C m_0\epsilon^{-3/2}\sum_m m^{-1/2}\min(1,mt)D_m$.

The factor $\epsilon^3$ on the commutator cancels the dual-to-gradient cost $\epsilon^{-3}$. On $2^{-j-1} \le t \le 2^{-j}$, the square root of the contribution of the input to the difference integral is controlled by $C m_0\epsilon^{-3/2}\sum_{m=2^i} 2^{-|i-j|/2} D_m$, and discrete Young's inequality (together with $\int_0^1 t^{4/3}\,t^{-2}\,dt < \infty$) yields~\eqref{eq:frac-adj} without commuting a fractional operator with wall traces.

We now replace the external $\Delta F$ pairing in Lemma~\ref{lem:norm-end} by~\eqref{eq:frac-adj} (while keeping the $\sqrt{R}$ part for ordinary and truncated harmonic estimates). This proves Lemma~\ref{lem:frac}.
\end{proof}

\section{Time dependence and proof of Theorem~\ref{thm:endpoint}}\label{sec:time-endpoint}

We can now let the shear evolve. The pressure projection of the roll transport is the term that requires the fractional estimate. When we compare the velocities on successive time intervals, we also need the splitting of the tangential Laplacian.

\begin{lemma}[Time-dependent linear estimate at $d \le c\nu$]\label{lem:time-endpoint}
Under $d \le c\nu$, estimate~\eqref{eq:time-76} holds with $C\nu^{-1}$ in place of $C e^{-4}$.
\end{lemma}

\begin{proof}
On high streamwise modes $\nu a^2 > 1$, the weighted energy test of Section~\ref{sec:time-76} still closes because $\|\nabla B\|_\infty \lesssim d\rho^{-2} \lesssim ce^2$ by~\eqref{eq:mean-smooth} and $d \le c\nu$.

On the scaled range $\nu a^2 \le 1$, Lemma~\ref{lem:frac} excludes eigenvectors on $-b_*\epsilon \le h \le 1$ (and energy excludes $h > 1$), so Section~\ref{sec:spectral} yields the causal weighted $L^2_t$ estimate~\eqref{eq:frozen-end} with weight $\exp(\alpha\epsilon(t-t_*))$ and input norm $\mathfrak{y}_*$, together with the measurable frequency-line splitting~\eqref{eq:split-cost}.

The split is applied to the weighted response on the whole time line. Only its sum must agree with the Laplacian of the causal velocity. Each piece can be restricted to later blocks, whether or not it vanishes before the forcing starts.

For frozen times $t_i \ge t_1$ and $n = \epsilon|t - t_i|$, the ratio of $R(t)$ and $R_i = R(t_i)$ in either direction is $O(1+n)$ since $T \gtrsim \epsilon^{-1}$. Write $P(n)$ for a generic polynomial $C(1+n)^p$. Suppressing a common factor $cP(n)$, \eqref{eq:mean-smooth} gives the following bounds with $R = R_i$ and an extra factor $n$ on $r = S(t) - S(t_i)$.
\begin{equation}\label{eq:end-Br}
\begin{gathered}
  \begin{array}{c|cc}
    & B(t) & r = S(t) - S(t_i) \\ \hline
    \text{size } b & \epsilon^3 & \epsilon^2
  \end{array} \\
  \|F\|_{H^j} \lesssim b R^{1-j} \quad (1\le j\le 4), \qquad
  \|F\|_M \lesssim b, \qquad \|F\|_\infty \lesssim b R^{-1/4},
\end{gathered}
\end{equation}
using $H^{5/4}$ interpolation for the supremum, and hence by vertical interpolation and $H^1$ trace,
\begin{equation}\label{eq:end-ZF}
  \|\nabla F\|_M + \|\nabla F\|_4 \lesssim \frac{b}{\sqrt{R}},
  \qquad
  \|ZF\|_{L^\infty_Y H^{-1/2}_{Z_0}} \lesssim b.
\end{equation}
When $\mathfrak{z}(v) \le 1$ in the testing coordinates, interpolation (using exponent $1/2$ for 1D trace on $\nabla W$ and $1/4$ for $H^{5/4}$ on $W$) gives
\begin{equation}\label{eq:end-tab}
\begin{array}{ll}
  \|U\|_{J^1} \lesssim \epsilon^{-1/2}, &
  \|\nabla U\|_{J^1} \lesssim \epsilon^{-3/2}, \qquad \|U\|_\infty \lesssim \epsilon^{-1}, \\
  \|W\|_N \lesssim (R/\epsilon)^{1/2}, &
  \|\nabla W\|_N \lesssim \epsilon^{-1} R^{3/8}, \qquad \|W\|_\infty \lesssim \epsilon^{-3/4} R^{7/16},
\end{array}
\end{equation}
and $\|v\| \lesssim \epsilon^{-1/2}$ by divergence. By~\eqref{eq:end-ZF}, $H^{-1/2}\times H^1 \to H^{-1/2}$, and $J^1 \hookrightarrow N$, we have
\begin{equation}\label{eq:star-prod}
  |(ZF)Q|_* \lesssim b\|Q\|_{J^1}.
\end{equation}

We claim that for $\calB_r, \calC_B$ in scaled variables with $k = 1$ and the same tilt on both sides,
\begin{equation}\label{eq:end-pert}
  \mathfrak{y}_*(\calB_r v) + \mathfrak{y}_*(\calC_B v)
  \le c P(n)\epsilon^{3/2}\,\mathfrak{z}(v).
\end{equation}
For $\calB_r v$ ($b = \epsilon^2$), we estimate $rU$ using $M,N$. The term $\nabla(rW)$ costs $Cb(R^{-1/4} + R^{-1/2})(R/\epsilon)^{1/2}$. The Neumann projection potential has Laplacian $2i(r_y W + (Zr)U)$, handled by the same bound on $r_y W$, \eqref{eq:star-prod} on $(Zr)U$, and the starred~\eqref{eq:neu-br}. For $\calC_B v$ we take $b = \epsilon^3$ and again omit $cP(n)$.
\begin{itemize}
\item The scalar transport $B\cdot\nabla U$ costs $Cb\epsilon^{-3/2}$ by $M,N$. Combined normal transport $B\cdot\nabla W - (B\cdot\nabla\kappa)U$ has gradient cost
\[
  Cb\bigl(R^{-1/2}\epsilon^{-1} R^{3/8} + R^{-1/4}\epsilon^{-3/2} R^{1/4}\bigr)
  + Cb\bigl((1 + R^{-1/4})\epsilon^{-1} + \epsilon^{-3/2}\bigr).
\]
\item The reaction $v_c\cdot\nabla B = W DB + U ZB$ costs $Cb R^{-1/2}((R/\epsilon)^{1/2} + \epsilon^{-1/2})$ in $L^2$. For its gradient, $W\nabla DB + (\nabla W)DB$ costs
\[
  Cb\bigl(R^{-1/2}\epsilon^{-1} R^{3/8} + R^{-1}\epsilon^{-3/4} R^{7/16}\bigr),
\]
$(ZB)\nabla U$ uses~\eqref{eq:star-prod}, and for $U\nabla ZB$ the ordinary cost $Cb R^{-1}\epsilon^{-1}$ suffices after $\sqrt{R}$, while the dual part uses the identity
\[
  U\nabla ZB = Z(U\nabla B) - (ZU)\nabla B - U(\nabla\kappa) DB,
\]
whose bracket cost is $Cb(\epsilon^{-1}/\sqrt{R} + \epsilon^{-1})$ via $\|U\|_\infty \lesssim \epsilon^{-1}$, $\|ZU\|_4 \lesssim \epsilon^{-1}$, and~\eqref{eq:end-ZF}.
\item The projection pressure has homogeneous Neumann data and Laplacian equal to $2\sum_{j,m=2,3}\partial_j B^m\partial_m v^j$. Inserting $v^2 = W - \kappa U$ leaves already-bounded $\nabla B\,\nabla W$ and $\nabla B\,\nabla\kappa\,U$ terms plus $\sum_m (ZB^m)\partial_m U$, controlled by~\eqref{eq:star-prod} and the starred~\eqref{eq:neu-br}.
\end{itemize}
Because $R \gtrsim \epsilon$, every bound is $O(\epsilon^{3/2})$, proving~\eqref{eq:end-pert}.

For a change of testing time, put $q = \kappa(t) - \kappa_i = (r_z - \kappa_i r_y)/V_y(t)$. Suppressing $cP(n)$, \eqref{eq:sc-S} and~\eqref{eq:end-Br} give
\begin{equation}\label{eq:end-q}
  \|q\|_\infty \lesssim \frac{\epsilon^2}{R}, \qquad
  \|q\|_M \lesssim \frac{\epsilon^2}{\sqrt{R}}, \qquad
  \|\nabla q\|_M \lesssim \frac{\epsilon^2}{R^{3/2}}, \qquad
  \|\nabla^2 q\| \lesssim \frac{\epsilon^2}{R^2}.
\end{equation}
If~\eqref{eq:z-norm} and~\eqref{eq:split-cost} have combined size $1$ at $t_i$, then
\begin{equation}\label{eq:end-trans}
  \mathfrak{z}_t(v) \le P(n).
\end{equation}
Indeed, $W$ changes by $qU$ and $ZU$ by $-qDU$. We have $\|qU\| \lesssim (\epsilon^2/R)\epsilon^{-1/2}$ and $\|\nabla(qU)\| \lesssim \epsilon^2(R^{-1/2}\epsilon^{-3/2} + R^{-3/2}\epsilon^{-1/2}) \lesssim 1$. For $\Delta(qU)$, the splitting $\Delta U = T_1 + T_2$ of~\eqref{eq:split-cost} bounds $\|q\Delta U\| + \|\nabla q\,\nabla U\| + \|\Delta q\,U\|$ by
\[
  C\epsilon^2\bigl(R^{-1/2}\epsilon^{-5/2} + R^{-1}\epsilon^{-3/2}
                   + R^{-3/2}\epsilon^{-3/2} + R^{-2}\epsilon^{-1}\bigr)
  \lesssim \epsilon^{-3/2} R^{1/4};
\]
and $\|qDU\| \lesssim (\epsilon^2/R)\epsilon^{-3/2}$, $\|\nabla(qDU)\| \lesssim \epsilon^2(R^{-1}\epsilon^{-5/2} + R^{-3/2}\epsilon^{-3/2})$. Ratios of $R(t)$ and $R_i$ cost only $P(n)$, proving~\eqref{eq:end-trans}.

We repeat the block decomposition of Section~\ref{sec:time-76} with block length $\epsilon^{-1}$ and let $b_i$ be the weighted $L^2_t$ cost of~\eqref{eq:z-norm}--\eqref{eq:split-cost} for the $i$-th frozen response on $[t_i,\infty)$. Then \eqref{eq:end-pert} and~\eqref{eq:end-trans} yield
\[
  b_j \le C\epsilon^{-3/2}\|g\|_{L^2(I_j;H^1)}
        + c\sum_{i\le j} P(j-i) e^{-\alpha(j-i)} b_i.
\]
For a common rate we choose $\sigma_1>0$ with $\sigma_1 e^2\le\alpha\epsilon/2$ for every mode, possible since $a\gtrsim1$. We multiply the recurrence by $\exp(\sigma_1 e^2 j/\epsilon)$, or by $1$ for the unweighted estimate. The convolution kernel is then bounded by $P(m)e^{-\alpha m/2}$ for $m=j-i\ge0$. After $\alpha$ is fixed we take $c$ small enough to absorb its $\ell^1$ norm times $c$ on every finite sequence of blocks.

Reassembling via $\|v\| \lesssim \epsilon^{-1/2}\mathfrak{z}_j(v)$ costs at most $C\epsilon^{-2} = C\nu^{-2/3} a^{-4/3} \lesssim C\nu^{-1}$. The two spatial $L^2$ norms acquire the same dilation factor and scaled input derivatives cost $a^{-1} \lesssim 1$. Summation over modes and the energy estimate for $\nu a^2 > 1$ prove Lemma~\ref{lem:time-endpoint}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:endpoint}]
For $d \le c\nu$, Lemma~\ref{lem:early-endpoint} provides the early bounds on $[0,3T]$ and separation at $t_1 \in [2T,3T]$ with $D_* \le c$ in Section~\ref{sec:mean}. Lemma~\ref{lem:time-endpoint} supplies the polynomial-loss linear estimate~\eqref{eq:time-76}, and Section~\ref{sec:completion} gives global continuation and~\eqref{eq:main-stab}. Estimate~\eqref{eq:main-enh} follows on $[0,t_1]$ from~\eqref{eq:rough-vel} (using $a \gtrsim 1$ and $\mu \gtrsim \nu^{1/3}$) and on $[t_1,\infty)$ from the weighted norm $Q$ of Section~\ref{sec:completion} after decreasing $\sigma$. All smoothing occurs strictly at positive times, and the $H^2\cap H^1_0$ stability implication follows by norm inclusion.
\end{proof}

\begin{remark}[Sufficient endpoint stability versus instability optimality]\label{rem:optimality}
Theorem~\ref{thm:endpoint} is a \emph{sufficient} stability theorem matching the linear-in-$\nu$ lift-up scaling of~\cite{CWZ24} in the rougher topology $H^1_0(\Omega)$. As noted in Section~\ref{sec:related}, the nondecaying plane Couette solutions constructed by Bian, Grenier, Iooss, and Yang~\cite{BGIY26} (Theorem~1, (3.1)--(3.2), and \S4.1) satisfy $\|u\|_{L^2} \asymp \nu^{1/2}$ and $\|\nabla u\|_{L^2} \asymp \nu^{1/4}$ (whereas their $O(\nu)$ relative $L^2$ scale arises for pipe Poiseuille flow). Consequently, the existence or nonexistence of unstable $H^1_0(\Omega)$ perturbations for three-dimensional no-slip plane Couette flow at scale $c\nu$ remains an open question.
\end{remark}

\section{Limits of two estimates and proof of Theorem~\ref{thm:obstructions}}\label{sec:obstructions}

A roll concentrated at a single spanwise frequency tests both estimates in Theorem~\ref{thm:obstructions}. The roll diffuses on the same time scale on which it produces the streak. Its decay is consistent with Theorem~\ref{thm:endpoint}. In this section slow time $\tau = \nu t$ starts at zero and $\|u\|_j^{\Sob} := \|u\|_{H^j}$.

\begin{proposition}[Simultaneous high-spanwise mean amplification]\label{prop:obs}
There exist $c_0,\rho_0 > 0$ depending only on $(L_x,L_z)$ such that for every $0 < \rho \le \rho_0$, $0 < d_0 \le c_0$, and $0 < \nu \le 1$, there exist real solenoidal no-slip $x$-independent initial data of $H^1$ norm comparable to $\nu d_0$, with zero initial streak, whose exact mean evolution at $\tau = \rho^2$ satisfies
\begin{equation}\label{eq:obs-four}
  \nu^{-1}\|B\|_2^{\Sob} \asymp \frac{d_0}{\rho}, \qquad
  \|S\|_2^{\Sob} \asymp d_0\rho, \qquad
  \|S\|_4^{\Sob} \asymp \frac{d_0}{\rho}, \qquad
  \|\chi\Delta\kappa\|_{L^2} \asymp d_0,
\end{equation}
where $\kappa = S_z/(1+S_y)$, $\chi \in C^\infty_c(-1,1)$ is a fixed smooth interior cutoff, and $\Delta$ on coefficients acts in $(y,z)$.
\end{proposition}

\begin{proof}
Fix a nonzero real $q \in C^\infty_c(-1,1)$ and choose $\chi \in C^\infty_c(-1,1)$ equal to $1$ on a neighborhood of $\supp q$. We choose a positive spanwise frequency $m \in (2\pi/L_z)\Z$ satisfying $1 \le m\rho \le 2$ (possible for small $\rho_0$). The initial streak is zero and the initial roll is $B(0) = \nu b_{\invar}$ with
\[
  b_{\invar}(y,z) = d_0\bigl(m^{-1}q(y)\cos(mz),\, -m^{-2}q'(y)\sin(mz)\bigr).
\]
Then $\divop b_{\invar} = 0$, $b_{\invar}|_\partial = 0$, and $\|B(0)\|_{H^1} \asymp \nu d_0$ from the tangential derivative of the first component. Set $b = B/\nu$. Section~\ref{sec:mean} with zero initial streak and origin $\tau = 0$ applies for every $\tau > 0$ (the local streak bound is $Cd_0\tau$ without a lower bound on $\tau$), giving $\|b\|_{L^\infty H^1\cap L^2 H^2} \lesssim d_0$ and $\|S\|_{L^\infty H^1\cap L^2 H^2} \lesssim d_0\rho^2$ on $[0,\rho^2]$, together with all four upper bounds of~\eqref{eq:obs-four} at $\tau = \rho^2$ by~\eqref{eq:mean-smooth} and~\eqref{eq:tilt-coeff} (with $d_0$ in place of $ce$).

We compare $b$ with $b_* = e^{-m^2\tau} b_{\invar}$. Its projected Stokes residual has $L^2$ norm at most $C d_0/m$, the projected Stokes semigroup contracts in $L^2$, and the nonlinear forcing $b\cdot\nabla b$ has $L^1_\tau L^2$ norm at most $C\rho d_0^2$ by Cauchy--Schwarz and the energy bounds, yielding
\begin{equation}\label{eq:obs-b}
  \sup_{[0,\rho^2]}\|b - b_*\|_{L^2} \lesssim d_0\rho(\rho^2 + d_0).
\end{equation}
Comparing $S$ against the Dirichlet scalar approximation $S_* = -\tau b_*^2$ (superscript denoting normal component), the heat residual relative to $-b_*^2$ has norm at most $C\tau d_0/m$ and the transport $b\cdot\nabla S$ has $L^1_\tau L^2$ norm at most $C\rho^3 d_0^2$, so
\begin{equation}\label{eq:obs-S}
  \sup_{[0,\rho^2]}\|S - S_*\|_{L^2} \lesssim d_0\rho^3(\rho^2 + d_0).
\end{equation}
At $\tau = \rho^2$, $e^{-m^2\tau} \ge e^{-4}$. Testing the normal component of $b$ and $S$ against $q(y)\cos(mz)$ gives lower bounds comparable to $d_0\rho$ and $d_0\rho^3$ for small $c_0,\rho_0$. Transferring two or four $\partial_z$ derivatives to the test proves the first three lower bounds of~\eqref{eq:obs-four}, and transferring three with a sine test gives $\|\chi S_{zzz}\|_{L^2} \gtrsim d_0$.

Differentiating $S_z = \kappa(1+S_y)$ twice in $z$ yields $\|\chi S_{zzz}\|_{L^2} \lesssim \|\chi\kappa_{zz}\|_{L^2} + d_0^2$ (since $\|\kappa\|_\infty + \|\nabla S\|_\infty + \|\nabla^2 S\|_\infty + \|S\|_{H^3} + \|\kappa\|_{H^1} \lesssim d_0$). By the Dirichlet elliptic identity on $\chi\kappa$, $\|\chi\kappa_{zz}\|_{L^2} \le \|\chi\Delta\kappa\|_{L^2} + C\|\kappa\|_{H^1}$, where $\|\kappa\|_{H^1} = O(d_0\rho)$ by the $H^2$ upper bound for $S$. This proves the fourth comparison in~\eqref{eq:obs-four}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:obstructions}]
\emph{(1) Single switching length.}
The simultaneous bounds $\|S\|_{H^2} \lesssim \sqrt{\nu}$ and $\|S\|_{H^4} + \nu^{-1}\|B\|_{H^2} \lesssim 1$ uniformly over the family of Proposition~\ref{prop:obs} at a prescribed small length $\rho$ force $d_0\rho \lesssim \sqrt{\nu}$ and $d_0/\rho \lesssim 1$, hence
\[
  d_0 \lesssim \min\bigl(\sqrt{\nu}/\rho,\, \rho\bigr) \le \nu^{1/4},
\]
with equality at $\rho = \nu^{1/4}$. Conversely, Section~\ref{sec:mean} achieves both bounds for zero initial streak at $d_0 \lesssim \nu^{1/4}$. Thus this simultaneous switching test yields exact physical exponent $5/4$.

\emph{(2) Absolute $L^2$ curvature estimate in~\eqref{eq:norm-press}.}
Fix any nonzero streamwise wavenumber $k$ and nonzero spanwise frequency $\ell_0$. To test the pressure equation we set $P = \chi(y)e^{i\ell_0 z}$ and $W = -\Delta P/(2ik V_y)$ (with the field Laplacian including $-k^2$). Then $W$ is clamped at both walls, $P$ solves the homogeneous Neumann pressure equation $\Delta P = -2ik V_y W$ of~\eqref{eq:norm-press}, and $\|\nabla W\|_{L^2} \asymp 1$ since $V_y \asymp 1$ and $V$ has bounded Hessian. By~\eqref{eq:obs-four}, requiring
\[
  \delta\|(\Delta\kappa)\partial_z P\|_{L^2} \lesssim \sqrt{\nu}\,|k|\|\nabla W\|_{L^2}
\]
uniformly forces $\nu^{1/3} d_0 \lesssim \nu^{1/2}$, i.e., $d_0 \lesssim \nu^{1/6}$ (passing to a real field by adjoining the conjugate $x$-mode multiplies both sides by common fixed factors). Conversely, \eqref{eq:tilt-coeff} and Section~\ref{sec:tilted-76} achieve this bound for $d_0 \lesssim \nu^{1/6}$, giving the exact physical exponent $7/6$ for this separate estimate. Lemma~\ref{lem:curv-pair} overcomes this barrier by pairing curvature against an adjoint solution using tangential integration by parts and the symmetric critical-level cancellation.
\end{proof}

\section{Finite calculations in the proof}\label{sec:verify}

The proof uses one finite sign test on an interval. We describe this test and the auxiliary arithmetic checks in the accompanying script \texttt{verify.py}.
\begin{enumerate}
\item \emph{The Airy primitive.} In Lemma~\ref{lem:airy} we need $\Re(\bar f F) > 0$ on $[-16,16]$. Using Taylor order $100$, step $h = 1/256$, lattice unit $10^{-155}$, and outward-rounded square roots, the script encloses $(f,-f',F)$ throughout each of the $8{,}192$ closed cells $[(j-1)/256, j/256]$ and checks the coverage of $[-16,16]$. Infinite tails use~\eqref{eq:airy-tail} and the analytic strip argument in Lemma~\ref{lem:airy}.
\item \emph{Numerical bounds.} The script checks the Riccati bounds at radii $5$ and $8$, the exponential majorant bounds on real and complex Taylor steps, the wall-root sector identity $|X + Ye^{it}|^2 \ge \frac{3}{8}(X+Y)^2$ for $\cos t \ge -1/4$ (excess $\frac{5}{8}(X-Y)^2$ at $\cos t=-1/4$), the mild-kernel exponents of Section~\ref{sec:mean}, and the Fourier H\"older and $t^{4/3}/t^2$ integrability exponents of Sections~\ref{sec:early-endpoint} and~\ref{sec:fractional}.
\item \emph{Differential identities.} The script expands polynomials in the derivatives of the fields over $\Z$ to check $9$ differential identities used in Sections~\ref{sec:tilted-76}, \ref{sec:frozen-76}, \ref{sec:early-endpoint}, \ref{sec:frozen-endpoint}, and~\ref{sec:time-endpoint} (Orr--Sommerfeld commutator, tilt product, good-derivative commutator, normal--tangent split, interior pressure corrector~\eqref{eq:C1-comp}/\eqref{eq:weak-comp}, streak horizontal divergence~\eqref{eq:end-streak}, normal roll transport, roll-pressure tilt divergence, and first-order normal-pressure cancellation in~\eqref{eq:norm-press}).
\item \emph{Powers of the small parameters.} The script makes $384$ rational comparisons, counting evaluations at distinct vertices separately. These cover the early ($49$ comparisons), intermediate $7/6$ ($63$ comparisons), and endpoint $c\nu$ ($272$ comparisons) regimes. Each group has a separate count check.
Here the script writes the streamwise frequency as $a=e^{-x}$ with $0\le x\le3$ in the low range, up to period-dependent constants. The base in this power is the viscosity scale. In the scaled estimates the script uses $R=\epsilon^r$ and $l\asymp\epsilon^w$, with $0\le r,w\le1$ up to fixed factors. Affine functions attain their extrema at vertices. The bounds that give these powers and the reduction to the indicated ranges are analytic.
\end{enumerate}
The $8{,}192$-cell calculation supplies the sign between mesh points. The operator domains, estimates for the evolution and nonlinear continuation are justified analytically in the preceding sections.

\section*{Author Contributions and Use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}